\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{introproposition}[introtheorem]{Proposition}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}

\title[The integral cylinder of Dwork lines]{The integral cylinder of a single family of lines on the Dwork quintic}
\subjclass[2020]{Primary 14C30, 14J32, 14K25; Secondary 14C25, 14N05, 14D06, 14G15}
\keywords{Dwork quintic, cylinder homomorphism, Fermat lattice, Abel--Jacobi map, polarization, Wiman--Edge pencil, integral Tate conjecture}
\hypersetup{pdftitle={The integral cylinder of a single family of lines on the Dwork quintic},pdfauthor={Santiago Pineda Montoya}}
\begin{document}
\begin{abstract}
A moving component of the lines on a smooth non-Fermat Dwork
quintic gives a cylinder homomorphism from a curve of genus $626$.
We compute its composite with the transpose. Its two nonzero
eigenvalues are $-15$ and $-10$, with multiplicities $80$ and $120$.
The kernel of the transpose consists of the four invariant directions
for the product-one diagonal symmetry group. At a smooth non-Fermat
parameter the cylinder image is the full integral orthogonal complement
of this fixed lattice. Integrally, the fifty normalized
components of the Fermat limit leave a quotient $(\Z/5)^{26}$ in
the saturated image. Circuits of the dual graph account for this
quotient under smoothing. Exact finite calculations in a signed
tensor model of the Pham lattice give saturation on the moving
curve and determine the polarization of the resulting abelian
subvariety of dimension $100$. The rational calculation is independent
of these finite certificates. For Fermat threefolds of any
degree at least three the cones attached to a coordinate pair
generate the integral fixed lattice for the corresponding cyclic
group. For a characteristic-two Fermat limit the integral
image on the normalization depends on the valuation of the
lifted Dwork parameter. Allowing other Hermitian families
recovers all $204$ directions in this characteristic. More generally
we prove integral Tate surjectivity in every codimension on
products of Fermat threefolds over every finite field of
characteristic $p$ if the least common multiple $d$ of their
degrees is square-free and divides a power of $p$ plus one.
For general $d$ dividing a power of $p$ plus one, we bound
the exponent of the cokernel at each coefficient prime
$\ell\ne p$ by the $\ell$-part of the multiplicative order
of the field size modulo the $\ell$-part of $d$.
 For powers of the Fermat quintic
in the remaining smooth characteristics we obtain integral
surjectivity away from five. Using the single-hypersurface
saturation theorem stated by Amichis Luengo, we bound the
exponent at five and compute the precise quotient left by the
transposed join on the square. It has dimension $151$ modulo five.
We identify the isogeny type of the hundred-dimensional image,
including its specialization to a power of a simple CM surface at zero.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

For a smooth quintic hypersurface of dimension three, a family of
lines sweeps out algebraic cycles and defines a map into the
intermediate Jacobian. The Dwork pencil permits one to study both
the rank and the integral index of this map. Candelas, de la Ossa,
van Geemen and van Straten \cite[\S1.5]{CdOGS} predicted a
four-dimensional kernel for the corresponding map from the middle
cohomology to the cohomology of one curve of lines. Their question
arises from the distinction between the invariant factor of the zeta
function and the other two types of factors.

Musta\c{t}\u{a} \cite[Theorem~5.1 and Proposition~7.1]{Mustata}
describes the relative Hilbert scheme. The covering of the genus-six
curve in the Wiman--Edge pencil is described in \cite[\S\S2--4]{CdOGS}.
We use this geometry to compare \emph{one} moving component with
the entire reduced Fermat configuration. Two specializations enter
the calculation. Specializing a cycle of pairs determines the
endomorphism on rational cohomology. Following loops through nodes
is necessary to compute the integral lattice at five.

A useful precedent is the discussion of the Fermat Abel--Jacobi
image in C\u{a}ld\u{a}raru, Katz and Sharpe \cite[p.~403]{CKS}.
They identify the Fermat Abel--Jacobi image of the lines and
give rank $200$ for the relevant integral lattice. The dimension
printed there needs a factor of one half. A complex torus of
dimension $g$ has a period lattice of rank $2g$, so here $g=100$. An abelian image by itself does not
record the index of the period lattice contributed by the source.
Here the discrepancy can be measured on a degeneration where the
abelian image has the same dimension on both sides.

Over finite fields the distinction between a chosen curve and
the full scheme of lines becomes especially pronounced. We finish
by taking families through the rational points of a Hermitian line.
They provide a second source of cycles, including directions
invisible to any one of the specialized Dwork components. This
leads to a proof of integral Tate for all powers of the Fermat
quintic in three residue classes of characteristics. The parameter
in this assertion is exactly $t=0$.

\subsection{Notation and main results}

Consider the original smooth threefold
\[
 D_t=\bigl\{\textstyle\sum_{i=1}^5 x_i^5=5t\prod_{i=1}^5x_i\bigr\}
       \subset\mathbb P^4_{\C},\qquad t^5\ne1.
\]
Write $H=\ker(\mu_5^5\xrightarrow{\prod}\mu_5)/\mu_5$, with the
diagonal in the denominator. Initially use rational Betti cohomology.
Put $V=H^3(D_t)$, $e_0=|H|^{-1}\sum_{h\in H}h^*$ and $M=(1-e_0)V$.
Characters of $H$ are zero-sum vectors modulo five, modulo constant
translation. Denote by $e_A,e_B$ the sums of the character idempotents
for all permutations of the respective vectors in the table below.
\[
\begin{array}{c|cc|r}
 &\multicolumn{2}{c|}{\text{representatives}}&
       \text{number of characters}\\ \hline
 A &(3,2,0,0,0)&(2,1,1,1,0)&40\\
 B &(3,1,1,0,0)&(2,2,1,0,0)&60 .
\end{array}
\]
Both lists are stable under multiplication by $\F_5^\times$ modulo
translation. The projectors are self-adjoint and belong to
$\Z[1/5][H]$ acting by graphs. Write $M_i=e_iV$ for $i=A,B$.

For $t\ne0$ choose the normalization $C$ of \emph{one} one-dimensional
irreducible component of the reduced scheme of lines. At $t^5=128/3$
there is a single such component. At $t=0$ use the disjoint union of
the normalizations of all fifty components. With the universal line
$p:U\to C$ and evaluation $q:U\to D_t$, set
\[
 \alpha=p_*q^*:V\longrightarrow H^1(C)(-1),\qquad
 \beta=q_*p^*:H^1(C)(-1)\longrightarrow V .
\]
These maps are transposes for ordinary cup-product pairings. We
use $\alpha$ for the map to the curve and $\beta$ for the cylinder
from it, adding a parameter subscript when comparing fibres.
For an inclusion $A\subset T$ of free abelian groups of finite rank,
put $\operatorname{Sat}_T A=T\cap(A\otimes\Q)$ in $T\otimes\Q$.
The inclusion is primitive if this equals $A$. For a lattice $A$
with nondegenerate integral pairing we identify
$A^\vee=\operatorname{Hom}(A,\Z)$ with the rational vectors pairing
integrally with $A$. The finite group $A^\vee/A$ measures failure of
perfect duality on $A$.

Let $L_t=H^3(D_t,\Z)$, $S_t=L_t^H$ and
$M_{\Z,t}=S_t^\perp=L_t\cap M$, using the cup form. We use the
complex orientation. Twists indicate weights and leave the
underlying lattices unchanged. In particular a cylinder on homology
is identified with $\beta$ under Poincar\'e duality.
More explicitly, for $x\in H^3(D_t)$ and $y\in H^1(C)$ our convention is
\[
 \int_C\alpha(x)\smile y
  =\int_U q^*x\smile p^*y
  =\int_{D_t}x\smile\beta(y).
\]
The order of the two odd classes matters. By integral weak Lefschetz
$H_2(D_t,\Z)=\Z$, so the universal coefficient sequence makes $L_t$
torsion-free. Its alternating form is unimodular by duality.
Both $S_t$ and $M_{\Z,t}$ are primitive, being kernels of maps into
free groups. Rationally $e_0$ is the orthogonal projector onto
$S_t\otimes\Q$, whence the two descriptions of $M_{\Z,t}$ agree.
For a character $\chi$ we take
$e_\chi=125^{-1}\sum_h\chi(h)^{-1}h^*$. The transpose replaces
$\chi$ by $\chi^{-1}$. The character sums above are invariant under
$\operatorname{Gal}(\Q(\zeta_5)/\Q)$ and their coefficients before
division by $125$ are algebraic integers, proving the assertions
about their denominators.

\begin{introtheorem}[One-family pairing]\label{main:A}
Let $t\in\C$ satisfy $t^5\ne1$. For $t\ne0$ let $C$ be the normalization
of any one moving component, with the reduced structure at the branch.
For $t=0$ let $C$ be the disjoint union of the fifty normalized
components. For the incidence maps of $C$ the decomposition of
$V=H^3(D_t,\Q)$ and the action on each summand are
\[
 \begin{array}{c|ccc}
   V=V^H\oplus M_A\oplus M_B & V^H & M_A & M_B\\ \hline
   \dim_{\Q} &4&80&120\\
   \beta\alpha & 0 & -15\,\mathrm{id} & -10\,\mathrm{id}.
 \end{array}
\]
In particular $\beta\alpha=-15e_A-10e_B$. For $R=\Z[1/5]$ one has
\[
 \ker(\alpha:V\to H^1(C,\Q)(-1))=V^H,\qquad
 \beta H^1(C,R)(-1)=M_{\Z,t}\otimes R .
\]
The rational identities hold on geometric $\ell$-adic cohomology in
characteristic zero for every prime $\ell$. Theorem~\ref{line:main}
also gives a rational retraction by algebraic correspondences.
\end{introtheorem}

The two eigenvalues determine the image after tensoring with
$\Q$. They leave three primes at which dividing by an eigenvalue
could lose information. The integral behavior at five singles
out the passage from disconnected normalizations to one smooth
curve. To measure it, we use the intersection of the rational
image with the full threefold lattice as our reference lattice.

\begin{introtheorem}[Integral image]\label{main:B}
For every $t\in\C$ with $t^5\ne1$, take $C$ as in
Theorem~\ref{main:A}. The image $N_t$ of the integral map
\[
  q_*p^*:H^1(C,\Z)(-1)\longrightarrow L_t
\]
has saturation $M_{\Z,t}$ and satisfies
\[
 M_{\Z,t}/N_t\simeq
 \begin{cases}
  (\Z/5\Z)^{26},&t=0,\\
  0,&t\ne0 .
 \end{cases}
\]
For every such $t$ the map $L_t/S_t\to H^1(C,\Z)(-1)$
is injective. Its cokernel is free for $t\ne0$. At $t=0$ the
torsion subgroup is canonically dual to $M_{\Z,0}/N_0$ with values
in $\Q/\Z$. In particular the reduction of $\alpha$ modulo five
has rank $174$ at zero and $200$ elsewhere.
The two cases are proved in Proposition~\ref{line:defect}
and Theorem~\ref{line:allprimes}, with the duality in
\eqref{line:transpose-index}.
\end{introtheorem}

Primitivity determines which periods occur on the subtorus of
the line Jacobian. We can therefore compute its polarization on
the image of the integral map itself. The result also records
how the invariant and orthogonal lattices fit together inside
$L_t$.

\begin{introcorollary}[Polarization]\label{main:C}
Let $t\in\C^\times$ satisfy $t^5\ne1$ and choose any
moving component $C$. Under the principal polarization of $J(C)$,
the lattice $\alpha(L_t)$ determines an abelian subvariety
$A_C\subseteq J(C)$. Its dimension and the elementary divisors of
the restricted polarization are
\[
 \dim A_C=100,\qquad
 \operatorname{type}(\Theta_C|_{A_C})=
 (1^{[35]},5^{[5]},10^{[20]},30^{[9]},150^{[31]}),
\]
where brackets denote multiplicities. In addition,
\[
 \begin{split}
  L_t/(S_t+M_{\Z,t})&\simeq(\Z/25\Z)^4,\\
  \operatorname{rank}_{\F_5}(\alpha\bmod5)&=200,\qquad
  \operatorname{rank}_{\F_5}(\alpha|_{M_{\Z,t}}\bmod5)=196 .
 \end{split}
\]
See Corollary~\ref{line:polarization}.
\end{introcorollary}

Over a trait the incidence cycle still makes sense when the line
curve becomes reducible. Its specialization naturally retains the
generic lengths of the special components. Taking the sum of the
individual cylinder images is a second operation, in which these
lengths need not occur.

\begin{introproposition}[Weighted specialization]\label{main:D}
Fix a prime $p\ne5$ and $s\in\overline{\F}_p$ with $s^5\ne1$.
Choose a characteristic-zero lift to a smooth Dwork family over
a discrete valuation ring, with nonzero generic parameter. After
any finite extension needed to define a moving component, write
$\sum_i n_i[Z_i]$ for the geometric special cycle of its flat
closure in the Grassmannian. Let $\alpha_i,\beta_i$ be the incidence
maps of the normalization of $Z_i$. For every prime $\ell\ne p$
one has on $H^3(D_s,\Q_\ell)$
\[
 \sum_i n_i\beta_i\alpha_i=-15e_A-10e_B,\qquad
 \bigcap_i\ker\alpha_i=H^3(D_s,\Q_\ell)^H .
\]
See \hyperref[line:finite]{the specialization proof}.
Proposition~\ref{line:good} determines the integral image on
the normalizations. At $(p,s)=(2,0)$ the answer depends on
the valuation of the lift. This distinction concerns limits of
one component inside a surface of lines.
\end{introproposition}

A smooth member with $t\ne0$ includes the branch value $t^5=128/3$.
The special-fibre statements in Theorems~\ref{main:A}
and~\ref{main:B} refer to the disjoint union of normalized Fermat
components. No assumption on arithmetic monodromy or period
relations enters these assertions. The rational identification
of the complementary factors with particular hypergeometric curves
is a separate question.

For the precise finite-field consequence see
Theorem~\ref{line:tate}. It proves surjectivity of the integral
cycle map in every codimension on every power of the Fermat
quintic for $p\equiv2,3,4\bmod5$ and $\ell\ne p$.
Its proof uses the individual cone calculation
in arbitrary degree and the geometry of a different collection
of vertices. It is independent of the finite rank computations
at five. A second ingredient concerns descent. Even when
$\ell$ divides both the hypersurface degree and the degree
of a splitting field, the part of that field needed to define
one group of classes can be considerably smaller. We use only
the diagonal symmetries of order prime to $\ell$ to separate
these groups integrally.

\begin{introtheorem}[Split primes and the square]\label{main:E}
For a finite field $k$ of characteristic $p\equiv1\bmod5$,
$r\ge1$ and $\ell\ne p,5$, the map
\[
 \CH^j(D_{0,k}^{\,r})\otimes\Z_\ell\longrightarrow
 H^{2j}(D_{0,\bar k}^{\,r},\Z_\ell(j))^{G_k}
\]
is onto. At $\ell=5$, using the integral saturation input of
Amichis Luengo \cite[Corollary H]{Chair}, its cokernel is killed
by $5^{\max(0,2\lfloor r/2\rfloor-1)}$. For $r=2$ the only
possible defect occurs in codimension three and is a quotient
of $(\Z/5)^{151}$.
\end{introtheorem}
\noindent See Corollary~\ref{cor:splitIII} and Proposition~\ref{prop:151}.
The exact quotient computed there refers to the transposed join.
The underlying identity for that correspondence occurs in
\cite[Theorem 3]{Bank}. The proof also treats number fields
and integral Hodge classes in every odd prime degree.

The consequences for coniveau in degree three are recorded
in Corollary~\ref{cor:conivIII}. At the Fermat point the full
union of cones supports classes that the disjoint normalization
does not supply. This explains why the index in Theorem~\ref{main:B}
can coexist with equality for integral coniveau.

\subsection*{Related results}
The computation here uses one moving component. The rational construction using the orbit of lines and identifying the two curve factors appears in \cite[Theorems~A--B]{Series03}, where the application to products involves the mirror part and its arithmetic monodromy. The relation with algebraic intermediate Jacobians and geometric coniveau is developed in \cite[Theorem~B]{Series07}. Corollary~\ref{line:types} combines this identification with the one-component calculation to determine the isogeny type. The pairing and lattice calculations are independent of the curve-factor identification.

\section{Proof strategy and dependencies}

The line geometry of \cite{CdOGS,Mustata}, the parametrization
of Zagier \cite{Zagier} and the description of the Wiman--Edge
pencil in \cite{DFL} specify the curve that is to degenerate.
We include checks of the parameter and the limiting scheme.
At Fermat, the incidences break into sets of five with a common
coordinate pair. Their Gram matrices and the Fermat characters
determine the rational answer. Two checks use the excess intersection formula \cite[\S6.3]{Fulton}
and the infinitesimal Abel--Jacobi calculation in the spirit of
Clemens \cite{Clemens}. The main proof gives the rank at the branch independently of
these checks. Section~6 also treats the larger
Zariski tangent space of the line scheme at that parameter by
computing two independent normal obstruction coordinates.

\begin{center}
\begin{tikzpicture}[node distance=6mm and 6mm]
\node[outside] (A) {Line geometry\\\cite{CdOGS,Mustata,Zagier,DFL}};
\node[inside,right=of A] (B) {Moving curve\\Lemma~\ref{line:families}};
\node[inside,right=of B] (C) {Flat limit\\Lemma~\ref{line:limit}};
\node[inside,below=of A] (D) {Fermat cones\\Lemma~\ref{line:cones}};
\node[result,below=of B] (E) {Theorem~\ref{main:A}\\Theorem~\ref{line:main}};
\node[result,below=of C] (F) {Proposition~\ref{main:D}\\Proposition~\ref{line:finite}};
\draw[arr] (A)--(B);\draw[arr] (B)--(C);
\draw[arr] (C)--(E);\draw[arr] (D)--(E);
\draw[arr] (E)--(F);\draw[arr] (C)--(F);
\node[outside,below=of E] (planes) {Plane classes and join\\\cite{Chair,Bank}};
\node[result,below=of F] (box) {Theorem~\ref{main:E}\\Proposition~\ref{prop:151}};
\node[inside,left=of planes] (aux) {Split primes\\Gauss sums};
\draw[arr] (planes)--(box);
\draw[arr] (aux.south)--++(0,-0.33)-|(box.south);
\end{tikzpicture}
\figlegend
\end{center}

To treat the integral image we use the Fermat lattice of Pham
\cite{Pham} in the presentation of Looijenga \cite{Looijenga}.
The simplex description in \cite[Definition~4.1 and Theorem~4.4]{Sertoz} suggests the
paths joining the nodes. We verify their relative position in the
lattice by a cyclic-order computation. The elementary divisors at
five are calculated by successive divisions in the same integral
lattice.

\begin{center}
\begin{tikzpicture}[node distance=6mm and 6mm]
\node[outside] (a) {Pham lattice\\\cite{Pham,Looijenga}};
\node[inside,right=of a] (b) {Pair lattices\\Proposition~\ref{line:defect}};
\node[result,right=of b] (c) {Theorem~\ref{main:A}\\away from five};
\node[inside,below=of a] (d) {Signed model\\\eqref{line:fourier}, \eqref{line:embed}};
\node[inside,below=of b] (e) {Node paths\\\eqref{line:step} and ranks};
\node[result,below=of c] (f) {Theorem~\ref{main:B}\\Theorem~\ref{line:allprimes}};
\node[inside,below=of e] (g) {Smith computation\\sum of norms};
\node[result,below=of f] (h) {Corollary~\ref{main:C}\\Corollary~\ref{line:polarization}};
\draw[arr] (a)--(b);\draw[arr] (c)--(b);
\draw[arr] (a)--(d);\draw[arr] (b)--(d);
\draw[arr] (d)--(e);\draw[arr] (b)--(e);
\draw[arr] (e)--(f);\draw[arr] (c)--(f);
\draw[arr] (f)--(h);\draw[arr] (g)--(h);
\end{tikzpicture}
\figlegend
\end{center}

The split-prime row of the first diagram uses the rank of the norm on plane classes only for the numerical bound on the square. The Smith computation uses the norm matrices introduced in
Proposition~\ref{line:defect}. The smoothing in
Theorem~\ref{line:allprimes} uses the reduced nodal limit of
Lemma~\ref{line:limit}. In particular, the rational calculation can be
read separately from both finite certificates. The excess
intersection check is Remark~\ref{line:trace}, and the differential
check uses Lemma~\ref{line:inf}. Proposition~\ref{line:finite}
uses Riemann--Roch \cite{Fulton} and base change \cite{Stacks}.
The proof for a single coordinate pair in
Proposition~\ref{line:general} uses Lemma~\ref{line:cones} and
the geometric part of Proposition~\ref{line:defect}.

\section{Degeneration and the rational pairing}\label{line:section}

We first identify the operator from one moving component. Its
specialization is computable on characters because the Fermat
fibre has extra automorphisms. The group $H$ persists over the
pencil and allows us to transport the result back. We state the
operator together with its cohomological inverse on the image
to specify precisely where rational coefficients enter.

\begin{thm}[The incidence pairing]\label{line:main}
Let $t\in\C$ with $t^5\ne1$. Use one normalized moving
component when $t\ne0$ and the normalization of the entire reduced
scheme of lines at $t=0$. For its incidence diagram
$C\xleftarrow{p}U\xrightarrow{q}D_t$ write
\[
 V=H^3(D_t,\Q)
   \xrightarrow{\alpha=p_*q^*} H^1(C,\Q)(-1)
   \xrightarrow{\beta=q_*p^*} V .
\]
Then
\begin{equation}\label{line:identity}
 \boxed{\ \beta\alpha=-15e_A-10e_B\ \text{ on }V\ },\qquad
 \ker\alpha=V^H,\qquad
 \operatorname{im}\beta=M=M_A\oplus M_B .
\end{equation}
The dimensions of $V^H,M_A,M_B$ are $4,80,120$. Thus the image of
$\alpha$ has dimension $200$. An explicit left inverse to
$\alpha|_M$ is
\[
 \rho_C=-\bigl(\tfrac1{15}e_A+\tfrac1{10}e_B\bigr)\beta:
    H^1(C,\Q)(-1)\longrightarrow M .
\] Moreover, with $R=\Z[1/5]$,
\begin{equation}\label{line:away5}
 \beta H^1(C,R)(-1)=(1-e_0)H^3(D_t,R).
\end{equation}
Equivalently, $\alpha$ embeds the latter summand as a saturated
$R$-submodule. The cohomological identities and the explicit rational
retraction hold also in geometric \'{e}tale cohomology in characteristic
zero. For $t\ne0$ the choice of component over $\Q(t)$ requires at most
adjoining $\varphi$ with $\varphi^2=32/t^5-3/4$. At zero the full
normalization and its incidence are defined over $\Q$, with the
individual cones separated over $\Q(\zeta_5)$.
\end{thm}

This gives the kernel predicted in \cite[\S1.5]{CdOGS}.
The infinitesimal check is given separately below. The key point is that the degeneration of
\emph{either} component has all fifty ruled cones with multiplicity one.
The integral equality at $2$ and $3$ requires an extra argument since
one of the two coefficients in \eqref{line:identity} is then a nonunit.
At five the normalized Fermat components miss $26$ generators.
Theorem~\ref{line:allprimes} recovers all of them on every moving
curve by following paths through the nodes.

\subsection{Which curve specializes?}

Forgetting the five scale factors on a line leaves five marked
points of a projective line. The ordering is fixed by the ambient
coordinates. Recovering the scales produces a cover of a curve
of genus six. The sign in the base change below keeps track of
one moving component even where the two choices coincide.

\begin{lem}[The moving curve over the double cover]\label{line:families}
Let $B$ be the affine curve
\[
 B=\{(t,\varphi)\in\C^\times\times\C:
       t^5\ne1,\ \varphi^2=32/t^5-3/4\}.
\]
It is smooth and connected. There is a closed subscheme
$\mathcal C\subset B\times\operatorname{Gr}(2,5)$ smooth and
proper over $B$, with connected fibres $C_{t,\varphi}$
parametrizing lines on $D_t$. For every $(t,\varphi)$ the group
$H\rtimes A_5$ preserves this curve and
\[
 C_{t,\varphi}\longrightarrow W(\varphi)=C_{t,\varphi}/H
 \quad\text{is finite \'{e}tale of degree }125,\qquad
 g(W(\varphi))=6 .
\]
In particular
\[
 g(C_{t,\varphi})=626,\qquad \deg_{\rm Pl} C_{t,\varphi}=250.
\]
For each $t$ as above, as $\varphi$ runs through the distinct roots,
these are exactly the positive-dimensional irreducible components
of the reduced scheme of lines. At $t^5=128/3$ there is just one.
\end{lem}

\begin{proof}\label{proof:loc1}\phantomsection\label{idx:st1}
For the geometry see \cite[Theorem~5.1 and Proposition~7.1]{Mustata},
\cite[\S\S2.1, 3.4 and 4.2]{CdOGS} and
\cite[Lemma~3.1, Corollaries~3.5 and 3.11, \S3.4]{DFL}.
We give the covering and degree arguments to specify the behaviour
at the branch parameter.

\smallskip
\noindent\emph{The ordered marks.}
On a line with five distinct coordinate zeros take the corresponding
ordered configuration on $\mathbb P^1$. Its moduli surface is $M_{0,5}$.
The compactification $\overline M_{0,5}$ is the degree-five del Pezzo
surface, with ten boundary curves $E_{ij}$ indexed by collisions.
We recall the geometry of the Wiman--Edge pencil in the
cited works and verify the specific open locus below. In
coordinates $(0,\infty,1,a,b)$ for the marks, put
$\sigma=a,\ \tau=1/b$. Up to a fixed sign the pencil parameter is
$\Phi=G/J$, where
\[
\begin{split}
 G={}&3\sigma^2\tau^2-\tfrac12\sigma\tau(1+\sigma)(1+\tau)(1+\sigma\tau)\\
    &+(1-\sigma+\sigma^2)(1-\tau+\tau^2)
                         (1-\sigma\tau+\sigma^2\tau^2),\\
 J={}&\sigma\tau(1-\sigma)(1-\tau)(1-\sigma\tau).
\end{split}
\]
Even permutations preserve $\Phi$ and odd ones negate it. Write $W(\varphi)$ for the closure of $\Phi=\varphi$.
We verify smoothness on the given base, including $W(0)$,
before extending the cover across the boundary.

Here is an explicit check of the parameter and cover, following
\cite[\S2]{Zagier}.
For $l=(u,v,u-v,u-av,u-bv)$ the identity
$\sum_i A_i l_i^5=5\prod_i l_i$ determines the $A_i$ uniquely by
Vandermonde independence. For example, on the columns
$u^5,(u-v)^5,(u-av)^5,(u-bv)^5$ take the rows of
$v$-degree $0,1,2,3$. Factoring out the signed binomial
coefficients leaves the Vandermonde determinant at $0,1,a,b$,
namely $ab(a-1)(b-1)(b-a)$. The column $v^5$ adds a unit
pivot in row five. Thus five equations determine the proposed
solution. To check consistency put $s_1=1+a+b$, $s_2=a+b+ab$,
$s_3=ab$, and $P_k=A_3+a^k A_4+b^k A_5$. The mixed coefficients
of $5uv(u-v)(u-av)(u-bv)$ require
\[
 (P_1,P_2,P_3,P_4)=(-1,-s_1/2,-s_2/2,-s_3).
\]
Indeed the first coefficient is $5=-5P_1$ and the next three
are $-5s_1=10P_2$, $5s_2=-10P_3$, $-5s_3=5P_4$.
The fourth follows from the first three since
$P_4=s_1P_3-s_2P_2+s_3P_1$. The pure coefficients give
$A_1=-P_0$ and $A_2=P_5$. Solving gives
\[
\begin{array}{ll}
 2A_1=-(a^2-ab-a+b^2-b+1)/(ab),&
 2A_2=a^2b^2-a^2b+a^2-ab^2-ab+b^2,\\
 2A_3=(a^2-ab+b^2)/((a-1)(b-1)),&
 2A_4=(b^2-b+1)/(a(a-1)(a-b)),\\
 2A_5=(a^2-a+1)/(b(b-1)(b-a)).&
\end{array}
\]
For a check put $Q_i=2A_i$. On substituting $\sigma=a,\tau=1/b$,
the equality $4J^2\prod_iQ_i=4G^2+3J^2$ is a polynomial identity
after clearing the powers of $b$ and the displayed denominators.
Thus $32\prod_i A_i=\Phi^2+3/4$. A line with the
prescribed marks has coordinates $c_i l_i$. Rescale all $c_i$ so that
$t\prod_i c_i=1$. Now $c_i^5=A_i$, hence $\prod_i A_i=t^{-5}$.
Conversely this last equality gives nonzero fifth roots, and adjusting
one root enforces the product condition. The residual common scaling is precisely $\mu_5$.
Taking four arbitrary roots, imposing the product condition on the
last and dividing by common scaling gives $5^4/5=125$ choices.
These are the points of an \'{e}tale $H$-torsor. This description
works in families. On a Grassmannian chart where the first two
coordinate forms are independent, use them as coordinates on the
line and fix the remaining relative scale with the third mark.
This recovers $a,b$ and the ratios $c_i/c_j$ regularly by minors.
The product normalization only involves taking an invertible fifth
root, hence descends after quotienting by the residual scaling. These formulas are rational over
the indicated parameter curve. The radicand $32/t^5-3/4$ has
an odd pole at zero and only simple zeros, so its double cover is
connected and smooth on the stated open. At a zero $\varphi$ is
a local parameter. At the omitted point over zero one can use
$w=t^3\varphi$, since $w^2=32t-3t^6/4$ and the derivative of
the right side at $t=0$ is $32$. There is only one point of
the smooth completion over zero.

\smallskip
\noindent\emph{The boundary and the critical points.}
For precision, a local calculation verifies the asserted smoothness
in this coordinate for the pencil of \cite{DFL}. The substitutions
\[
 (a,b)\longmapsto (1/a,1/b),\ (1-a,1-b),\ (1/a,b/a),\ (b,a)
\]
represent generating transpositions. Each negates $G/J$ by substitution.
A change $l_i\mapsto r_i l_i$ replaces $A_i$ by
$A_i\prod r_j/r_i^5$, so the zero loci used below are intrinsic to the
labels.

To see how the product constraint behaves under a change of frame,
multiply the five transformed coefficients. The factor contributed
by $\prod r_j$ is $(\prod r_j)^5$, and the product of the five
denominators is the same. Thus both $\prod_i A_i$ and the two-sheeted
parameter equation descend from framed lines. On the distinct-mark
open the inverse construction in ratios has no residual stabilizer,
since a projectivity fixing the first three marks is the identity.
In particular the normalization $t\prod_i c_i=1$ is compatible
with a change of frame after a common rescaling of the $c_i$.

The compactification in $(a,b)$ is $\PP^1\times\PP^1$ blown up at
$(0,0),(1,1),(\infty,\infty)$. The ten boundary curves are the
strict transforms of the six coordinate lines through these points
and the diagonal, together with the three exceptional curves. Their
sum $D$ has class $(4,4)-2\sum E=-2K$, with $E$ running through
the exceptional curves and $K$ the canonical class.
Indeed the seven original curves have class $(4,4)$ and three
branches pass through each centre. Subtracting three exceptional
classes there and adding back one gives the formula. In the basis
of the two rulings and exceptional curves the intersection form
is the hyperbolic plane plus three copies of $(-1)$, so
\[
 K^2=2\cdot2\cdot2-3=5,\qquad D^2=20,\quad D\cdot K=-10.
\]
Each boundary curve has $D$-degree two by this form.
Every other complete curve meets the boundary, since its complement
is the affine locus $ab(a-1)(b-1)(a-b)\ne0$ in the affine plane.
Hence $D$ is ample by the Nakai--Moishezon criterion.
By permutation symmetry and inspection of $b=a$, the pole divisor
is exactly $D$. On this diagonal $G$ becomes
$(a+a^{-1}-1)(a+a^{-1}-2)$. This gives two simple base points
$a^2-a+1=0$ away from the other boundary curves. Since
$D\cdot E_{ij}=2$, this exhausts the intersection on each boundary
component. Thus the twenty base points are transverse and require
one blow-up each. Every component of a finite member meets $D$, so
each finite member is reduced. It is connected by
$H^1(\mathcal O(-D))=0$ (duality and Kodaira vanishing), and its
arithmetic genus is $1+D\cdot(D+K)/2=6$ by adjunction.

We give a direct smoothness test in the open chart. This also
keeps track of the denominators in this argument. Differentiating,
\[
 \Phi_a=
 \frac{(a^2-b)(a^2-2a+b)(a^2-2ab+b)(b^2-b+1)}
 {a^2 b(a-1)^2(a-b)^2(b-1)},\qquad
 \Phi_b(a,b)=-\Phi_a(b,a).
\]
On the finite member under consideration $A_4 A_5\ne0$,
by the product formula at interior points. At a putative
critical point one of the first three factors must vanish. The
second is carried to the first condition by applying $x\mapsto1-x$
to both marks, and the third by $x\mapsto x/(x-1)$. Both changes
permute $0,1,\infty$ and preserve criticality. We may take $b=a^2$.
Substitution gives
\[
 \Phi_b(a,a^2)=-
 \frac{(a^2-a-1)(a^2-a+1)(a^2+a-1)(a^2+a+1)}
 {a^4(a-1)^2(a+1)^2}.
\]
The denominators are nonzero on the chart. A zero of $a^2-a+1$
annuls $A_5$, and a zero of $a^2+a+1$ annuls $A_1$. For either
of the remaining quadratics, reducing the numerator of
$4\Phi(a,a^2)^2-125$ modulo that quadratic gives zero. This forces
$t^5=1$. This proves smoothness also at $\varphi=0$.
The calculations are polynomial identities after clearing
denominators. They can be checked with \texttt{III\_symbolic.py}.
Together with boundary transversality, the relative Jacobian test
gives smoothness of the chosen family over $B$. Indeed the equation
over $B$ is $G-\varphi J=0$ for the chosen sign. Multiplying the two
conjugate factors would introduce a double fibre at the branch.

\smallskip
\noindent\emph{Lines with colliding marks.}
We check extension over the boundary. If one coordinate vanishes
identically, independence of distinct fifth powers forces the other
four to occur in cancelling pairs. Such a line is isolated for
$t\ne0$. Indeed the restricted partials span $u^4,v^4,u^2v^2$ and
their linear multiples span all binary quintics. Thus the relative
scheme near this line is just the constant section by the implicit
function theorem. More precisely the Grassmannian of lines
has dimension six and the six coefficients of the restricted quintic
are local equations. Variations of its five linear forms give the
linear multiples just described. Infinitesimal changes of basis on
the line act by zero on the identically vanishing restriction, so
this is the differential on the Grassmannian itself.

Suppose now that none of the five coordinate forms is identically
zero. There must be at least two distinct marks, since the forms
span a two-dimensional vector space. Exactly two distinct marks
would make the right side of the line equation a nonzero mixed
monomial and the left side a sum of pure fifth powers in a suitable
frame. With three distinct marks the product is, up to scale
and change of variables, $u^3v(u+v)$ or $u^2v^2(u+v)$. Its mixed
terms cannot equal those of a multiple of $(u+v)^5$. With four
distinct marks the forms can be taken proportional to
$u,u,v,u+v,u+cv$. Comparing the mixed terms of
$u^2v(u+v)(u+cv)$ with those of
$X(u+v)^5+Y(u+cv)^5$ forces $c^2-c+1=0$.
Indeed the four normalized coefficients
$1/5,(1+c)/10,c/10,0$ obey the recurrence with roots $1,c$.
Writing these coefficients as $d_1,\ldots,d_4$, one has
$d_h=X+Yc^h$ up to a common factor. The identity
$d_3=(1+c)d_2-cd_1$ gives $c=1+c^2$.
For a fixed configuration there are only finitely many lifts. After
product normalization the four distinct powers are linearly
independent, so a solution fixes the three
singleton fifth powers and the sum of the two fifth powers at the
repeated mark. After choosing the three singleton roots, the equation
$t\prod_i c_i=1$ fixes the product of the repeated coefficients.
To see finiteness directly, if $S$ is that sum and $P$ the
product of the two undetermined coefficients, their fifth powers
are roots of $X^2-SX+P^5$. Even when its discriminant vanishes,
there are only finitely many lifts. This argument counts
geometric points and makes no smoothness assumption on the
scheme cut out by the collision equations.

\smallskip
\noindent\emph{Extension of the finite cover.}
Take the reduced closure of the open torsor in the relative scheme of
lines over $B$. The configuration map extends across a single
collision by attaching the unique three-pointed tail, or equivalently
by the usual cross ratios. In a chart where the colliding labels
are the last two, the first three still give a frame. The minor formulas extend to $a=b$ away from $0,1,\infty$ and
agree on overlaps by density. Explicitly, in a local frame write
$\pi_{ij}$ for the determinant of the two restricted coordinate
forms, in the indicated order. The open condition for the first
three to frame the line is $\pi_{12}\pi_{13}\pi_{23}\ne0$.
For the forms $(c_i l_i)$ above one obtains
\[
 a=\frac{\pi_{14}\pi_{23}}{\pi_{13}\pi_{24}},\qquad
 b=\frac{\pi_{15}\pi_{23}}{\pi_{13}\pi_{25}},\qquad
 a-b=\frac{\pi_{12}\pi_{23}\pi_{45}}
               {\pi_{13}\pi_{24}\pi_{25}} .
\]
The denominators stay nonzero at the collision of labels four and
five. Indeed $\pi_{45}=c_4 c_5(a-b)$, $\pi_{1h}=-c_1c_h a_h$
and $\pi_{2h}=-c_2c_h$ for $(a_3,a_4,a_5)=(1,a,b)$ and
$h=3,4,5$. These expressions also show that the last minor cuts
out the collision with its full multiplicity. We can move the
colliding pair to the last two positions by an even permutation.
The equation $G-\varphi J=0$ then extends by closedness, so the
collision lies over a base point, including when $\varphi=0$. The isolated constant sections cannot
enter the closure by the preceding differential calculation. The preceding checks show that the map to
the family of $W(\varphi)$ is proper and quasi-finite, hence finite.
The $H$-action is free even at the boundary. An element stabilizing a
line there fixes at least four marks on the line, hence acts trivially
on it, forcing all five diagonal entries equal. The quotient is finite
and birational over the smooth family of $W(\varphi)$, thus is that
family. Here the quotient is integral since it is the reduced closure
of the irreducible open quotient. Consequently the whole cover is
finite \'{e}tale of degree $125$. Here we use the finite free-action
quotient theorem \cite[Tag 07S7]{Stacks} for a finite constant
group acting on a quasi-projective scheme, and the finite
birational criterion \cite[Tag 0AB1]{Stacks}. The open quotient
is integral because the base is connected and the smooth proper
family has connected fibres.
In more detail, the finite quotient maps finitely to the pencil
curve family, as can be checked on affine opens by taking
invariants of finite algebras. Its image is closed and contains
the dense distinct-mark chart. Its structure sheaf is reduced
since it is locally a subring of a reduced ring. The irreducibility
of the open quotient therefore suffices to apply the finite
birational criterion to the smooth, hence normal, target. Every irreducible component of the
reduced closure meets this open by definition. Every curve of lines meets the
distinct-mark locus by the finiteness checks. At any given parameter
the cover supplies precisely the closure of that locus for the chosen
sign, since \'{e}taleness excludes extra components over boundary points.

The use of a reduced closure here is important at the branch.
If $W^\circ$ denotes the distinct-mark open, the finite cover
already constructed is smooth over $B$ and its complement over
$W\setminus W^\circ$ is finite on each fibre. Consequently every
component of a fibre contains a dense open from the prescribed
torsor. The closed immersion into the relative Grassmannian remains
a closed immersion on the fibre, and smoothness makes that fibre
reduced. Thus the fibrewise reduced closure and the fibre of this
closure agree even when the two signs coalesce.

\smallskip
\noindent\emph{Connectedness and Pl\"ucker degree.}
The Pl\"ucker section $\pi_{ij}$ vanishes precisely over $E_{ij}$.
Locally there, the cross ratio
$\pi_{ij}\pi_{kl}/(\pi_{ik}\pi_{jl})$ for distinct $i,j,k,l$ is an
equation for the boundary with all three other minors nonzero.
Thus the Pl\"ucker degree of any connected component of covering
degree $d$ is $2d$. Indeed the minor cuts out the pullback
of the two boundary points with their intersection multiplicities.
The curve is already embedded as a reduced closed curve of the
Grassmannian since it is a fibre of this closed family over $B$. The deck group $H$ acts transitively on the
components, so their stabilizer is a common $A_5$-stable subgroup.
As an $\F_5[A_5]$-module $H$ is irreducible. Subtract a three-cycle
translate of a nonconstant zero-sum vector, choosing three entries
which are not all equal. The difference is nonzero and supported on
those three entries. Two of the three values differ, since their sum
is zero. Subtract the translate exchanging these two entries and also
the two unused positions. This gives a nonzero multiple of a coordinate
difference, whose even translates span $H$. If the stabilizer were
trivial each component would therefore be a copy of $W(\varphi)$
embedded with degree two in Pl\"ucker space. A line
bundle of degree two on a smooth curve has at most three sections
by successive evaluation at points. Thus the image spans at most
a plane, where an integral conic has genus zero.
So $d=125$. The degree is $250$, and Riemann--Hurwitz gives
$2g(C)-2=125(2\cdot6-2)=1250$, or $g(C)=626$.
For two distinct values of $\varphi$ their interiors are disjoint
by the equation for $\Phi$. At a coincident value the preceding
construction concerns a single sign and supplies the full reduced
curve since the collision locus is finite.
\label{idx:en1}\end{proof}

The parameter curve has only one end above the Fermat point.
It remains to identify the fibre there with its scheme structure.
Its support alone would leave the specialization of the operator
undetermined. The degree gives the generic multiplicities, and
the arithmetic genus detects any additional punctual structure.

\begin{lem}[Limit of one component]\label{line:limit}
Let $b_0$ be the unique point over $t=0$ on the smooth completion
of $B$. Take the scheme-theoretic closure of $\mathcal C$ over
the local ring at $b_0$. Its special fibre $Y$ is reduced, with
\[
 Y=\bigcup_{\substack{i<j\\r^5=-1}}Y_{ij,r},\qquad
 Y_{ij,r}\simeq F_{ij}
   =D_0\cap\{x_i=x_j=0\}.
\]
Here $Y_{ij,r}$ consists of lines from the vertex $x_i=r x_j$
on the coordinate line to points of $F_{ij}$. There are exactly
$375$ ordinary nodes and no other singularities. Under local
parallel transport on the ambient third cohomology,
\[
   \operatorname{sp}(\beta\alpha)
       =\sum_{i<j}\sum_{r^5=-1}\beta_{ij,r}\alpha_{ij,r},
\]
where each summand uses the incidence on the indicated component.
\end{lem}

\begin{proof}\label{proof:loc2}\phantomsection\label{idx:st2}
A line on $D_0$ is a relation between five binary fifth powers.
For each distinct proportionality class of nonzero forms its
coefficients must cancel, by Vandermonde independence. At least two
classes are needed, so one class is a pair. Thus every line joins
a vertex $v_{ij,r}$ in the $ij$-coordinate line, with $x_i=r x_j$,
$r^5=-1$, to a point of the plane curve
\[
 F_{ij}=\{x_i=x_j=0,\ \textstyle\sum_{k\ne i,j}x_k^5=0\}.
\]
For fixed $i,j,r$ this is a copy of $F_{ij}$ in a linear Pl\"ucker
plane, by wedging with the fixed vertex. Two different families meet
only for disjoint pairs, in the line joining their vertices.
The intersection is an ordinary node of the reduced union. Indeed
the tangent directions in the Grassmannian deform opposite vertices
towards the fifth coordinate and are independent. There are
$15\cdot25=375$ such nodes and no triple intersections.
Explicitly let $L=\langle v_{ij,r},v_{kl,s}\rangle$ in
$\C^5$ and let $e_h$ be the unused coordinate. On $F_{ij}$
at $v_{kl,s}$ the coordinate $x_h$ is a parameter, after
normalizing $x_l=1$, since $5s^4\ne0$. Differentiating the
equation gives $dx_k=0$ there. In
$\operatorname{Hom}(L,\C^5/L)$ the tangent vectors, evaluated
on the indicated ordered basis, are therefore
$(0,\bar e_h)$ and $(\bar e_h,0)$. They are independent. Thus the scheme intersection of
these two branches has zero tangent space and is the reduced point
by Nakayama's lemma. The completed ring of the union is
$\C[[x]]\times_{\C}\C[[y]]=\C[[x,y]]/(xy)$ by the exact sequence
for the intersection of two ideals. The factor $15$ counts the
unused position and the three partitions of the other four.

These intersections exhaust the singular locus of the reduced
configuration. Indeed a line belonging to two different families
has two proportionality classes of size at least two. If the
designated pairs overlap, their three entries are proportional and
the two pairwise cancellations leave one nonzero fifth power in
that class, which is impossible. For disjoint pairs the remaining
coordinate must vanish identically. Each cancellation then fixes
the corresponding vertex uniquely, excluding a third branch.

Take the scheme-theoretic closure of the chosen family over the local
discrete valuation ring. It is flat by torsion-freeness, hence has
special degree $250$. Its special one-cycle is invariant under
$H\rtimes A_5$, which is transitive on the fifty curves. Even
permutations move the pair and a diagonal scaling, compensated in a
third coordinate, moves the vertex. Since the Hilbert polynomial
is linear with positive leading coefficient, the special fibre
has a one-dimensional component. Each such component must be one
of the fifty curves by the classification of lines. Transitivity
therefore puts all fifty in the support with one common generic
length $m$. Each has degree five in its Pl\"ucker plane, so
$250=50\cdot5m$ gives $m=1$. Write $Z$ for the special scheme
and $Y$ for the nodal union. The relative scheme of lines is
closed in the Grassmannian, and its entire geometric Fermat fibre
has support $Y$. This excludes isolated points outside $Y$ and
proves $Z_{\rm red}=Y$.
For the normalization $\nu$ the local fibre product just computed
gives
\[
 0\longrightarrow\mathcal O_Y\longrightarrow
 \nu_*\mathcal O_{\widetilde Y}
 \xrightarrow{\ (f_+,f_-)\mapsto f_+(0)-f_-(0)\ }
 \bigoplus_{e\ {\rm node}}\C_e\longrightarrow0.
\]
Twist by $\mathcal O(m)$ and apply Riemann--Roch on each
smooth component. The Hilbert polynomial is
\[
  P_Y(m)=50(5m+1-6)-375=250m-625=250m+1-626=P_Z(m).
\]
The kernel of $\mathcal O_Z\to\mathcal O_Y$ is supported on
finitely many points by the generic lengths. Its Hilbert polynomial
is its length, now zero. This also excludes embedded points.

\smallskip
\noindent\emph{The limit of the incidence correspondence.}
For the last assertion use the correspondence on $D_t\times D_t$
obtained by pushing forward
\[
                 [\,U\times_C U\,]\quad\text{by }(q,q).
\]
It acts as $\beta\alpha$ by flat base change and the projection formula.
With $p_1,p_2$ the two maps to $U$, the action is
$q_*p_{2*}p_1^*q^*=q_*p^*p_*q^*$, fixing the order of pullback and
pushforward.
Over the closure this construction is a product of two projective-line
bundles over the varying curve. Specialization commutes with flat
pullback and proper pushforward. The special fundamental cycle is
therefore the sum of the fifty cycles computed on the normalizations.
The space of pairs over each node has dimension two, whereas
the correspondence has dimension three. No cycle of the required
dimension is lost in passing from the special curve to its
normalization. The class on the smooth
proper family of products specializes by the usual cycle-class
compatibility, equivalently by restricting the class over a small
complex disc. This argument needs no smoothness of the curve family
at zero. More precisely, intersect the total cycle with the smooth
ambient fibre by its Cartier equation. Flatness gives exactly the
fundamental cycle of the scheme fibre with its generic lengths.
Compatibility with proper image is the specialization formula
\cite[\S20.3]{Fulton}. In cohomology the Gysin restriction of the
cycle is the ordinary restriction of its dual class. The smooth
proper family of threefold products over the disc is topologically
locally trivial, so restrictions of that class correspond by
parallel transport.
\label{idx:en2}\end{proof}

\subsection{The five cones for a coordinate pair}

For the rest of the calculation on $D_0$ fix $i,j$ and abbreviate
$F=F_{ij}$. Let $\alpha_r,\beta_r$ denote the maps for the cone
with vertex $v_{ij,r}$, identifying the five bases with $F$.
Let $P_{ij}$ be the average of the order-five group scaling $x_i,x_j$
by a common fifth root of unity while leaving the other coordinates
fixed. This group acts on $D_0$ and need not act on $D_t$ for $t\ne0$.

\begin{lem}[The incidence matrix of a coordinate pair]\label{line:cones}
Fix $1\le i<j\le5$ and write $F=F_{ij}$. For all $r,s\in\C$
with $r^5=s^5=-1$, the incidence maps of the two cones satisfy
\[
 \alpha_r\beta_s=
 \begin{cases}
  -4\,\mathrm{id},&r=s,\\
  \mathrm{id},&r\ne s
 \end{cases}
 \quad\text{on }H^1(F,\Z)(-1).
\]
For $g_{ij}$ scaling the two coordinates by a primitive fifth root,
\[
 \sum_{r^5=-1}\beta_r\alpha_r
       =-\sum_{a=0}^4(g_{ij}^a)^*=-5P_{ij}
   \quad\text{on }H^3(D_0,\Z).
\]
The sum of the five cylinder images over $\Q$ is the $48$-dimensional
$g_{ij}$-fixed space. The kernel of their direct-sum map over $\Q$
is the diagonal copy of $H^1(F,\Q)(-1)$.
\end{lem}

\begin{proof}\label{proof:loc3}\phantomsection\label{idx:st3}
The cones are the hyperplane sections $x_i=r x_j$. Distinct ones
meet along $F$, away from both vertices. At a point of $F$ the
differential of the Fermat equation involves only the remaining
three coordinates, with at least one nonzero coefficient.
Consequently $d x_i-r\,d x_j$ and $d x_i-s\,d x_j$ in an affine
chart are independent on the threefold for $r\ne s$. Each incidence
surface maps isomorphically onto its cone off the vertex. Their
fibre product is therefore the transverse common base section. The
two projections of this section to $F$ are the identity. Pulling
back a Gysin class transversally and integrating this section along
the other ruling gives $\alpha_r\beta_s=\mathrm{id}$ with the
complex orientation. Explicitly, writing $q_r,p_r$ for the two
maps on the $r$th surface and $i_r$ for its base section, the
transverse pullback and pushforward read
\[
 q_r^*(q_s)_*p_s^*z=(i_r)_*i_s^*p_s^*z=(i_r)_*z,\qquad
 (p_r)_*(i_r)_*z=z.
\]
The pullback is transverse on the whole fibre product since neither
vertex belongs to the other cone.

\smallskip
\noindent\emph{Self-intersection at the vertex.}
For the self-pairing blow up
the vertex, writing $\rho:\widehat D\to D_0$ and $E$ for the exceptional
divisor. The incidence surface is the smooth strict transform $S$ of
the cone, with ruling $p:S\to F$ and inclusion $j:S\hookrightarrow
\widehat D$. Indeed the blow-up records the direction in the base plane.
Its divisor class is
\[
                [S]=\rho^*c_1(\mathcal O_{D_0}(1))-5[E].
\]
In the affine chart $x_j=1$ the three remaining coordinates are
regular parameters at the vertex. The equation $x_i-r$ is a unit times
the sum of their fifth powers, proving multiplicity five.
Indeed with $y=x_i-r$ the equation is
\[
 y\bigl(5r^4+10r^3y+10r^2y^2+5ry^3+y^4\bigr)
                   =-\sum_{k\ne i,j}x_k^5.
\]
A chart of the blow-up sets $(x_k)_{k\ne i,j}=z(1,a,b)$.
The fibre over the vertex on $S$ is then $z=0$ and
$1+a^5+b^5=0$. The latter equation, independent of $z$,
is exactly that of the base direction. These charts identify
$S$ with $\PP_F(\mathcal O_F v_{ij,r}\oplus\mathcal O_F(-1))$
and exhibit the exceptional section with multiplicity one. A ruling
meets $E$ once, so $\deg_{\rm ruling}N_{S/\widehat D}=1-5=-4$.
Blowing up a point introduces no third cohomology. Indeed,
excision identifies the relative groups for $(\widehat D,E)$
and $(D_0,\{v_{ij,r}\})$, and in the exact sequence of the first
pair $H^2(\widehat D)\to H^2(E)$ is onto by the exceptional class
while $H^3(E)=0$. Thus $\rho^*$ is an isomorphism in degree three
and $\rho_*$ its inverse by degree one. Self-intersection
\cite[\S6.2]{Fulton} gives
\[
 p_*j^*\rho^*\rho_*j_*p^*z
       =p_*\big(c_1(N_{S/\widehat D})\,p^*z\big)=-4z .
\]

\smallskip
\noindent\emph{Characters of the fixed space.}
Write $b$ for the sum of the five maps $\beta_r$ on the direct sum
of the source spaces and $a$ for its transpose. The image of $b$ is
fixed by the simultaneous scaling, since this fixes the family
parameter and preserves its rulings. The fixed space has dimension
$48$. Indeed the Fermat residue characters of
$\mu_5^5/\mu_5$ on $H^3$ are exactly
\[
 (a_1,\ldots,a_5),\quad 1\le a_k\le4,\quad
                     \textstyle\sum a_k\equiv0\pmod5,
\]
each once. For later use we check this character rule in every degree $d\ge3$
for the Fermat threefold, replacing $5$ by $d$ in the character
conditions. For a diagonal element let $r_\lambda$ count the entries
equal to $\lambda\in\mu_d$. Its fixed locus consists of Fermat
sections in the corresponding coordinate subspaces. In $r$ coordinates
the Euler characteristic of the section is
$r+((1-d)^r-1)/d$ by expanding
$(1+h)^r/(1+dh)$ for its tangent Chern class and integrating
$h^{r-2}$ to $d$. The formula also gives zero for $r=0,1$.
For this finite diagonal action the topological Lefschetz number
is the Euler characteristic of the fixed set. Indeed, after
barycentric subdivision of an equivariant triangulation, a simplex
preserved setwise has each vertex fixed, since its vertices correspond
to faces of distinct dimensions in the original triangulation.
The trace on oriented simplicial chains therefore counts just the
fixed simplices. The alternating sum of these traces is unchanged
on passing to cohomology by additivity in the exact sequences of
cycles and boundaries. The four even classes are fixed, and the remaining
cohomology is in degree three by weak Lefschetz and duality. Hence
the trace on middle cohomology is
\[
 4-\sum_{\lambda\in\mu_d}
 \left(r_\lambda+\frac{(1-d)^{r_\lambda}-1}{d}\right)
  =\frac1d\sum_{\lambda\in\mu_d}(d-1)^{r_\lambda}(-1)^{5-r_\lambda}.
\]
The right hand side is the character sum over all five nonzero
exponents with sum zero modulo $d$. Indeed averaging over
$\lambda$ imposes this last condition, and summing over each
exponent gives $d-1$ at a matching entry and $-1$ elsewhere.
This proves the character rule.
For clarity, for the diagonal entries $z_k$ the averaging identity is
\[
 \frac1d\sum_{\lambda\in\mu_d}\prod_{k=1}^5
        \sum_{a=1}^{d-1}(z_k/\lambda)^a
   =\sum_{\substack{1\le a_k<d\\ \sum a_k=0\bmod d}}
                         \prod_k z_k^{a_k}.
\]
The right side is a sum of distinct characters of
$\mu_d^5/\mu_d$. This justifies using the rule with multiplicity
one also when $d$ is composite.

For example, the number of triples with nonzero residues and
sum zero is
\[
 \frac15\sum_{a=0}^4\Bigl(\sum_{b=1}^4\zeta_5^{ab}\Bigr)^3
   =\frac{4^3-4}{5}=12,
\]
where $\zeta_5$ is a primitive fifth root. The same computation
with exponent five gives $(4^5-4)/5=204$, accounting for the full
third Betti number.

Returning to degree five, fixing $a_i+a_j=0\bmod5$ gives four choices for
the pair and twelve for the remaining triple. On the other hand
$ab$ is the all-ones matrix minus five times the identity on the five
copies of $H^1(F)(-1)$. Its rank is $4\cdot12=48$. Thus $b$ fills
the fixed space and $\ker b=\ker(ab)$ is the diagonal. It follows
that $ba=-5$ on the image of $b$, and $ba=0$ on its orthogonal
complement by transposition. Explicitly, $bJ_5=0$ for
the all-ones matrix, so $bab=b(J_5-5I_5)=-5b$. If $x$ is
orthogonal to $\operatorname{im} b$, then $ax$ pairs trivially
with every element of the source of $b$, hence is zero. The
average $P_{ij}$ has these same two rational summands, by
invariance of the threefold pairing. The operator $-5P_{ij}$ is the negative integral norm. The two
integral endomorphisms agree after extension to $\Q$, hence agree
already over $\Z$ because $H^3(D_0,\Z)$ is torsion-free.
\label{idx:en3}\end{proof}

\subsection{Eigenvalues, trace and integral image}

A character can occur in several of the fixed spaces just computed.
Counting the pairs accounts for both eigenvalues. To prove the
integral statement we will use the individual commuting projections
before adding them, since summation obscures their integral images.

\begin{proof}[Proof of Theorem~\ref{line:main}]\label{proof:loc4}\phantomsection\label{idx:st4}
By Lemmas~\ref{line:limit} and~\ref{line:cones} the eigenvalue on a
Fermat character $a$ is $-5m(a)$, where
\[
 m(a)=\#\{i<j:a_i+a_j=5\}.
\]
The four constant characters have $m=0$. Up to negation and
permutation the table lists all remaining characters.
\[
\begin{array}{c|c|r|r|c}
 a& a-\mathbf 1&\text{permutations}&m(a)&\text{projector}\\ \hline
 (4,3,1,1,1)&(3,2,0,0,0)&20&3&e_A\\
 (3,2,2,2,1)&(2,1,1,1,0)&20&3&e_A\\
 (4,2,2,1,1)&(3,1,1,0,0)&30&2&e_B\\
 (3,3,2,1,1)&(2,2,1,0,0)&30&2&e_B
\end{array}
\]
Indeed one can negate to make the sum $5$ or $10$. In the latter
case subtracting one gives a partition of five with entries at most
three. The nonconstant vectors in the second column and their
permutations have distinct restrictions to $H$. To preserve their sum
under translation by $k\in\{1,2,3,4\}$, exactly $k$ entries must wrap
around. For $k=1$ this would require a four, and for $k=2,3$ the
wrapping entries alone have sum at least $k(5-k)=6$.
For $k=4$ the zero entry would become four. Negation of the first
pattern fixes it up to permutation. For the next three patterns,
negate and add the constants $2,1,2$, respectively, to recover
their permutation orbits. Doubling interchanges the two patterns
within each type, up to permutation and translation. Thus each of the hundred
nontrivial $H$-characters occurring here has multiplicity two and
the value of $m$ is constant on its two lifts. This proves the claimed
endomorphism on $D_0$. In the smooth family the $H$-projectors are
flat, so Lemma~\ref{line:limit} transports the equality to $B$.

Here the treatment of the trivial character is separate. A
tuple of the full diagonal group restricts trivially to $H$ if
and only if it is constant, by testing on the coordinate differences.
For all other tuples, the $20+20+30+30=100$ restrictions obtained
from the sum-ten representatives occur once more by negation.
Thus $4+2\cdot100=204$ accounts for the full rank and no additional
isotypic component can contribute to the kernel. In particular
\[
 \operatorname{rank}(\beta\alpha)=80+120,\qquad
 \operatorname{tr}(\beta\alpha)=-15\cdot80-10\cdot120 .
\]

To spell out this continuation, the difference of the two
endomorphisms is a section of $\operatorname{End}(R^3f_*\Q)$
on $B$, where $f$ is the pulled-back threefold family.
On a punctured disc about the Fermat point the local system
extends constantly over the disc because $D_0$ is smooth.
Lemma~\ref{line:limit} computes the value of that section in the
extended system. It is zero, hence the section vanishes on the
connected base. In particular no division by a ramification
index occurs when $\varphi=0$.

\smallskip
\noindent\emph{Nondegeneracy and the kernel.}
The image of $\alpha$ is a rational Hodge substructure of
$H^1(C)(-1)$ because it is induced by incidence. It is
nondegenerate for the cup pairing. Indeed the untwisted complex
subspace is the direct sum of its $(1,0)$ part and the conjugate
part, and $i\int_C\omega\wedge\overline\omega>0$ for any nonzero
holomorphic one-form, summing over components if necessary. Thus
if $\beta\alpha x=0$, the vector $\alpha x$ is both in the image
and orthogonal to it, proving $\ker(\beta\alpha)=\ker\alpha$.
Transposition gives $\operatorname{im}\beta=(\ker\alpha)^\perp=M$.
In particular, with twists restored,
\[
 \begin{split}
 M(1)&\xrightarrow{\ \alpha\ }H^1(C)
   \xrightarrow{\ \rho_C=-(e_A/15+e_B/10)\beta\ } M(1),\\
 \rho_C\alpha|_{M(1)}&=(e_A+e_B)|_{M(1)}=\mathrm{id}_{M(1)}.
 \end{split}
\]

\smallskip
\noindent\emph{Field of definition of the retraction.}
We spell out the descent of this splitting. Over the function
field $K=\Q(t,\varphi)$ the configuration equations and the closed
family in Lemma~\ref{line:families} give the curve and the universal
incidence $[U]\in\CH^2(C\times D_t)$. Over $K(\zeta_5)$ the graph
sums defining $e_A,e_B$ are fixed under Galois, since conjugation
raises every group element to a common invertible power and the
character lists are stable. Taking the field trace of the graph
sum and dividing by the extension degree gives the corresponding
cycle over $K$ with rational coefficients. Both arrows are therefore
realized by algebraic correspondences over $K$. Betti--\'etale
comparison with finite coefficients and its inverse limit respect
cup products, cycle classes, trace and these correspondences
\cite[Theorem~21.5 and \S\S23--24]{Milne}.
Embedding a field of definition of finite type over $\Q$ into
$\C$ proves the identities on the geometric generic fibre and on
each characteristic-zero fibre, by invariance under extension of
algebraically closed fields. This is a splitting in cohomology.
The calculation makes no assertion that the composite equals a
projector modulo rational equivalence.

\smallskip
\noindent\emph{An integral right inverse away from five.}
For the integral assertion put $L=H^3(D_0,R)$, a free module by
Lefschetz and duality. The ten commuting projectors $P_{ij}$ have
joint complement $e_0$ by the table. In any ordering $P_1,\ldots,P_{10}$
we therefore have, integrally over $R$,
\[
  1-e_0=1-\prod_{\nu=1}^{10}(1-P_\nu)
        =\sum_{\nu=1}^{10}P_\nu\prod_{\mu<\nu}(1-P_\mu).
\]
Lemma~\ref{line:cones} places every $P_\nu L$ in the image of the
integral cylinder over $R$. This gives \eqref{line:away5} at zero.
In fact for the pair indexed by $\nu$ let $a_\nu,b_\nu$ be the
column of pullbacks and row of cylinders of Lemma~\ref{line:cones}.
Then $b_\nu a_\nu=-5P_\nu$. A preimage of $x\in(1-e_0)L$
in the direct sum has explicit entries
\[
             -\tfrac15 a_\nu\prod_{\mu<\nu}(1-P_\mu)x .
\]
Summing their images is the preceding telescoping identity. This
is the point at which denominators two and three disappear, even
though the displayed rational retraction separately uses both.

To transport the inclusion, apply Poincar\'e duality and represent
generators of $H_1$ of each normalized Fermat component by loops
avoiding its finitely many nodes. The flat family is smooth in a
neighbourhood of each such compact loop, since the special fibre
is reduced and smooth there. Lift a short radial path on the base
by a smooth horizontal vector field on that neighbourhood. This moves
the loop into a nearby smooth fibre. The oriented $\mathbb P^1$-bundles
over these moving loops trace a bordism in the threefold family along
the path. Their images therefore represent parallel translates of the
same integral homology classes. These classes are exactly the images
under $\beta$ by duality. Hence the nearby image contains
$(1-e_0)H^3(D_t,R)$, and the reverse inclusion holds by the rational
identity. Since incidence over $B$ gives maps of integral local
systems, the assertion holds everywhere on $B$, including $\varphi=0$.
Over $R$, $e_0$ splits $L_t\otimes R$ orthogonally, so each
of the two summands has perfect restricted pairing. The surjection
onto the second splits as a map of free $R$-modules. Its transpose
is a split injection, giving saturation even at two and three. This proves Theorem~\ref{main:A}.
\label{idx:en4}\end{proof}

\begin{rem}[Independent intersection check]\label{line:trace}
For $t=0$ all integrals below sum over the normalized components.
Let $\xi=q^*c_1(\mathcal O(1))$ and let $h$ denote the Pl\"ucker class
on $C$. Then $\int_U\xi^2=\int_U\xi p^*h=250$ and
$c_1(T_{U/C})=2\xi-p^*h$. In fact $U=\PP(\mathcal S|_C)$
parametrizes lines in the tautological rank-two bundle $\mathcal S$
on the Grassmannian, with $c_1(\mathcal S|_C)=-h$. The projective
bundle formula gives $p_*\xi=1$, $p_*\xi^2=h$ and the relative
Euler sequence gives the indicated first Chern class. In the excess formula \cite[\S6.3]{Fulton}, the inverse image of the diagonal of
$D_t\times D_t$ in $U\times_C U$ is $U$, with excess bundle
$q^*T_{D_t}/T_{U/C}$. The diagonal normal of
$U$ in $U\times_C U$ maps by the derivative along the ruling
to the diagonal normal of $D_t$. It is a subbundle because each
ruling embeds, even at a contracted section of a cone. The tangent
sequence of the quintic gives $c_1(T_{D_t})=0$ and
$c_2(T_{D_t})=10c_1(\mathcal O(1))^2$, by expanding
$(1+\xi)^5/(1+5\xi)$ after pullback. Write $E$ for the excess
bundle. Then $c(E)=q^*c(T_{D_t})/(1+2\xi-p^*h)$ and
$\int_U(2\xi-p^*h)^2=4(250)-4(250)+0=0$.
Its second Chern number is
\[
 \int_U\bigl(10\xi^2+(2\xi-p^*h)^2\bigr)=2500 .
\]
By the K\"unneth formula for the diagonal this is
$\sum_j(-1)^j\operatorname{Tr}(\beta\alpha\mid H^j(D_t))$,
where $(-1)^j$ comes from moving the two dual factors past
one another in real dimension six. In even
cohomology it vanishes in degrees zero and six and acts by $250/5=50$
in degrees two and four by the projection formula. Indeed
$\alpha$ sends the hyperplane to $1$, and $\beta(1)$ has
degree $250$, hence is $50$ times the hyperplane. Duality gives
the same scalar in degree four, while $\alpha$ vanishes in degrees
zero and six by dimension. Thus the trace
in degree three is $100-2500=-2400$, equal to $-15\cdot80-10\cdot120$.
\end{rem}

\section{The integral defect at five}\label{line:five}

Let $L_t=H^3(D_t,\Z)$ and $M_{\Z,t}=L_t\cap M$.
Equivalently $M_{\Z,t}=(L_t^H)^\perp$. At the Fermat point set
$L=L_0$. Denote by $g_{ij}$ the simultaneous scaling used to define
$P_{ij}$ in Lemma~\ref{line:cones} and put $U_{ij}=L^{g_{ij}}$.
These cyclic groups belong to the larger Fermat symmetry group.
They are different from subgroups of $H$ used to extract the mirror
lattice.

Two index questions arise at the Fermat point. For a single
pair we can calculate the discriminant of the fixed lattice
from the topology of the fixed locus. The second question
concerns the sum of the ten primitive lattices. Here we must keep
their relative positions inside the same integral module.

\begin{prop}[The normalized Fermat cylinder]\label{line:defect}
For every $i<j$, fix a fifth root $r_0$ of $-1$. The four remaining
cone maps give an integral isomorphism
\[
  \bigoplus_{\substack{r^5=-1\\r\ne r_0}} H^1(F_{ij},\Z)(-1)
    \xrightarrow{\ \sum_r\beta_{ij,r}\ } U_{ij}=L^{g_{ij}} .
\]
If $N$ is the image of the cylinder on the disjoint union of the
fifty smooth components, then
\[
 N=\sum_{i<j}U_{ij}\subset M_{\Z,0},\qquad
        M_{\Z,0}/N\simeq(\Z/5\Z)^{26}.
\]
For any smooth fibre with $t\ne0$ and any one moving component $C$,
parallel transport along a path from the Fermat limit induces a
surjection
\[
 M_{\Z,0}/N\twoheadrightarrow M_{\Z,t}/\beta H^1(C,\Z)(-1).
\]
This last bound concerns loops on the normalization only.
\end{prop}

\begin{proof}\label{proof:loc5}\phantomsection\label{idx:st5}
For a fixed pair abbreviate $g=g_{ij}$, $U=U_{ij}$ and
$\nu_g=1+g+\cdots+g^4$. The integral image for this pair is spanned
freely by the images of any four cones. Indeed the sum of the five
maps is zero rationally by Lemma~\ref{line:cones}, hence integrally,
and four are independent. Their Gram matrix is the tensor product
of $J_4-5I_4$ with the unimodular curve pairing, where $J_4$ has
all entries one. The absolute determinant is
$(5^3)^{12}=5^{36}$. This sublattice has full rank in $U$.

Since $U$ is primitive in the unimodular $L$, orthogonal projection
of $L$ onto $U_{\Q}$ has image $U^\vee$. In particular
$\nu_g L=5U^\vee\subset U$. Write $5^c=|U^\vee/U|$.
Then $c$ is the rank of $\nu_g$ on $L/5L$, and
$U/\nu_g L$ has order $5^{48-c}$. To see all these
claims, extend an integral basis of $U$ to one of $L$. Each integral
functional on $U$ extends to $L$, hence is pairing with some $x\in L$.
The restriction is represented by $\nu_g x/5$ on $U$, proving the
projection statement. Now $5U^\vee\subset U$ shows that $U^\vee/U$
is killed by five, while $U\cap 5L=5U$ by primitivity. Thus
$\operatorname{im}(\nu_g\bmod 5)=5U^\vee/5U\simeq U^\vee/U$,
which proves the two size assertions.

In particular the pair index is determined once the group
$U/\nu_gL$ is known. Indeed for the cone image $V'\subseteq U$
the determinant comparison gives
\[
    [U:V']^2=5^{36-c},\qquad
    5^{36-c}=|U/\nu_g L|\,5^{-12}.
\]
In the first identity the exponent $36$ comes from the eigenvalues
$-1,-5,-5,-5$ of $J_4-5I_4$ and the rank $12$ of the unimodular
factor. The topological calculation below evaluates the second
quantity independently of any matrix for $L$.

\smallskip
\noindent\emph{The discriminant of a single pair.}
We first verify $c=36$ geometrically. Let $G=\langle g\rangle$.
In high odd total degree the integral Borel spectral sequence
\[
 E_2^{a,b}=H^a(G,H^b(D_0,\Z))
               \ \Longrightarrow\ H_G^{a+b}(D_0,\Z)
\]
has only the row $b=3$ nonzero, with group $U/\nu_g L$ by the
two-periodic cyclic resolution. We use the multiplicative
cohomology Serre sequence for $D_0\to EG\times_G D_0\to BG$,
with the action on fibre cohomology as local coefficients \cite[Theorem~67.2]{Miller}.
For a cyclic group the alternating coboundaries on a coefficient
module are $g-1,\nu_g$ starting in degree zero
\cite[\S1.10]{Sharifi}. This follows directly from the kernels
of the two multiplications in $\Z[G]$, namely the norm line and
the augmentation ideal. For trivial $\Z$ coefficients the odd
groups vanish and every positive even group is $\Z/5$.
In high odd total degree $n$ the only remaining term is therefore
$(n-3,3)$, with $n-3$ positive and even. In fact the sequence degenerates at
$E_2$. The generators of the even rows lift equivariantly. Use the
unit, the linearized hyperplane bundle, a $G$-stable ruling line and
a fixed vertex, with equivariant Gysin classes for the last two.
The line and point are integral generators by degree. The line
may be any ruling from one of the fixed vertices to one fixed
point of the plane curve. The Gysin classes exist integrally by
the Thom construction for their equivariant complex normal bundles
in the Borel spaces. They restrict to the usual classes on the
fibre. In particular each column-zero generator of an even row is
a permanent cycle. Thus all
even rows have zero outgoing differentials, using multiplication
by base classes. At a first nonzero differential from row three,
the target row would be two or zero. Multiply by the dual even
generator of degree four or six, respectively. The source product
vanishes by fibre dimension and the target product is nonzero by
unimodularity, contradicting the derivation rule. More
explicitly, the only possible targets with $r\ge2$ of
$d_r^{a,3}$ are in rows $2,1,0$, of which row one vanishes.
At the first nonzero differential, multiplication by the indicated
class on the target induces the identity under the identifications
of the coefficient groups with $\Z$ in fibre degrees $2$ or $0$
and $6$. Thus even a nonzero torsion value stays nonzero. This
argument avoids any division by the hypersurface degree.

In high degrees restriction to $D_0^G$ is an isomorphism in Borel
cohomology. Indeed outside an invariant tubular neighbourhood of the
fixed locus, and on its boundary, the action is free. The two quotient
spaces have real dimension at most six. In degrees $n>7$ both
$H_G^{n-1}(\partial T)$ and $H_G^n(\partial T)$ vanish for the
invariant tube $T$, as does $H_G^n(D_0\setminus T^\circ)$.
Indeed the homotopy quotient of a free action maps to the ordinary
quotient with contractible fibres. The Mayer--Vietoris sequence
for the tube and exterior, thickened by collars, therefore gives
$H_G^n(D_0)\simeq H_G^n(T)\simeq H_G^n(D_0^G)$.
For odd $n>7$ the spectral sequence has a single surviving
graded piece, so this is an identification of groups and there is
no extension ambiguity. The fixed locus is the disjoint union of $F_{ij}$ and
five points. All cohomology groups of this fixed locus are free over $\Z$.
For odd $n>7$, K\"unneth with $BG$ has just one nonzero summand,
\[
 H_G^n(D_0^G,\Z)
    =H^1(F_{ij},\Z)\otimes H^{n-1}(BG,\Z)
    \simeq(\Z/5\Z)^{12}.
\]
The point components and the even cohomology of $F_{ij}$ would
require positive odd degrees on $BG$, which vanish. Consequently
$|U/\nu_gL|=5^{12}$ and $48-c=12$. The determinants of the
pair image and $U$ agree, proving equality.
Indeed for $V'$ the cone lattice the change-of-basis matrix
from its basis to one of $U$ has absolute determinant $[U:V']$.
Consequently
\[
   [U:V']^2=\frac{|\det V'|}{|\det U|}
            =\frac{5^{36}}{5^{48-12}}=1 .
\]
Here and below the determinant of a lattice means the determinant
of its pairing in an integral basis.

\smallskip
\noindent\emph{The sum of the ten fixed lattices.}
For completeness the following finite calculation determines the
joint index and independently checks $c$. Use the Pham presentation
in \cite[Corollary~2.2]{Looijenga}, identifying middle homology and cohomology by
duality. Put
\[
 \mathcal A=\bigotimes_{i=1}^4 \Z[u_i]/(1+u_i+u_i^2+u_i^3+u_i^4),
 \qquad T=u_1u_2u_3u_4,\qquad u_5=T^{-1}.
\]
Here the tensor product is over $\Z$. The lattice is represented by
$(1-T)\mathcal A$. In fact the presentation is cyclic with the
coordinate norms set to zero. The saturated submodule generated by
the norm of $T$ is precisely $\ker(1-T)$, as is seen over $\Q$ by
averaging. Since the target homology is torsion-free, the quotient
by this saturated submodule is the required lattice. Multiplication
by $1-T$ identifies this quotient with the indicated image.

One can check that the latter image is primitive without a rank
computation. Identify each factor with the augmentation ideal $I$
of $\Z[C_5]$ by $1\mapsto1-u$, where $u$ generates $C_5$.
The kernel of multiplication by $1-u$ on $\Z[C_5]$ is the norm
line, so this is an integral identification. On $I^{\otimes4}$
the diagonal generator acts as $T$. Put $\nu_T=\sum_{j=0}^4T^j$.
Then
\[
 \frac{\ker(\nu_T:\mathcal A\to\mathcal A)}{(1-T)\mathcal A}
  =\widehat H^{-1}(C_5,I^{\otimes4})
  \simeq\widehat H^{-5}(C_5,\Z)=0 .
\]
Here the two-periodic resolution identifies the first quotient,
and each augmentation sequence tensored with $I^{\otimes r}$
shifts the Tate degree down by one. Its middle term is free
for the diagonal action by $u^j\otimes v\mapsto
u^j\otimes u^{-j}v$ with the new action on the first factor only.
Odd Tate groups of the trivial torsion-free module $\Z$ vanish.
Thus $L=\ker\nu_T$ in $\mathcal A$, and $\mathcal A/L$ embeds
in a free group. In particular the reduction used below sees the
full lattice. Here and below
the shifts are the covariant actions in homology. Under duality
this inverts the cohomological pullbacks simultaneously and leaves
all norms unchanged.

Use the $256$ monomials with individual exponents $0$ through $3$.
For a column matrix $B$ let $B^+$ consist of its pivot columns
modulo five and the columns $B\widetilde K/5$, where $\widetilde K$
is any integral lift of a basis of $\ker(B\bmod5)$. Use the usual
basis expressing nonpivot columns in terms of pivot columns.
Then over $\Z_{(5)}$ the new columns generate
$(\frac15\operatorname{im}B)\cap\mathcal A_{(5)}$. Indeed an
integral combination divisible by five has coefficient vector
in the lifted kernel modulo five. The omitted old columns are
recovered from the pivot columns and five times the new columns.
In coordinates, if column $B_j$ reduces to
$\sum_i a_{ij} B_i$ for the pivot indices $i$, take the divided
column $(B_j-\sum_i\widetilde a_{ij}B_i)/5$. This also proves the
iteration rule. In Smith bases each division decreases every
positive finite valuation by one, fixes valuation zero and leaves
the rational rank unchanged. The rank after $h$ divisions is the
number of nonzero Smith factors of valuation at most $h$.
Explicitly, write $B$ in Smith bases over $\Z_{(5)}$ with
nonzero columns $5^{a_i}e_i$. Then the $h$th image obtained by
division has generators $5^{\max(a_i-h,0)}e_i$. This formula
also shows why dividing a selected rational basis instead of
the whole kernel of the reduction could lose lattice information.

The following are ranks modulo five. The script
\texttt{line\_lattice.py} uses integer arithmetic and reproduces
them directly.
\[
\begin{array}{l|rr}
 \text{matrix}&\text{rank}&\text{rank after one division}\\ \hline
 1-T&204&\\
 B_{ij}=\nu_{u_i u_j}(1-T)\ \text{for each pair}&36&48\\
 \text{concatenation of bases from the ten }B_{ij}^+&174&200
\end{array}
\]
The first row agrees with the rational rank $204$ and the
primitivity just proved. Its pivot columns are a five-local
basis of $L$. For each pair, $\nu_g L$ contains $5U$, so its first
division is $U$ locally at five. The last row has rational rank
$200$ by Theorem~\ref{line:main}. Thus $26$ invariant factors are
divisible by five and none by $25$. All other primes were treated in
\eqref{line:away5}. Finally the loop transport in the proof of
Theorem~\ref{line:main} holds over $\Z$ itself. It transports $N$
into the nearby cylinder image and transports $M_{\Z,0}$ onto
$M_{\Z,t}$. This proves the bound.
Equivalently the two equalities of indices are
$[M_{\Z,0}:N]=5^{200-174}$ and
$[M_{\Z,0}:N+5M_{\Z,0}]=5^{200-174}$, forcing
$5M_{\Z,0}\subset N$. This last inclusion is used in the
circuit calculation.
\label{idx:en5}\end{proof}

\section{Loops through the nodes recover the missing classes}

A path on one component with endpoints at nodes sweeps out a
three-chain whose boundary consists of two rulings. Joining such
paths around a circuit cancels the boundary. The problem is to
recognize the resulting integral class in a lattice whose cone
sublattices have already been computed. We first state the result
and then determine the relative signs and shifts required for
this comparison.

\begin{thm}[Integral moving cylinder]\label{line:allprimes}
For every $t\in\C^\times$ with $t^5\ne1$ and each moving component
$C=C_{t,\varphi}$ of Lemma~\ref{line:families}, the integral incidence
maps fit into the exact sequence and primitive injection
\[
 \begin{gathered}
  0\longrightarrow\ker\beta\longrightarrow H^1(C,\Z)(-1)
     \xrightarrow{\ \beta\ } M_{\Z,t}\longrightarrow0,\\
  \bar\alpha:L_t/S_t\lhook\joinrel\longrightarrow H^1(C,\Z)(-1),
  \qquad \bar\alpha([x])=p_*q^*x .
 \end{gathered}
\]
Thus for every prime $\ell$ the reductions of $\alpha$ on $L_t$
and of $\beta$ have rank $200$ over $\F_\ell$. The conclusion
includes $t^5=128/3$ using the reduced line curve.
\end{thm}

We use the integral cylinder in homology, identified with $\beta$
by duality. In the nodal limit of the line curves a circuit in the
dual graph specifies a loop once paths between consecutive nodes
on each normalized component are chosen. Such loops contribute
classes even though the graph itself has no weight-one cohomology.
We describe the calculation with all signs up to a common sign.

Let $Y$ denote the reduced nodal union, $\widetilde Y$ its
normalization and $\Gamma$ its incidence graph. Contracting
each component to its label gives the homology sequence
\[
 0\longrightarrow H_1(\widetilde Y,\Z)
   \longrightarrow H_1(Y,\Z)
   \longrightarrow H_1(\Gamma,\Z)\longrightarrow0.
\]
One construction replaces each identification of two points
by an interval between them, then contracts these disjoint
intervals to recover $Y$ by a homotopy equivalence. Relative to
$\widetilde Y$ the resulting complex has one generator in degree
one per interval and none in the other degrees. The boundary to
$H_0(\widetilde Y)$ is the signed vertex incidence matrix.
Its kernel gives the last term. Thus a lift of a graph class
is defined modulo the first term. Under sweeping the first term
maps to $N$, and the other lifts can change the integral image
only through their classes modulo $N$.

\paragraph{A symmetric form of the Pham lattice.}
Fix $\zeta_5=\exp(2\pi i/5)$. Write $e_x$, $x\in\F_5$, for the five coordinate vectors of
$\Z[\F_5]$, $I$ for its augmentation ideal, and $u$ for the shift
$e_x\mapsto e_{x+1}$. For $m=3,5$ let
\[
 \Lambda_m=(I^{\otimes m})^{\langle u_1\cdots u_m\rangle},\qquad
 \mathcal D_m=\sum_{h\in\F_5}(e_h-e_{h+1})^{\otimes m}.
\]
These tensors are arrays invariant under simultaneous translation,
with zero sums along each coordinate. They form a primitive sublattice
of the array space. To see the two assertions, split the
augmentation of each $\Z[\F_5]$ as a map of free abelian groups
using $e_0$ in that factor. The common kernel of all the marginal
sums is exactly $I^{\otimes m}$. Requiring simultaneous translation
invariance adds the kernel of one more integral matrix. The combined
target is torsion-free, proving primitivity. The middle homology of the Fermat hypersurface in
$m$ coordinates can be identified with $\Lambda_m$ so that coordinate
scalings by $\zeta_5$ act as shifts and permutations act as
\emph{signed} permutations of tensor factors. We justify the convention.

First the simultaneous norm maps $I^{\otimes m}$ onto $\Lambda_m$.
Tensoring the augmentation sequence by $I^{\otimes r}$ gives a free
middle term for the diagonal cyclic group (untwist the regular factor).
Thus its Tate cohomology gives
$\widehat H^0(I^{\otimes m})=\widehat H^{-m}(\Z)=0$
for odd $m$. In particular $\mathcal D_m$ generates under shifts.
In detail, the sequence is
\[
 0\to I^{\otimes(r+1)}\to\Z[\F_5]\otimes I^{\otimes r}
      \to I^{\otimes r}\to0.
\]
If $v$ is the diagonal shift on the last $r$ factors, the map
$e_h\otimes z\mapsto e_h\otimes v^{-h}z$ transfers the diagonal
action to the first factor alone. The doubly infinite cyclic
resolution of \cite[\S1.10]{Sharifi} is exact on free modules,
so each such sequence shifts Tate degree down by one. On $\Z$
with trivial action the odd Tate groups are zero. Since degree
zero is the quotient of invariants by norms and the separate
shifts of $(e_0-e_1)^{\otimes m}$ generate the tensor product,
the image of this one vector under the norm generates $\Lambda_m$.
The Pham presentation above identifies a generator $a$ with $\mathcal D_m$,
by the coordinate norm relations and equality of ranks. Indeed the
coordinate norms and simultaneous shift relation hold on the array.
Over $\C$ the coordinate Fourier bases leave one direction for each
$b=(b_1,\ldots,b_m)$ with $b_j\ne0$ and $\sum b_j=0$ in $\F_5$.
The count is $(4^m+4(-1)^m)/5$, equal to $12$ or $204$.
Thus the surjection from the integral Pham module has zero kernel,
as that module is torsion-free. We use
cyclicity, the pairing and alternation in the first $m-1$ positions
of \cite[Corollary~2.2]{Looijenga}. We do not assume that alternation
fixes the generator up to sign, since a shift in the last coordinate
preserves that property. For shifts $x,y$ the pairing is the
coefficient of the identity in
$\epsilon_m x y^{-1}\prod_j(1-u_j)$ in the group algebra of
$\F_5^m/\langle\mathbf1\rangle$, with
$\epsilon_m=(-1)^{(m-2)(m-1)/2}$ up to simultaneous sign convention. For a tensor
$X$ write $X(b)=\sum_x X_x\zeta_5^{b\cdot x}$ for its Fourier
coefficient. The pairing in this model is
\begin{equation}\label{line:fourier}
 \frac{\epsilon_m}{5^{m+1}}
 \sum_b\frac{X(b)\overline{Y(b)}}{\prod_j(1-\zeta_5^{-b_j})},
\end{equation}
where the sum is over zero-sum tuples with all entries nonzero,
$\epsilon_m=\pm1$ and $\epsilon_5=-\epsilon_3$.
Indeed $\mathcal D_m(b)=5\prod_j(1-\zeta_5^{b_j})$, so this is exactly
Fourier inversion of the Pham pairing on translates of $a$.
Explicitly, for $X=x\mathcal D_m$, $Y=y\mathcal D_m$ the denominator
cancels the conjugate product and the remaining scalar is
$25/5^{m+1}=1/5^{m-1}$, the inverse order of the projective shift
group. The omitted tuples with a zero entry would contribute zero
to the product. The relative sign follows from the dimension
$n=m-2$ in the factor $(-1)^{n(n+1)/2}$ in
\cite[Corollary~2.2]{Looijenga}.

We use a rigidity observation. An integral isometry commuting with
the shifts on a cyclic lattice of this kind acts as a common sign
times a shift. Its multiplier is an integral Laurent polynomial in
the shifts, since the lattice is cyclic. At each character it has
absolute value one by the pairing with the opposite character.
All conjugates have the same property, and the value is an algebraic
integer. Its positive powers have minimal polynomials of bounded
degree with bounded integral coefficients, since all conjugates
have modulus one. Finitely many values are possible, so the value
is a root of unity. It lies in $\Q(\zeta_5)$ and is therefore
$\pm\zeta_5^r$. Indeed, adjoining a root of order $d$ to this field
produces the cyclotomic field of conductor dividing
$\operatorname{lcm}(d,5)$ generated by a primitive root of that
order. Its degree can be four only for $\operatorname{lcm}(d,5)=5,10$. Modulo
$\pi=1-\zeta_5$ all signs coincide. After removing that sign, expansion
of the polynomial modulo $\pi^2$ shows that $r$ is a single linear
form in $b$ over $\F_5$, since $\zeta_5^r\equiv1-r\pi\bmod\pi^2$.
For the resulting polynomial $\sum_g n_g u^g$ we have
$\sum n_g\equiv1\bmod5$ and $5$ is a unit times $\pi^4$.
Comparing the two expansions modulo $\pi^2$ therefore gives
$r=\sum_g n_g(g\cdot b)$ in $\F_5$. Thus the single shift of
exponent $\sum_g n_g g$ agrees at all characters, and equality on
the rational representation implies equality on the lattice.
This proves the observation, also for any cyclic sublattice supported
on a subset of these characters with nondegenerate restricted pairing.

The Pham generator is alternating for permutations of the first
$m-1$ coordinates. By \eqref{line:fourier}, signed permutations
of all tensor positions preserve the form. Comparing them with the
actual permutations gives shift-commuting isometries. Write
the actual action as $R_\sigma=D_\sigma P_\sigma$ where $P_\sigma$
is the signed permutation. Then $D_\sigma$ commutes with every
shift because both actions induce the same permutation of the
shifts, and
$D_{\sigma\tau}=D_\sigma(P_\sigma D_\tau P_\sigma^{-1})$.
The subgroup of shifts has odd exponent, so the sign is
unambiguous. For $S_{m-1}$ the two actions agree on the chosen
generator and hence on its translates. Their signs
form a character trivial on $S_{m-1}$ and hence trivial on $S_m$.
For the final transposition $\tau=(m-1,m)$ its shift is negated
by $\tau$, because the action squares to one. It is consequently
$u_{m-1}^k u_m^{-k}$ for some $k$. Indeed subtracting the transposed
exponent vector and dividing by two gives such a representative.
This works even if an exponent is specified modulo the kernel of
the shift action. Conjugation by $u_m^k$ adds $k(e_m-e_{m-1})$
to the discrepancy exponent for $\tau$, in coordinate-vector
notation.
Changing the identification by a shift of the last factor removes
this discrepancy and keeps the first $m-1$ permutations unchanged.
Thus the signed convention holds, with $a$ represented up to sign by
$u_m^d\mathcal D_m$ for some $d$.

\paragraph{The five embeddings.}
Use additive labels from here onward. Label a vertex by $(i,j,r)$ with $i<j$ and $x_j=-\zeta_5^r x_i$. This corresponds to the previous root label $-\zeta_5^{-r}$.
Let $\delta(n)$ be $1$ for $n=0$ in $\F_5$ and $0$ otherwise and
write $f(n)=\delta(n)-\delta(n-1)$. Put
\[
 E_r(x_i,x_j)=f(x_j-x_i-r-2).
\]
From now on the indices $x_i$ of arrays are residues.
For the first two positions the five embeddings of the curve homology
are, up to one common sign,
\begin{equation}\label{line:embed}
                    z\longmapsto E_r\otimes z .
\end{equation}
Indeed $\Lambda_5^{g_{12}}$ is the tensor product of the simultaneous
invariants in the pair and in the triple, as the two shifts are now
independent. In fact invariance under the pair and the full
diagonal is equivalent to invariance under the pair and the triple
separately. Taking invariants on one block commutes with tensoring
by the free abelian group of the other block, seen by choosing a
basis there. No averaging denominator enters this identification.
The pair arrays are zero-sum functions of the difference,
and the five $E_r$ generate with just the sum relation.
At the pair frequency $(b,-b)$, $E_0$ has Fourier coefficient
$5(\zeta_5^{-2b}-\zeta_5^{2b})$, of squared absolute value
$25(1-\zeta_5^b)(1-\zeta_5^{-b})$. Thus \eqref{line:fourier}
gives exactly the Gram matrix of Lemma~\ref{line:cones}.
For clarity the coefficient for $E_r$ is that for $E_0$ multiplied
by $\zeta_5^{-rb}$. The squared modulus follows from $4=-1$ in
$\F_5$. On tensoring with the triple, the two new denominator
factors cancel, the coefficient ratio is $25/5^2=1$ and the signs
are opposite. The pairing of $E_r\otimes z$ with $E_s\otimes z'$
is therefore
\[
 -\sum_{b\ne0}\zeta_5^{(s-r)b}\,\langle z,z'\rangle_{\Lambda_3}
       =(1-5\delta(r-s))\langle z,z'\rangle_{\Lambda_3}.
\]
To compare these isometries integrally, note that the matrix
of the pairings is singular on the fivefold sum. Its radical over
$\Z$ is exactly the diagonal, since for a tuple $(z_r)$ the equation
$\sum_r z_r=5z_s$ for all $s$ forces equality of all $z_s$ by
torsion-freeness. The quotient by the diagonal is free by taking
the four differences from a fixed component. Both constructions
vanish on that diagonal, so their comparison is on a nondegenerate
integral lattice.

The maps \eqref{line:embed} and the actual five cones identify the
same quotient of five copies of $\Lambda_3$ with the full pair
lattice by Proposition~\ref{line:defect}. Their comparison is
an integral isometry commuting with the shifts and $S_2\times S_3$.
For the pair swap this uses $E_r(y,x)=-E_{-r}(x,y)$.
Indeed the first two shifts change the geometric label $r$ by $-1$
and $+1$, respectively. Interchanging the coordinates sends $r$
to $-r$ and preserves the complex orientation of the ruling.
The antisymmetry of $E_r$ under this exchange with reversed label
is exactly cancelled by the permutation sign. The last three
coordinates act on the plane curve as in $\Lambda_3$.
The pair lattice is cyclic under the shifts, generated by
$E_0\otimes \mathcal D_3$. The rigidity observation applies, and averaging its
shift exponents over $S_2\times S_3$ modulo five gives constant
exponents on each block. Such shifts act trivially. More
precisely the exponent class is fixed modulo shifts acting trivially,
and averaging a representative is allowed because the order $12$
is invertible modulo five. The averaged representative acts by the
same shift and is constant within each block. This proves
\eqref{line:embed}. For an ordered pair and an ordering of the three
remaining positions insert the tensors in that order and multiply
by the sign of the resulting permutation of five letters. Equivariance
gives the same overall sign for every pair. A change of order
in the triple changes its model by the signed permutation on
$\Lambda_3$ and changes the insertion by the same sign, so the
geometric maps are consistent.

\paragraph{Paths in a normalized component.}
On the Fermat curve in three ordered coordinates, let $\gamma$
run along $x_1^5+x_2^5=1$, $x_3=-1$ from $(1,0)$ to $(0,1)$
in the nonnegative real quadrant. Denote by $w(\gamma)$ the real
homology vector with periods equal to the path integrals of
holomorphic one-forms and their conjugates. Such forms span the
harmonic representatives, and this construction is equivariant
for holomorphic automorphisms. Indeed, integration on these
forms identifies $H_1(F,\mathbb R)$ with the real dual of the
real harmonic one-forms. Taking their path integrals defines a
functional on precisely this fixed space of representatives.
The assignment is additive under concatenation and agrees with
ordinary integral homology for closed paths. Integrals of arbitrary
closed representatives would not be well defined on their
cohomology classes for an open path. For the connection with the simplex
in \cite[Definition~4.1 and Theorem~4.4]{Sertoz} we verify precisely which shifts may occur.
The closed cycle
\[
 a_*=(1-u_1)(1-u_2)\gamma
\]
is closed because $u_2$ fixes its initial endpoint on $\gamma$
and $u_1$ fixes the final one. We compute its intersection matrix.
Here are details independent
of a choice of the last-coordinate shift. The $25$ arcs
$u_1^iu_2^j\gamma$ form the embedded complete bipartite graph on
the points $p_i=(\zeta_5^i,0)$ and $q_j=(0,\zeta_5^j)$ in the
chart $x_3=-1$. They meet only at endpoints, and the cyclic orders
at these endpoints are increasing $j$ at $p_i$ and increasing $i$
at $q_j$ by the respective local coordinates $x_2,x_1$.
The oriented edge coefficients of $a_*$ are
$(e_0-e_1)\otimes(e_0-e_1)$.

For two closed integral flows the intersection number is, up to
the single orientation convention, the sum over vertices of
\[
 \tfrac12\sum_{i<j}(r_i s_j-r_j s_i)
\]
for their outward currents $r,s$ in cyclic order. To see this, split
the flows into oriented arcs in each vertex disc. For disjoint
endpoints the expression for two such arcs gives their signed
crossing number by the alternating-endpoint criterion. Push the
second flow off the open edges on either side and average the two
computations. Coincident endpoints then contribute opposite orders
with equal weight. There are no intersections in the open edge
strips, and changing the cut of the cyclic order has no effect since
the currents sum to zero. To check the local contribution on
a pair of elementary arcs, each flow has one $+1$ and one $-1$.
For alternating endpoints the four terms in the skew sum total
$2$ or $-2$, and for separated or nested endpoints they total
zero. With coincidences the two push-offs give both orders for
each equal-endpoint comparison, which cancel by bilinearity.
Splitting an integral current with multiplicities into a sum of
such arcs then gives the displayed formula.

Put $m(k)=2\delta(k)-\delta(k-1)-\delta(k+1)$ and
$n(k)=\delta(k-1)-\delta(k+1)$. The contributions at the $p_i$ and
$q_j$ to the pairing with $u_1^ku_2^l a_*$ give, up to the same sign,
\[
 \tfrac12\bigl(m(k)n(l)+m(l)n(k)\bigr).
\]
Indeed $m$ is the dot product of $e_0-e_1$ with its translate and
$n$ is their skew sum above before division by two. More
explicitly, at $p_i$ the two current rows are
$f(i) f(j)$ and $f(i-k) f(j-l)$ as functions of $j$.
Summing the scalar products of the row factors over $i$ gives
$m(k)$, and the skew sum in $j$ is $n(l)$. At $q_j$ both currents
are negated, leaving the same expression with $k,l$ exchanged. This expression
is the negative of the coefficient of $u_1^ku_2^l$ in
$(1-u_1)(1-u_2)(1-(u_1u_2)^{-1})$. For instance the values are
$+1$ at $(1,0),(0,1),(-1,-1)$, $-1$ at their negatives, and zero
otherwise. By cyclicity $a_*$ is a Laurent
polynomial in the shifts applied to $\mathcal D_3$. On every supported
character the matrix above thus differs from that of $\mathcal D_3$ by the
squared modulus of this polynomial. This comparison is made
after Fourier transformation in the translate indices. Each
supported character contributes a nonzero coefficient for
$\mathcal D_3$ by \eqref{line:fourier}. Consequently at that
character the squared modulus has to equal the same sign $\pm1$. This forces the common sign
relative to that matrix to be positive and all these moduli to be
one. The polynomial acts by an integral isometry (its determinant
has absolute value one). Rigidity makes it a signed shift. Both
cycles are alternating under the exchange of coordinates one and
two, so averaging the shift exponents over that exchange modulo
five allows us to take the first two exponents equal. Simultaneous
translation is trivial, leaving only a last-coordinate shift.

In particular it is the \emph{relative} translation between
the geometric path and the tensor model that remains to be fixed.
The alternating property of a Pham generator in two positions
alone would allow any shift in the third position.

Thus $(1-u_1)(1-u_2)w(\gamma)=u_3^d \mathcal D_3$ up to a common sign.
Both differences are invertible over $\Q$ on this lattice.
Inverting on the augmentation factors replaces $e_h-e_{h+1}$
by $e_h-\frac15\sum_a e_a$. Indeed $(1-u)$ maps this
zero-sum vector to $e_h-e_{h+1}$ and has no kernel on $I_\Q$.
The entry before multiplication by five is therefore
\[
 \sum_h\bigl(\delta(x-h)-1/5\bigr)
        \bigl(\delta(y-h)-1/5\bigr) f(z-h-d).
\]
The constant term disappears as $\sum_h f(z-h-d)=0$. After multiplying by five this yields
the integral array
\[
 Z_d(x,y,z)=(5\delta(x-y)-1)f(z-x-d)-f(z-y-d)
                  \qquad\text{for }5w(\gamma).
\]
Let $P(x_1,x_2,x_3)=(x_3,x_1,x_2)$ in projective coordinates.
The paths $\gamma,P^2\gamma,P\gamma$ concatenate in that order,
since their successive endpoints are
$[1:0:-1],[0:1:-1],[1:-1:0],[1:0:-1]$. The permutation is even.
The sum of their $w$-vectors is an integral homology class, so
$Z_d(x,y,z)+Z_d(y,z,x)+Z_d(z,x,y)$ is zero modulo five. At $(0,0,2)$
the five possible residues in order $d=0,\ldots,4$ are
$3,2,0,3,2$. Hence $d=2$.
This single entry is sufficient because at least one actual
shift exists by the preceding integral isometry argument.
As a check, for $d=2$ one has
$f(-z-2)=-f(z-2)$ modulo the indexing group. Reducing the
cyclic sum of the three arrays modulo five cancels its terms in
opposite pairs. This proves the necessary congruence at every
entry without any choice of a real representative for the periods.

For an oriented graph step through vertex $(i,j,r)$, suppose that
the incoming and outgoing nodes on its plane curve are the pairs
$\{k,m\}$ and $\{l,m\}$ with $x_k=-\zeta_5^u x_m$ and
$x_l=-\zeta_5^v x_m$ in projective coordinates. Choose the shifted
path just described with ordered triple $(k,l,m)$. Its contribution
to five times the swept homology class, in array coordinates, is
\begin{equation}\label{line:step}
 \operatorname{sgn}(i,j,k,l,m)\,
 E_r(x_i,x_j)\, Z_2(x_k-u,x_l-v,x_m).
\end{equation}
If the incoming and outgoing pairs coincide, insert an intermediate
node of another pair and add two contributions. In fact the
unshifted endpoints on $(k,l,m)$ have ratios $x_k/x_m=-1$ and
$x_l/x_m=-1$, so the required shift is $u_k^u u_l^v$.
The orientation of $\gamma$ is from the incoming to the outgoing
node. Each sweep uses the complex orientation of the line fibre,
of real dimension two. Reversing the path reverses the resulting
three-chain. There is a single possible global sign from the two
lattice identifications, common to all steps. Changing the
intermediate node or the paths between fixed endpoints adds the
sweep of a closed integral one-cycle on the normalized component,
hence changes the result only by an element of $N$.
To justify using open paths here, choose closed smooth representatives
of the pure Hodge types in $H^3(D_0,\C)$. Pullback and fibre integration
over a cone give closed forms of type $(1,0)$ or $(0,1)$ on its base,
or zero. These forms are holomorphic or antiholomorphic. Indeed
fibre integration lowers both bidegrees by one and commutes with
the de Rham differential because the fibres are closed and even
dimensional. On a curve a closed smooth $(1,0)$-form satisfies
$\bar\partial\omega=0$, and similarly for its conjugate. Hence the
integral of the form on a swept path is exactly its pairing with
the cylinder of $w$ for that path. At a node the end rulings agree
with opposite boundary signs. Summing over a circuit therefore
computes an actual closed three-cycle, and
\eqref{line:step} summed and divided by five gives its homology class.
Equivalently, if $\omega$ is one of the chosen representatives
and $\eta$ the path, the equality
$\int_{p^{-1}(\eta)}q^*\omega=\int_\eta p_*q^*\omega$ gives this
claim by summing over the loop. The pure representatives span
cohomology by Hodge decomposition. The summed cycle is integral
and $H_3(D_0,\Z)$ is torsion-free, so equality of periods determines
the integral class as well.

\paragraph{From the integral circuits to a smooth fibre.}
The geometric construction has reduced the index question to a
finite calculation in the same array coordinates for all ten
pairs. We give the rank test and then verify that the loops
used in this test can be followed into the chosen smoothing.

\begin{proof}[Proof of Theorem~\ref{line:allprimes}]\label{proof:loc6}\phantomsection\label{idx:st6}
In the graph with the fifty vertices above join two whenever their
index pairs are disjoint. It is connected and has $375$ edges, hence
$326$ fundamental circuits for a spanning tree. Connectivity
follows since two pairs with a common index have a disjoint
complementary pair, and two different labels of the same pair
also have a common neighbour. Each vertex has $3\cdot5$ neighbours.
The circuit count is therefore $50\cdot15/2-50+1$. The following
rank calculation over $\F_5$ is reproduced by
\texttt{line\_graph.py}. Store an array by the $256$ entries
with last index zero and all others in $\{0,1,2,3\}$. The omitted
entries follow by simultaneous translation and the zero marginal
sums, even modulo five. Take the translates of $\mathcal D_3$ in
\eqref{line:embed}, then append the circuit sums in
\eqref{line:step}, divided by five over $\Z$ before reduction.
For reproducibility, traverse the vertices in lexicographic order,
using breadth first search from $(1,2,0)$ with neighbours in that
order. For each edge outside the tree follow its two tree paths
after deleting their common initial segment, closing with the
edge. For the intermediate-node convention take the first allowed
neighbour. For a fixed pair take $r=0,1,2,3$ in \eqref{line:embed}
and twelve independent triple translates selected by column
elimination from the $25$ possibilities. The triple translates
span by the norm argument above, so this loses no rank modulo
five. The $480$ initial columns span the same space regardless of
their individual signs. Signs inside a circuit must be retained
until its sum has been formed. The $326$ sums have every stored
entry divisible by five.
\[
\begin{array}{l|r}
\text{columns retained}&\text{rank modulo five}\\ \hline
\text{normalized components}&174\\
\text{normalized components and graph circuits}&200
\end{array}
\]
For the reconstruction of arrays, translate the last index
to zero and successively replace an entry $4$ in any preceding
position by minus the sum over $0,1,2,3$ in that position.
This is an integral left inverse to the storage map on its image.
In particular neither independence nor divisibility is being
tested in a rational quotient. If $B$ is the matrix of normalized
classes and $Q$ the matrix of the divided circuit sums, the
computed difference of ranks says precisely that
\[
 \dim_{\F_5}
 \frac{\operatorname{im}(\overline B,\overline Q)}
      {\operatorname{im}\overline B}=200-174=26.
\]
By Proposition~\ref{line:defect} the target of the resulting
circuit map $H_1(\Gamma,\Z)\to M_{\Z,0}/N$ has exactly this
dimension.

More explicitly, choosing the paths defines a homomorphism
\[
 c:H_1(\Gamma,\Z)\longrightarrow M_{\Z,0}/N,\qquad
 [\gamma]\longmapsto
 \left[\frac15\sum_{\text{steps of }\gamma}
         \operatorname{sgn}(i,j,k,l,m) E_r Z_2\right],
\]
with the shifts in \eqref{line:step}. The normalization sequence
shows that changing a lift changes this class by zero. Since
$5M_{\Z,0}\subset N$, the map factors through $H_1(\Gamma,\F_5)$.
The map from $M_{\Z,0}/N$ to the ambient array space modulo
the columns of $\overline B$ and modulo five is injective.
Indeed, if $x-n$ is divisible by five as an array with $n\in N$,
primitivity of $\Lambda_5$ and of $M_{\Z,0}$ gives
$x-n\in 5M_{\Z,0}\subset N$. Consequently the $26$ additional
independent columns compute the rank of $c$ itself. In particular the resulting sequence is exact,
\[
 0\longrightarrow\ker(\bar c)\longrightarrow
 H_1(\Gamma,\F_5)\xrightarrow{\ \bar c\ }M_{\Z,0}/N
 \longrightarrow0,\qquad
 \dim_{\F_5}\ker(\bar c)=326-26=300 .
\]
Here $\bar c$ is the induced map on the graph homology with
coefficients in $\F_5$. Thus reducing a circuit numerator before
the exact division would discard precisely the classes being measured.

Indeed every circuit class is in $M_{\Z,0}$ since its fivefold
multiple is in $N$ and $M_{\Z,0}$ is primitive. Let $P$ be the sum of $N$ and the lattice generated by the
integral circuit classes. The inclusion
$M_{\Z,0}\hookrightarrow\Lambda_5$ stays injective modulo five by
primitivity, as does the array representation. Thus the last rank
gives $P+5M_{\Z,0}=M_{\Z,0}$. Proposition~\ref{line:defect} gives
$5M_{\Z,0}\subset N\subset P$, whence $P=M_{\Z,0}$.

\smallskip
\noindent\emph{The smoothing at a node.}
Finally every loop used here lifts to the neighbouring curve up to
homology. At each node a flat smoothing has local analytic equation
$xy=s^a$ after absorbing a unit, where $s$ is a local base coordinate
and $a\ge1$. This is the ordinary deformation of a node, or follows
by the parameter-dependent Morse lemma. To justify this
local use of the lemma, in a Grassmannian chart take defining
equations for the central node, consisting of independent smooth
coordinates and one plane equation with nondegenerate quadratic
part. By flatness the defining ideal restricts to the central
ideal without a $\operatorname{Tor}_1$ term. Lift these generators,
apply Nakayama and eliminate the smooth coordinates by the implicit
function theorem. The remaining equation has a unique nearby
critical point on each plane by invertibility of the central
Hessian. Translate to that point and apply the holomorphic Morse
lemma with parameter. Its critical value vanishes at zero and
does not vanish identically since the nearby fibres are smooth,
so it is a unit times $s^a$ for $a\ge1$. Away from disjoint node
neighbourhoods lift the paths by smooth transport. Inside them join
the ends through the connected smoothing annulus. Under collapse of
its waist these arcs specialize to paths through the node. More
explicitly, for positive real $s$ one can move radially to
$|x|=|y|=s^{a/2}$, change angle there and move out on the other
side. This gives a continuous family of loops up to reparametrization
at zero. The swept homology class of the original path is
unchanged by the small homotopies of its ends in the two discs
of the central node. Pulling back the universal projective-line bundle
along this homotopy gives the same bordism argument used for
\eqref{line:away5}. The neighbouring image therefore contains the
entire transported $M_{\Z,0}$. The rational inclusion, constancy on
$B$ and integral duality prove the image equality. For the
primitive embedding, the unimodular pairing identifies
$M_{\Z,t}$ with $(L_t/S_t)^\vee$. The surjection onto this free
group splits over $\Z$, so its dual is a primitive embedding.
Under the two pairings this dual is precisely $\alpha$ on the
quotient, up to a harmless sign from the order of arguments.
More explicitly the exact sequence
\[
 0\longrightarrow \ker\beta\longrightarrow H^1(C,\Z)(-1)
       \xrightarrow{\beta}(L_t/S_t)^\vee\longrightarrow0
\]
dualizes to an exact sequence ending in $(\ker\beta)^\vee$,
a free group. Under unimodularity the first image of this dual
sequence is $\alpha(L_t)$. Thus both the injection on $L_t/S_t$
and the surjection $L_t\to L_t/S_t$ retain their ranks modulo
every prime. This argument avoids identifying $L_t/S_t$ with
the sublattice $S_t^\perp$ by a potentially nonintegral projector. For completeness we identify the obstruction for the transpose
on both types of fibre. Set $T_C=H^1(C,\Z)(-1)$,
$A_t'=\alpha_t(L_t)$ and $\widehat A_t'=\operatorname{Sat}_{T_C} A_t'$.
The surjection $T_C\to N_t$ splits over $\Z$ since $N_t$ is free.
Dualizing it embeds $N_t^\vee$ primitively into $T_C^\vee$.
Identify $T_C^\vee$ with $T_C$ by the curve pairing. Under this
embedding the image of $L_t$ is precisely the restriction of
$M_{\Z,t}^\vee$ to $N_t$, because restriction $L_t\to M_{\Z,t}^\vee$
is onto and the incidence maps are adjoint. The two dual lattices
have the same rational span. Hence
\begin{equation}\label{line:transpose-index}
 \widehat A_t'/A_t'\simeq N_t^\vee/M_{\Z,t}^\vee
 \simeq\operatorname{Hom}(M_{\Z,t}/N_t,\Q/\Z).
\end{equation}
Indeed extend a functional on $N_t$ uniquely over $\Q$ and evaluate
it on $M_{\Z,t}$ modulo $\Z$. The kernel consists of the integral
extensions, and surjectivity follows by lifting the values of any
character on a basis of $M_{\Z,t}$ to rational numbers.
At zero Proposition~\ref{line:defect} now gives $26$ nonunit
Smith entries, all five, leaving $200-26=174$ unit entries.
On the moving fibre all $200$ entries are units. This proves
Theorem~\ref{main:B}.
\label{idx:en6}\end{proof}

\subsection{The polarization and the orthogonal complement}
For an arbitrary map into a Jacobian, the lattice computed from a
source can have finite index in the lattice on the image.
Theorem~\ref{line:allprimes} removes that ambiguity here. The
remaining index arises on the threefold side, when replacing a
quotient by a sublattice.

\begin{cor}[Polarization of the image]\label{line:polarization}
For each $t\in\C^\times$ with $t^5\ne1$ and each moving line
curve $C=C_{t,\varphi}$, let $A_C\subseteq J(C)$ be the subtorus
attached to the Hodge lattice $\alpha(L_t)$ after removal of the
twist. It is an abelian subvariety with full lattice $\alpha(L_t)$,
and for the canonical principal polarization $\Theta_C$ one has
\[
 \dim A_C=100,\qquad
 \operatorname{type}(\Theta_C|_{A_C})
        =(1^{[35]},5^{[5]},10^{[20]},30^{[9]},150^{[31]}).
\]
Here brackets denote multiplicities. With duals taken for the
restricted alternating forms, one also has
\[
 \begin{aligned}
 L_t/(S_t+M_{\Z,t})&\simeq S_t^\vee/S_t
                   \simeq M_{\Z,t}^{\vee}/M_{\Z,t}
                   \simeq(\Z/25\Z)^4,\\
 \operatorname{rank}_{\F_5}(\alpha|_{M_{\Z,t}}\bmod5)&=196,\qquad
 \min\{m\in\Z_{>0}:me_0L_t\subset L_t\}=25 .
 \end{aligned}
\]
\end{cor}
\begin{proof}\label{proof:loc7}\phantomsection\label{idx:st7}
Identify $H^1(C,\Z)$ with the first homology of its Jacobian
by the principal polarization, up to the usual twist.
The image is a primitive Hodge sublattice by
Theorem~\ref{line:allprimes}, so it gives the full lattice of the
corresponding complex subtorus, which is algebraic by projectivity.
Indeed a real Hodge subspace of type $(1,0)+(0,1)$ is preserved
by the complex structure on the underlying real torus. Its
intersection with the whole integral lattice equals the given
lattice by primitivity, so the induced map from this subtorus is
injective. Its image is closed by compactness and algebraic by
Chow's theorem. The positive Riemann form of $J(C)$ restricts
to a positive Riemann form.
The restricted form is the pullback of the curve pairing to
$L_t/L_t^H$. Its elementary divisors, with each repeated twice, are
the nonzero Smith entries of $\beta\alpha$ on $L_t$. Indeed one can
extend a basis of $L_t^H$ to one of $L_t$ and use unimodularity to
identify the target with the dual. In this basis the matrix of
$(x,y)\mapsto\langle x,\beta\alpha y\rangle$ has a zero row
and column for each basis vector of $S_t$, and its other block is
exactly the alternating restriction to $\alpha(L_t)$. Multiplication
by the unimodular pairing matrix does not change Smith entries.
To make the change of basis explicit, let $Q_L,Q_C$ denote
the unimodular pairing matrices and $A,B$ the matrices of
$\alpha,\beta$. In column coordinates
$A^tQ_C=Q_LB$ by our cup convention. For a unimodular matrix
$P$ whose first four columns form a basis of $S_t$,
\[
     P^tQ_LBAP=(AP)^tQ_C(AP)=
        \begin{pmatrix}0_4&0\\0&Q_{\rm res}\end{pmatrix}.
\]
The last $200$ columns of $AP$ form a basis of the primitive
image, so $Q_{\rm res}$ is the required restricted form on
the actual subtorus, without an isogeny factor.
The integral normal form of an alternating pairing gives blocks
$\left(\begin{smallmatrix}0&d_i\\-d_i&0\end{smallmatrix}\right)$,
$d_i\mid d_{i+1}$, so each $d_i$ occurs twice. Outside five, \eqref{line:identity}
gives valuations one on $120$ entries at two and on $80$ entries at
three, and zero otherwise. At five transport the operator to
$-\sum_{i<j}\nu_{g_{ij}}$ on $L$. In the calculation of
Proposition~\ref{line:defect} sum the ten matrices $B_{ij}$ with
their columns aligned, before any division. The ranks modulo five
after zero, one and two divisions are $70,138,200$ respectively
(\texttt{line\_lattice.py}). Hence the valuations $0,1,2$
occur $70,68,62$ times. To assemble the global Smith entries
arrange the valuations at each prime in increasing order, since
the entries form a divisibility chain. The transitions at five
occur after positions $70,138$, at two after $80$ and at three
after $120$. Thus the successive constant runs of entries
$1,5,10,30,150$ have lengths $70,10,40,18,62$. Halving the
multiplicities gives the asserted polarization type. The remaining
claims require a comparison of two determinants. The restricted
form gives
\[
 \sqrt{|\det Q_{\rm res}|}
   =5^5\,10^{20}\,30^9\,150^{31}
   =2^{60}3^{40}5^{96}.
\]
The product of the $200$ nonzero eigenvalues in absolute value
is $15^{80}10^{120}=2^{120}3^{80}5^{200}$. The ratio to
$|\det Q_{\rm res}|$ is $5^8$. Indeed the restriction of
$BA$ to $M_{\Z,t}$ factors through $L_t/S_t$, of which the
image of $M_{\Z,t}$ has index $[L_t:S_t+M_{\Z,t}]$.
The induced map $L_t/S_t\to M_{\Z,t}$ has determinant
$|\det Q_{\rm res}|$ in dual bases. Consequently the same
calculation yields
\[
 [L_t:S_t+M_{\Z,t}]=5^8,\qquad
             |\det S_t|=|\det M_{\Z,t}|=5^8.
\]
The equalities follow by extending integral functionals on
either primitive summand to $L_t$ and applying unimodularity.
In particular the distinction between quotient and orthogonal
complement at five is measurable.

To make both discriminant identifications explicit, for either
$A=S_t$ or $A=M_{\Z,t}$ consider restriction of functions under
the perfect pairing of $L_t$. It yields an exact sequence
\[
 0\longrightarrow A^\perp\longrightarrow L_t
    \xrightarrow{x\mapsto\langle x,-\rangle|_A} A^\vee
    \longrightarrow0 .
\]
An integral basis of $A$ extends to one of $L_t$, proving
surjectivity. The inverse image of $A\subset A^\vee$ is exactly
$A+A^\perp$, and primitivity gives $M_{\Z,t}^\perp=S_t$.
Both discriminant groups are therefore isomorphic to the same
finite quotient, without any choice of splitting for $e_0$.

\smallskip
\noindent\emph{The discriminant module at five.}
We can determine the group as well. Transport to $t=0$ and
let $\tau$ scale the first coordinate by $\zeta_5$. It preserves
$S_0$ and its dual. On the four constant characters it has
the four primitive fifth roots as eigenvalues, so the completed
lattices $S_0\otimes\Z_5\subset S_0^\vee\otimes\Z_5$ are
rank-one modules over $\mathcal O=\Z_5[\zeta_5]$.
For completeness $\pi=\zeta_5-1$ satisfies
\[
       \pi^4+5\pi^3+10\pi^2+10\pi+5=0.
\]
This is Eisenstein. The ring is local with maximal ideal
$(\pi)$ since its reduction modulo $5$ is
$\F_5[X]/(X^4)$, and $5$ is a unit times $\pi^4$ by the
equation. It is a discrete valuation ring since a nonzero element
lies in a highest power of $(\pi)$ by $5$-adic separatedness,
and division by this power leaves a unit. Both lattices are
therefore fractional ideals in the same one-dimensional space.
Each successive quotient has order five. Their index $5^8$
implies $S_0\otimes\Z_5=\pi^8(S_0^\vee\otimes\Z_5)$,
which equals $25(S_0^\vee\otimes\Z_5)$. There is no index
away from five. Transporting the resulting equality gives
\[
 L_t/(S_t+M_{\Z,t})\simeq S_t^\vee/S_t
     \simeq(\Z/25)^4,\qquad
 \operatorname{rank}_{\F_5}(\alpha|_{M_{\Z,t}}\bmod5)=196.
\]
For the last equality the inclusion
$M_{\Z,t}\to L_t/S_t$ has four Smith entries $25$ and $196$
units, followed by the primitive injection of
Theorem~\ref{line:allprimes}. Finally orthogonal projection
identifies $e_0L_t=S_t^\vee$, by extending integral functionals
as above. For a positive integer $m$,
\[
 me_0L_t\subset L_t
 \ \Longleftrightarrow\
 mS_t^\vee\subset L_t\cap(S_t\otimes\Q)=S_t
 \ \Longleftrightarrow\
 m(S_t^\vee/S_t)=0 .
\]
The exponent of the group just computed is $25$, so this is the
least positive denominator.
This denominator concerns the action of the rational idempotent
on integral cohomology. Realization of integral classes by cycles
is a separate issue.

The same operator gives a useful check on the distinction between
a lattice image and its saturation at zero. By Lemma~\ref{line:limit}
the form on $L_0/S_0$ pulled back from the product of the fifty
Jacobians by $\alpha_0$ has the same determinant as $Q_{\rm res}$.
It is the form on $A_0'$ in \eqref{line:transpose-index}. The
subtorus in this product has full period lattice $\widehat A_0'$,
so the determinant there is
\[
 \frac{|\det Q_{\rm res}|}{[\widehat A_0':A_0']^2}
 =\frac{2^{120}3^{80}5^{192}}{5^{52}}
 =2^{120}3^{80}5^{140}.
\]
This comparison explains the restriction $t\ne0$ in the
polarization statement.
\label{idx:en7}\end{proof}

\section{The infinitesimal calculation}

There is a second way to verify the rank on every moving
component. At the branch parameter the obstruction space at a
van Geemen line has dimension two. We handle both dimensions
explicitly. For the background see \cite{Clemens}.

The differential is most easily computed using the normal sequence
of a single line. The obstruction to carrying the line along an
ambient deformation pairs with the tangent to the given family.
The following formula fixes the spaces involved, including the
choice of tangent direction if the ambient line scheme has excess
tangent dimension.

\begin{lem}[Evaluation of the infinitesimal cylinder]\label{line:inf}
Let $D=\{F=0\}\subset\PP^4_\C$ be a smooth quintic and let $C$ be
a smooth curve with a morphism to its scheme of lines. Denote the
pulled-back incidence by $C\xleftarrow{p}U\xrightarrow{q}D$.
Fix $c\in C$, write $L=p^{-1}(c)\subset D$ via $q$, and put
$N=N_{L/D}$. For each $\xi\in T_c C$ denote its normal section
by $s_\xi\in H^0(L,N)$. Let $\Omega$ be a nowhere vanishing
holomorphic three-form on $D$ and let $\kappa(P)\in H^1(D,T_D)$
be the class of $F-\varepsilon P=0$ for
$P\in H^0(\PP^4,\mathcal O(5))$ and $\varepsilon^2=0$.
For the normal sequence write
\[
 \begin{gathered}
 0\longrightarrow N\longrightarrow N_{L/\PP^4}
     \xrightarrow{dF}\mathcal O_L(5)\longrightarrow0,\\
 \partial:H^0(L,\mathcal O_L(5))\longrightarrow H^1(L,N).
 \end{gathered}
\]
Using the trace normalization of fibre integration and the
identification $\det N\simeq K_L$ given by $\Omega$, one has
\[
 \bigl(p_*q^*(\kappa(P)\mathbin{\lrcorner}\Omega)\bigr)_c(\xi)
    =\operatorname{Tr}_L\!\left(\partial(P|_L)\wedge s_\xi\right).
\]
Here the $(2,1)$-component is written as coherent cohomology
$H^1(D,\Omega_D^2)$, with fibre integration given by relative
Serre trace. Both connecting morphisms use the same convention
for differences of local lifts. The resulting pairing
$H^1(L,N)\times H^0(L,N)\to\C$ is perfect, also when
$\dim H^0(L,N)>1$.
\end{lem}

\begin{proof}\label{proof:loc8}\phantomsection\label{idx:st8}
Fix the deformation $F-\varepsilon P=0$, $\varepsilon^2=0$.
The convention for the connecting map is to take the difference
of lifts in the order $i,j$. Write $N=N_{L/D}$. Restriction
and projection give a commutative diagram with exact rows
\[
\begin{array}{ccccccccc}
0&\to&T_D|_L&\to&T_{\PP^4}|_L&\xrightarrow{dF}&\mathcal O_L(5)&\to&0\\
 &&\downarrow&&\downarrow&&\Vert\\
0&\to&N&\to&N_{L/\PP^4}&\xrightarrow{dF}&\mathcal O_L(5)&\to&0.
\end{array}
\]
Both vertical quotients have kernel $T_L$ and $dF$ is surjective
because $D$ is smooth. Naturality identifies the
projected deformation cocycle with $\partial(P|_L)$ for this convention.
For example choose local lifts $v_i$ with $dF(v_i)=P$ on $D$.
On overlaps $v_i-v_j$ takes values in $T_D$. Restricting to $L$
and reducing modulo $T_L$ gives the differences of the corresponding
normal lifts of $P|_L$, precisely the connecting cocycle. The sign
depends on writing the deformation as $F+\varepsilon P$ or
$F-\varepsilon P$.
On the ruled surface, $\Omega_U^2=p^*\Omega_C^1\otimes\omega_{U/C}$
and $R^1p_*\omega_{U/C}=\mathcal O_C$ by relative trace. Thus the
Gysin map on $H^1(\Omega_U^2)$ evaluates by contracting with a lift
of the base tangent and taking the trace on $L$. In detail,
$p_*\omega_{U/C}=0$ on the projective-line bundle, so the
projection formula and Leray identify $H^1(U,\Omega_U^2)$
with $H^0(C,\Omega_C^1\otimes R^1p_*\omega_{U/C})$.
Base change for the relative trace identifies evaluation at $c$
with the trace on the fibre $L$. For a local cocycle
vector $v$, this restricts to the form $w\mapsto\Omega(v,s,w)$
for $w\in T_L$, where $\Omega$ is the chosen volume form.
Adding a tangent vector of $L$ to either lift has no effect.
The isomorphism $\det N\simeq K_L$ sends
$\bar v\wedge\bar s$ to $[w\mapsto\Omega(v,s,w)]$.
Indeed $\det T_D|_L=T_L\otimes\det N$, and moving the tangent
vector past two arguments has positive sign. The resulting
\v Cech class has trace
$\operatorname{Tr}_L(\partial(P|_L)\wedge s)$.
This description descends to the obstruction quotient. A change
of local lifts by sections $t_i$ of $T_D$ replaces the normal
cocycle by $\bar t_i-\bar t_j$ added to it. After wedging with
$s_\xi$ the change is the coboundary of the local sections
$\bar t_i\wedge s_\xi$ of $K_L$, whose class has trace zero.
In particular the evaluation factors through
\[
 \frac{H^0(L,\mathcal O_L(5))}
      {dF\bigl(H^0(L,N_{L/\PP^4})\bigr)}
       \xrightarrow[\sim]{\ \partial\ } H^1(L,N).
\]
Surjectivity follows from $N_{L/\PP^4}=\mathcal O_L(1)^{\oplus3}$
and $H^1(L,\mathcal O_L(1))=0$. Hence evaluation for a given
nonzero normal section is a nonzero functional on the quotient.
Every binary quintic on $L$ extends to $\PP^4$ by choosing
linear coordinates cutting out the line.

Moreover $N^\vee\otimes K_L\simeq N$ via the exterior product,
so Serre duality makes this trace pairing between $H^1(N)$
and $H^0(N)$ perfect. These identifications also specify why
the only scalar ambiguity is the choice of volume form and
cohomological trace convention.
\label{idx:en8}\end{proof}

\paragraph{The two tangent calculations.}
For a smooth member with $t\ne0$, consider the van Geemen line
\[
 (u+v,u+\zeta v,u+\zeta^2v,au,bu),\qquad
 \zeta^2+\zeta+1=0,\quad tab=6,\quad a^5+b^5=27 .
\]
Substitution gives $x_1x_2x_3=u^3+v^3$ and
$\sum_{i=1}^3 x_i^5=3u^5+30u^2v^3$, verifying the line.
The discriminant for $a^5,b^5$ is $27^2-4(6/t)^5$, so
$a^5=b^5$ precisely when $t^5=128/3$. It belongs to a moving
component by \cite[Lemma~3.1 and the following paragraph]{Mustata}.
Indeed the relative surface is smooth there and the fibre on it
is a divisor. Odd permutations supply such lines on the other
component when the two are distinct. Write $F_t=\sum x_i^5-5t\prod x_i$.
The first three restricted partials divided by five are
$-5u^4+4uv^3+w(10u^3v+v^4)$ for $w=1,\zeta,\zeta^2$.
The last two are $(d^4-6/d)u^4-(6/d)uv^3$ for $d=a,b$.
First suppose $a^5\ne b^5$.
Their span is $\langle u^4,uv^3,10u^3v+v^4\rangle$.
Indeed the coefficient determinant of the last two partials in
the first two monomials is $-6(a^5-b^5)/(ab)\ne0$.
The Euler sequence on $L$ and $H^1(T_L)=0$ identify the image of
$H^0(N_{L/\mathbb P^4})$ with the linear multiples of this span.
Its unique annihilator up to scale is
\[
        \lambda(P)=[u^3v^2](P|_L)-10[v^5](P|_L).
\]
The products by $u,v$ give $u^5,u^4v,u^2v^3,uv^4$ and
$10u^3v^2+v^5$ as a basis, explaining both the functional and
the rank five. Since $N_{L/\PP^4}=\mathcal O_L(1)^{\oplus3}$,
its space of sections has dimension six and its first cohomology
vanishes.
In particular $h^0(N_{L/D_t})=h^1(N_{L/D_t})=1$.
The tangent of the smooth line curve is nonzero in this normal
space. The wedge pairing in Lemma~\ref{line:inf} is perfect by Serre
duality, so the evaluation is a nonzero multiple of $\lambda$.
For the monomials
\[
 x_1^3x_4^2,\quad x_1^2x_2x_4x_5,\quad
 x_1^3x_4x_5,\quad x_1^2x_4^2x_5
\]
we get $3a^2,(1+2\zeta)ab,3ab,a^2b$, respectively.

\smallskip
Suppose now $t^5=128/3$. We have $a^5=b^5=27/2$.
Let $A=-5u^4+4uv^3$, $B=10u^3v+v^4$. For $d=a,b$ the
corresponding restricted partial divided by five is
$-3A/(2d)$, so the span of the five partials is exactly
$\langle A,B\rangle$. In coefficients
$P|_L=\sum_{i=0}^5 C_i u^{5-i}v^i$, the image of the normal
map has basis $uA,vA,uB,vB$, with coefficient rows
\[
 \begin{pmatrix}
 -5&0&0&4&0&0\\
 0&-5&0&0&4&0\\
 0&10&0&0&1&0\\
 0&0&10&0&0&1
 \end{pmatrix}.
\]
The central two rows have minor $-45$ in columns $1,4$
(numbering from zero). The first and last rows have pivots
outside these columns. Thus the rank is four. The obstruction
space $H^1(N_{L/D_t})$ is the two-dimensional cokernel, with
coordinates
\[
             (\lambda,\mu)=(C_2-10C_5,\ 4C_0+5C_3).
\]
They annihilate all four rows and are independent. The space
$H^0(N_{L/D_t})$ also has dimension two. The tangent of the
\emph{reduced} component maps to a nonzero vector $s_0$ in this
space since that smooth curve is embedded in the Grassmannian.
The perfect Serre pairing shows that evaluation on $s_0$ is
a nonzero linear functional of $(\lambda,\mu)$. We need not
choose a basis for the tangent line.

For $e=(e_1,\ldots,e_5)$ abbreviate $x^e=\prod x_i^{e_i}$,
and divide $(\lambda,\mu)(x^e)$ by the nonzero scalar
$a^{e_4}b^{e_5}$ to obtain $v_e$. The coefficients used for $v_e$
are those of $(1+X)^{e_1}(1+\zeta X)^{e_2}(1+\zeta^2X)^{e_3}$.
For each pattern the following two permutations give a basis.
\[
\begin{array}{cc|cc|c}
 e&v_e&e'&v_{e'}&\det(v_e,v_{e'})\\ \hline
 30020&(3,9)&00023&(0,4)&12\\
 21011&(1+2\zeta,4+5\zeta)&01112&(1,4)&3\zeta\\
 30011&(3,9)&00113&(0,4)&12\\
 20021&(1,4)&00122&(0,4)&4
\end{array}
\]
For example the second row comes from
$(1+X)^2(1+\zeta X)$ and
$(1+\zeta X)(1+\zeta^2X)=1-X+X^2$.
A nonzero functional on the obstruction space cannot vanish on
both members of any row. This guarantees a nonzero evaluation
in each of the four permutation orbits at the branch as well.

\paragraph{From evaluation to rank.}
Each exponent pattern has an odd stabilizing transposition. Thus its even orbit is
its full permutation orbit. Since $A_5$ and $H$ preserve the chosen
curve, the character table above gives a hundred independent images
in type $(2,1)$, and conjugation gives the other hundred.
Indeed the chosen volume form is the residue of the homogeneous
volume form divided by $F_t$ and is fixed by $H$ and even
permutations. The connecting map is equivariant for these actions,
so a monomial contributes in precisely its character space.
The four exponent patterns in the display, permuted, are the four
nonconstant patterns from Section~3. At least one evaluation
per pattern is nonzero in either tangent calculation. Thus
equivariance transports a nonzero vector to each of the
hundred distinct eigenspaces of the target. They are independent
over $\C$ because $H$ is finite abelian. For an independent upper bound,
$V^H$ is fixed by $A_5$. At Fermat its characters are the four
constant tuples, on each of which every even permutation acts
trivially by the signed tensor model of Section~5. Equivariant
smooth transport gives the assertion for $D_t$. But
$H^1(C)^{H\rtimes A_5}=H^1(W(\varphi)/A_5)=0$, by transfer and
Riemann--Hurwitz. To see the genus claim, the action on the
boundary labels is faithful. The quotient map of degree $60$
ramifies, since the order-three permutation of the three singleton
marks fixes the two boundary points of a given collision (it
preserves their two-element set). In fact even a single ramification
orbit contributes at least $30$ to the ramification degree. Thus
$2g(W)-2=10$ forces the quotient genus to be zero. This proves
that the invariant directions map to zero independently of the
eigenvalues in \eqref{line:identity}. Equivalently, writing
$g'$ for the quotient genus and $R'$ for the total ramification,
$10=60(2g'-2)+R'$ with $R'\ge30$ forces $g'=0$.
This second calculation includes the branch. Its only use of
the Fermat representation is the action of even permutations on
the four constant characters. Alternatively that action is trivial
because each character line is stable under $A_5$ and $A_5$ has
no nontrivial character of degree one. Thus the check is independent
of the integral lattice and smoothing calculations.

\section{Specialization in positive characteristic}

The cup pairing on a curve in characteristic zero made positivity
available in the kernel calculation. Over a finite field we instead
extend a vanishing statement across a normal model. This is why
we begin with a weighted formula, even though the subsequent
classification gives reduced limits in the cases at hand.

\subsection{The operator of a specialized cycle}
The normalization of the total curve and the normalizations of its
special components play different roles. We use the former to
extend the vanishing and the latter to define the maps on smooth
curves.

\begin{prop}[The weighted operator on a special fibre]\label{line:finite}
Fix a prime $p\ne5$, $k=\overline{\F}_p$, and $s\in k$ with
$s^5\ne1$. Let $R$ be a complete discrete valuation ring of mixed
characteristic with residue field $k$. Take $t\in R$ reducing to $s$
with $t\ne0$. After finite extension choose a single reduced moving
component of the generic fibre. Let $\mathcal C$ be its flat
closure in the Grassmannian over $R$ and write
\[
 [\mathcal C_k]=\sum_i n_i[Z_i],\qquad
       n_i=\operatorname{length}\mathcal O_{\mathcal C_k,\eta_i},
\]
where the $\eta_i$ are the generic points of the distinct irreducible
curves $Z_i$. For every prime $\ell\ne p$, put $V_s=H^3(D_s,\Q_\ell)$.
Let
\[
 V_s\xrightarrow{\alpha_i}H^1(\widetilde Z_i,\Q_\ell)(-1)
       \xrightarrow{\beta_i}V_s
\]
be the incidence maps on the normalizations. Then
\[
 \begin{aligned}
 \sum_i n_i\beta_i\alpha_i&=-15e_A-10e_B,\qquad
             \bigcap_i\ker\alpha_i=V_s^H,\\
 \sum_i\operatorname{im}\beta_i
      &=(1-e_0)V_s\subseteq N^1V_s .
 \end{aligned}
\]
If $\ell\nmid30p$ then, with the same maps over $\Z_\ell$,
\[
 \sum_i\beta_i H^1(\widetilde Z_i,\Z_\ell)(-1)
            =(1-e_0)H^3(D_s,\Z_\ell).
\]
\end{prop}

\begin{proof}\label{proof:loc9}\phantomsection\label{idx:st9}
Fix a complete strictly henselian discrete valuation ring $R$
of mixed characteristic with residue field $k$, generic point
$\eta$, geometric generic point $\bar\eta$ and closed point $o$.
One may start with $W(k)$. Use a lift $t$ with $t\ne0$ and
$t^5\ne1$, enlarging the fraction field finitely to choose a
component and a rational point on it. Completeness makes the
extended valuation ring henselian and its residue field is still $k$.
This extension leaves the geometric special scheme unchanged.
Indeed base change of the closure is flat, and the ideal of a flat
closed subscheme over a discrete valuation ring is the contraction
of its generic ideal. It is therefore the closure after the extension.
Write $\mathcal D$ for the smooth proper lifted quintic and
$\mathcal C$ for the schematic closure of the chosen component.
The ideal of this closure is the contraction of the generic
ideal, so multiplication by a uniformizer on $\mathcal O_{\mathcal C}$
is injective. Thus $\mathcal C$ is flat over the valuation ring.
Its special fundamental cycle uses
$n_i=\operatorname{length}(\mathcal O_{\mathcal C_o,\eta_i})$,
where $\eta_i$ is the generic point of $Z_i$. Specialize the cycle of pairs of
points on a common line as in Lemma~\ref{line:limit}. Compatibility
of specialization with cycle classes on the smooth product, and
smooth proper base change for $D$ \cite[Tags 095T, 0EYU]{Stacks}, give the first formula. The
symmetry projectors specialize since the fifth roots remain distinct.
This already gives injectivity of the combined $\alpha_i$ on $M$.

\smallskip
\noindent\emph{Cycle classes on the product of the threefolds.}
For clarity, the class compatibility in this argument can be checked
without any regularity assumption on the model of the curve. In
the smooth ambient scheme
$D\times D\times\operatorname{Gr}(2,5)$ over the trait, the scheme
of pairs on the chosen closure is flat of relative dimension three
and codimension nine. Indeed the ambient relative
dimension is $3+3+6=12$ and the product of rulings has dimension
$1+1+1=3$. The closed immersion into this ambient scheme retains
the parameter line as its third coordinate. Its structure sheaf has a finite locally free
resolution since the ambient scheme is regular and projective over
the trait. Flatness means that restriction gives resolutions on
both fibres. The degree-nine Chern character is the class of the
cycle of pairs on either fibre. On the generic fibre this is the
leading term of Grothendieck--Riemann--Roch \cite[Ch.~15]{Fulton}.
For a proper map $f:Y\to X$ of smooth projective schemes over a
field with dimension difference $\dim X-\dim Y=c$,
$\operatorname{ch}(Rf_*\mathcal O_Y)\operatorname{td}(X)
=f_*\operatorname{td}(Y)$. The terms below codimension $c$
vanish and the first possible term is $f_*[Y]$, since both
Todd classes start with one. We apply this only with smooth
sources on each fibre and with the coherent sheaf filtration
below. The rational cycle map commutes with these operations
\cite[\S\S23--24]{Milne}.
On the special curve, in the Grothendieck group of coherent sheaves,
its structure sheaf equals the sum of the direct images from the
normalizations with coefficients $n_i$, modulo sheaves supported on
finitely many points. This follows by taking a filtration at the
generic points and spreading out over a dense open. Pull back along
the flat product of the two projective-line bundles. Terms from
points now have dimension two and give zero in degree nine, by the
same formula for their smooth ruling products. The other terms
come from the smooth products of bundles over the normalizations,
so their leading terms give the asserted weighted sum. These Chern
characters in rational \'etale cohomology specialize by functoriality
of Chern classes and smooth proper base change. Integration over
the Grassmannian commutes with this identification by K\"unneth
and the trace. This proves the required compatibility.
In symbols, if $P$ is projection from the ambient product onto
$\mathcal D\times_R\mathcal D$ and $\mathcal E^\bullet$ the
locally free resolution of the incidence of pairs, the specialized
class is
\[
 \begin{aligned}
 {\rm sp}\big((P_\eta)_*\operatorname{ch}_9(\mathcal E^\bullet_\eta)\big)
    &=(P_o)_*\operatorname{ch}_9(\mathcal E^\bullet_o)\\
    &=\sum_i n_i(q_i,q_i)_*
          [U_i\times_{\widetilde Z_i}U_i].
 \end{aligned}
\]
Here $\widetilde Z_i$ denotes the normalization and $U_i$ its
universal line. The pushforward decreases codimension from
nine to three. On either side contraction against the first
factor and trace along it gives the operator on degree three.

The specialization formula first controls only the joint kernel
in one direction. If every $\alpha_i(x)$ vanishes, applying the
weighted operator gives $15e_Ax+10e_Bx=0$. Orthogonality of the
projectors and characteristic zero of the coefficient field imply
$e_Ax=e_Bx=0$. The equality $1=e_0+e_A+e_B$ on $V_s$ follows by
smooth proper comparison with the generic threefold. Thus
$\bigcap_i\ker\alpha_i\subseteq V_s^H$. Vanishing of a sum of
operators on $V_s^H$ alone would allow cancellation between the
individual terms. The reverse inclusion uses a class on a model of
the curve.

\smallskip
\noindent\emph{Vanishing on every normalization.}
To prove the other inclusion without using positivity in characteristic
$p$, normalize the total closure to obtain a proper normal integral
model $\mathcal T$ of the chosen curve. Normalization is finite by
excellence. There is a section by properness. With finite constant
coefficients $\Z/\ell^n$, restriction
\[
             H^1(\mathcal T)\longrightarrow H^1(C_{\bar\eta})
\]
is injective. To see this use $K=\operatorname{Frac}R$ and
the two maps of fundamental groups
\[
 \pi_1(C_{\bar\eta})\longrightarrow\pi_1(C_\eta)
      \longrightarrow G_K\longrightarrow1,\qquad
       \pi_1(C_\eta)\twoheadrightarrow\pi_1(\mathcal T).
\]
The first sequence is exact by geometric connectedness and
the homotopy sequence over a field, with compatible base points.
For the second map observe that a connected finite \'{e}tale cover of the normal integral model is
normal and connected, hence integral. Its inverse image of the
generic fibre is nonempty and open, hence connected. This is the
surjectivity criterion for fundamental groups. The homotopy exact
sequence for the geometrically connected smooth generic curve
identifies the characters trivial on its geometric fibre with
characters of the ground field. Write such a restricted character as
$\chi\circ(\pi_1(C_\eta)\to G_K)$. The section on the generic
fibre recovers $\chi$. As the section extends to $\mathcal T$
by properness, the same character factors through $\pi_1(R)=1$,
so $\chi=0$. Surjectivity of the second map now kills the original
character on $\mathcal T$. The same reasoning applies to twists,
as the prime-to-$p$ roots of unity lift over the trait.
Inverse limits preserve these injections. The possible
$\varprojlim^1 H^0$ term vanishes since the degree-zero groups
have surjective reduction maps. Tensoring with $\Q_\ell$ is exact.

More explicitly let $p_{\mathcal T}:U_{\mathcal T}\to\mathcal T$
be the pulled-back projective bundle and
$\xi=c_1(\mathcal O_{U_{\mathcal T}}(1))$. For any lifted class $x$
one can write uniquely
\[
 q_{\mathcal T}^*x=p_{\mathcal T}^*x_3+
           \xi\smile p_{\mathcal T}^*x_1,\qquad
 x_1\in H^1(\mathcal T,\Q_\ell)(-1).
\]
The coefficient $x_1$ is fibre integration since the degree of
$\xi$ on a projective line is one. This construction commutes with
pullback to any scheme over $\mathcal T$ and requires no
Poincar\'e duality on the possibly singular total model.

An invariant class in degree three lifts over the trait by smooth
proper base change. Pull it to the universal line over $\mathcal T$
and integrate along the fibres by the projective bundle formula.
The resulting class in $H^1(\mathcal T)$, with the indicated twist,
vanishes on the geometric generic fibre by Theorem~\ref{line:main},
so vanishes on the model. The lifting used here is the
proper base change identification of the cohomology of a proper
model over a strictly henselian local base with that of its closed
fibre, followed by smooth proper comparison with the geometric
generic fibre for $D$. One can average the lifted rational class
under $H$ to preserve invariance. Each $Z_i$ is dominated by a special
component of $\mathcal T$. After normalizing that component, pullback
on curve cohomology from the normalization of $Z_i$ is injective
over $\Q_\ell$ by the degree formula. In detail the induced
map of smooth proper curves is finite surjective, possibly
inseparable. The trace composed with pullback is multiplication
by its nonzero total degree, by the projection formula, including
the inseparable degree. The incidence square pulls back because
it is simply the tautological projective bundle on both curves. Hence every $\alpha_i$ kills
the invariant part. Writing $A=(\alpha_i)_i$ and
$B=(\beta_i)_i$ for the column and row, the perfect pairings
identify $\operatorname{im}B=(\ker A)^\perp$. The images are
supported on the surfaces swept out by these lines, because
restriction to the complement of their union annihilates
each proper pushforward. More explicitly, for
$x\in (1-e_0)H^3(D_s,\Q_\ell)$ one has
\[
 x=\sum_i\beta_i\left[-n_i\alpha_i
                   \bigl((e_A/15+e_B/10)x\bigr)\right].
\]
The right side is integral for integral $x$ when $\ell\nmid30p$.
The reverse integral inclusion follows by intersection with the
lattice, since $H^3(D_s,\Z_\ell)$ is torsion-free by lifting
and comparison and $e_0$ is then integral. In particular this
use of the multiplicities involves no division by $n_i$. This proves Proposition~\ref{main:D}.
\label{idx:en9}\end{proof}

The statement concerns the union with multiplicities obtained from
one characteristic-zero component. It places no irreducibility
condition on its reduction and makes no rank claim for a single
component of a reducible special cycle. The singular threefolds
$t^5=1$ are outside the smooth proper argument.

\subsection{Integral images of the individual limits}
A smooth embedded limit transports the entire lattice by base
change. When the limit is nodal, normalization instead selects
the fifty separate cone maps. To tell these situations apart we
must identify the actual embedded limit, especially when the
dimension of the line scheme jumps.

\begin{prop}[Integral images on the normalized limits]\label{line:good}
Use $p,k,R,t,s,\mathcal C$ and $\widetilde Z_i$ as in
Proposition~\ref{line:finite}. For each prime $\ell\ne p$ set
\[
 \begin{aligned}
 L_s&=H^3(D_s,\Z_\ell),&
 M_{\Z_\ell,s}&=(L_s^H)^\perp,\\
 N_{\mathcal C,\ell}&=\sum_i\beta_iH^1(\widetilde Z_i,\Z_\ell)(-1),&
 T_\ell&=(\Z_\ell/5\Z_\ell)^{26}.
 \end{aligned}
\]
The inclusion $N_{\mathcal C,\ell}\subseteq M_{\Z_\ell,s}$ holds
integrally. In the following table $C_{\rm sm}$ denotes a smooth
connected curve of genus $626$ and Pl\"ucker degree $250$, and $Y$
denotes the reduced nodal union of the fifty coordinate Fermat curves.
When $p=2$ normalize the valuation by $v(2)=1$. The geometric
scheme fibre and the quotient on its normalization are given by
\[
\begin{array}{lll}
  \text{condition}&\mathcal C_k&M_{\Z_\ell,s}/N_{\mathcal C,\ell}\\ \hline
  s\ne0 & C_{\rm sm} &0\\
  s=0,\ p\ne2 &Y&T_\ell\\
  s=0,\ p=2,\ 0<v(t)<1&C_{\rm sm}&0\\
  s=0,\ p=2,\ v(t)=1&C_{\rm sm}&0\\
  s=0,\ p=2,\ v(t)>1&Y&T_\ell
\end{array}
\]
For $s\ne0$ every one-dimensional irreducible component of the
reduced scheme of lines on $D_s$ occurs for a choice of the lift
and generic component. At $(p,s)=(2,0)$ the table concerns the
limiting curve inside the surface of lines.
\end{prop}

\begin{proof}\label{proof:loc10}\phantomsection\label{idx:st10}
By proper smooth comparison $L_s$ is free and
$(L_s^H)\otimes\Q_\ell=V_s^H$, since invariants are the common
kernel of the differences $h^*-1$. Orthogonality of an integral
vector to $V_s^H$ is equivalent to orthogonality to $L_s^H$.
Proposition~\ref{line:finite} therefore gives
\[
 N_{\mathcal C,\ell}\ \subseteq\
 L_s\cap(1-e_0)V_s=M_{\Z_\ell,s}.
\]
In particular this inclusion uses no integral averaging at five.

We determine the special curve before taking its cohomology.
Over the valuation ring of Proposition~\ref{line:finite}, the
flat closure has geometric special degree $250$ and Euler
characteristic $-625$ for its structure sheaf. If its support
in dimension one is a single smooth curve with these invariants,
then the scheme fibre equals that curve. Indeed its generic length
there is one by degree. The kernel of the surjection of structure
sheaves onto the smooth curve has finite support, including any
isolated points, and length zero by Euler characteristic.
The same argument works with the nodal union of Lemma~\ref{line:limit}.

\smallskip
\noindent\emph{Odd characteristic.}
For $p\ne2,5$ the binomial coefficients of a fifth power are
all units. Vandermonde independence for up to five distinct
forms follows from the corresponding nonzero minor of the
rational normal curve. At $s=0$ the classification and transitivity
proof of Lemma~\ref{line:limit} applies verbatim. The group
$H\rtimes A_5$ acts on the closure because the roots of unity
extend over the trait and the generic component is stable.
The tangent calculation and Euler characteristic are unchanged.

Suppose $s\ne0$. The formulas of Lemma~\ref{line:families} have
denominators invertible on the distinct-mark chart. The derivative
factorization excludes singularities there by the same reductions
of polynomials modulo the four quadratics. We explain explicitly
the compactification in positive characteristic. The blow-up
model of the marked surface and its boundary are defined over
the prime field by the same equations. The four transpositions
act by the same substitutions, so it suffices to test the diagonal.
The numerator there is $(a-1)^2(a^2-a+1)/a^2$ and $J$ has a
simple zero along the boundary. The boundary intersection still
has length two on each of the ten curves, since the pole divisor
is $D=-2K$ and $D\cdot E_{ij}=2$. Thus the two roots, counted
with multiplicity, exhaust all boundary intersections.
For $p=3$ they coincide at $a=b=-1$. Here the differential
of $G$ vanishes. Indeed, writing $G$ in $a,b$, its interchange
is $(b/a)^4G$, so the two partial derivatives agree at this
zero and their sum is the derivative of the diagonal restriction,
which is zero. Since $2$ is invertible, both vanish. But
$\varphi^2=32/s^5-3/4\ne0$ in characteristic three, and $dJ\ne0$.
Thus $G-\varphi J$ is smooth there and tangent to the boundary
with intersection length two. For $p\ne3$ the roots are simple.

For the interior test the substitution $b=a^2$ in the
derivative calculation uses only factors which are units on the
distinct-mark chart and the invertibility of two. The four
quadratics may share roots in the residue field. Each zero
nevertheless either kills a coefficient in the product
$32\prod A_i=32/s^5$ or gives $4\varphi^2=125$.
In the latter case $128/s^5=128$, which forces $s^5=1$ since
$p\ne2$. This also explains why a possible double boundary contact
in characteristic three introduces no interior exception.

The smooth divisor in class $D$ is connected without a vanishing
theorem in positive characteristic. If it were a disjoint union
of two divisors, each would have positive self-intersection by
ampleness of $D$, whereas the intersection matrix of the blow-up
is a hyperbolic plane with three additional negative squares.
It admits no such orthogonal pair. Here ampleness follows also
from the boundary description. Each boundary component has
intersection two with $D$, and any other curve meets the boundary
since the complementary chart is affine. Now $D^2=20$ and the
surface criterion for ampleness applies. Adjunction gives genus six.

The classification of collisions uses only the nonzero binomial
coefficients and the recurrence of Lemma~\ref{line:families}.
The same free quotient argument applied to the reduced closure
in this single fibre gives a finite \'{e}tale $H$-cover, and the
minor calculation gives degree $2d$ on a component of covering
degree $d$, counting boundary length. The proof of irreducibility
of the $\F_5[A_5]$-module $H$ works independently of the residue
characteristic, so the cover is connected. Hence each sign gives
one embedded smooth curve of degree $250$ and genus $626$.
There are no other curves by the finiteness of the collision
locus. The degree and Euler characteristic argument now identifies
the flat limit with one of them. An odd permutation interchanges
the two when distinct, proving that each occurs.

\smallskip
\noindent\emph{Characteristic two and $s\ne0$.}
We give the separate calculation because the two middle
coefficients of a binary fifth power now vanish. In the chart
$l=(u,v,u+v,u+av,u+bv)$ all five forms have distinct zeros.
The coefficients of $u^3v^2,u^2v^3$ in $\prod l_i$ must vanish,
so $1+a+b=a+b+ab=0$. Thus $(a,b)=(\eta,\eta^2)$ or its reverse,
with $\eta^2+\eta+1=0$. A repeated zero with all five forms
nonzero is impossible. For four distinct zeros write the product
as $u^2v(u+v)(u+cv)$ with $c\ne0$, whose $u^2v^3$ coefficient
is $c$. For three distinct zeros use the two products in
Lemma~\ref{line:families}, each having a nonzero middle
coefficient. For two distinct zeros a mixed monomial cannot
be a sum of two pure powers.

If a coordinate vanishes identically, the remaining at most
four powers have a linear relation. Any three distinct powers
are independent, by using $u,v,u+v$. Repetitions give only
the finitely many cancelling pairs. For four distinct powers
use $u,v,u+v,u+av$. The two mixed coefficients of the last
two powers give determinant $a^4-a$, forcing $a^3=1$ and
leaving a unique relation up to scale. Thus these lines also
give only finitely many points.

Fix $(a,b)=(\eta,\eta^2)$ and write the five coordinates as
$c_i l_i$. Put $x=c_1^5$, $y=c_2^5$, $z=s\prod_i c_i$.
The coefficient equations are equivalent to
\[
 (c_i^5)_{i=1}^5=
 (x,y,x+z+y,x+\eta^2z+\eta y,x+\eta z+\eta^2y).
\]
Indeed the product of the $l_i$ is $uv(u^3+v^3)$, and the
coefficient matrix on the last three fifth powers has rows
$(1,1,1)$, $(1,\eta,\eta^2)$, $(1,\eta^2,\eta)$ for the pure
first, mixed and pure last coefficients. Inverting this matrix
gives the display. Multiplication gives a plane quintic
\[
                xy(x^3+y^3+z^3+xyz)=s^{-5}z^5 .
\]
In the chart $z=1$ its partial derivatives are
$y(y^3+1)$ and $x(x^3+1)$. If both vanish then $x^3=y^3=1$,
and $xy(1+xy)$ is zero or one, impossible for $s^5\ne1$.
At infinity the restriction $xy(x^3+y^3)$ has five distinct
projective roots. Thus the plane curve is smooth there and $z$
in an affine trivialization is a parameter. Smoothness also implies
geometric irreducibility in this case. Two distinct components
of positive degree would meet by B\'ezout and the product equation
would have zero gradient there.

Thus this is a smooth connected
plane quintic of genus six.

Denote the five linear forms on the right of the preceding tuple
by $B_i$. Off infinity their fifth roots with $s\prod c_i=z$,
up to common scaling, again give an \'{e}tale $H$-torsor.
Each point at infinity is a zero of just one $B_i$. In a
trivialization by a nonvanishing $B_j$ its order is five by the
product equation, since $z/B_j$ is a uniformizer. Thus the
normalization in the torsor is \'{e}tale there as well. Concretely
put $c_j=1$ and take the three other unit roots of $B_k/B_j$.
The missing ratio is determined by the product equation and
vanishes to order one. This supplies $125$ disjoint local sheets
over a strictly henselian neighbourhood and extends the map of
the cover to the Grassmannian.

This extended map is a closed immersion. At least four coordinates
remain nonzero and the fixed binary forms are pairwise independent.
The ratios $c_i/c_j$ are recovered by
$\pi_{ih}/\pi_{jh}$ multiplied by
$\det(l_j,l_h)/\det(l_i,l_h)$ for any remaining nonzero index $h$.
The formula uses $\pi_{ih}=c_ic_h\det(l_i,l_h)$.
One can always choose $h$ different from $i,j$ since at most
one $c_i$ vanishes. These ratios separate the geometric points,
including the sheets at infinity. They give an immersion off infinity since the base
coordinates are recovered by fifth powers and the product, and
at infinity the vanishing ratio is a uniformizer. Thus the map
is proper, unramified and universally injective
\cite[Tag 04XV]{Stacks}. A given minor has simple zeros over
the two points at infinity for its two indices. Its degree on
a component of covering degree $d$ is therefore $2d$.
For clarity, in the $z=1$ normalization a point is recovered
from its root ratios by taking $x/z=c_1^5/(s\prod_i c_i)$
and $y/z=c_2^5/(s\prod_i c_i)$. At infinity, if $c_i=0$,
then $c_i/c_j$ is a parameter by the preceding product
equation. This verifies injectivity on tangent spaces as well.
The possible ordered configurations form a two-element set
interchanged by swapping the last two marks. Since $A_5$ is
generated by three-cycles, it fixes each configuration.
The same stabilizer argument as in Lemma~\ref{line:families}
gives connectedness, degree $250$ and genus $626$.
Again the degree and Euler characteristic of the flat limit force
it to be one of these curves and an odd permutation supplies the other.

\smallskip
\noindent\emph{The characteristic-two Fermat point.}
The ambient line scheme is now a surface, as in the $q=4$
case of \cite[Theorem~A and Proposition~2.12]{Cheng}. The nonlifting statement
there concerns the surface. We lift a curve of lines on a
deforming threefold. We work inside the Grassmannian and
use only the defining equations. Let $R$ be the complete
valuation ring, enlarging its fraction field finitely as necessary.
The residue field remains algebraically closed. Write
\[
 \lambda=2/t,\quad R_i=2A_i,\quad
 \Psi=\Phi+\tfrac12,\quad h=\varphi+\tfrac12.
\]
Here $R_i$ are functions of the ordered marks, and $\lambda$
need not be integral. The identities in Lemma~\ref{line:families} give
\begin{equation*}
 \sum_i R_i l_i^5=10\prod_i l_i,\qquad
 \prod_i R_i=\Psi^2-\Psi+1,\qquad
 h^2-h+1=\lambda^5.
\end{equation*}
On the distinct-mark open every $R_i$ is integral as a
regular function over $\Z_{(2)}$. So is $\Psi$, since
$2G+J\equiv0\bmod 2$ coefficient by coefficient.
An odd permutation sends $\Psi$ to $1-\Psi$.
Whenever $\Psi=h$ the roots may be normalized by
\[
          c_i^5=R_i/\lambda,\qquad \prod c_i=1,
\]
up to common fifth-root scaling. Indeed these equations give
$\sum_i c_i^5l_i^5=5t\prod_i c_il_i$.
They are equivalent to the previous normalization by a common
scaling. We treat three different valuations.

\smallskip
There is no dependence here on an integral choice of $\varphi$.
In fact
\[
 \Psi^2-\Psi+1=\Phi^2+\tfrac34,\qquad
 \frac{R_i}{\lambda}=tA_i,\qquad
 \prod_i(tA_i)=1.
\]
The first equality rewrites the double cover in coordinates with
integral coefficients at two, and the last two explain the change
in the root normalization. When $v(t)=1$, the equation
$h^2-h+1=\lambda^5$ has derivative $2h-1$ a unit at either root,
so the two reductions of the marked parameter are distinct.

The threshold is determined by $v(\lambda)=1-v(t)$.
For negative valuation the marked open cannot contain a limit
point. At valuation zero the marked pencil itself has good
reduction. For positive valuation we will instead use two
of the coefficients as local parameters at an ordered configuration
over $\F_4$. In all three cases the chosen generic component is
stable under $H\rtimes A_5$, so its schematic closure is stable
under the same group after reduction.

\smallskip

\emph{Case $v(t)>1$.}
The distinct-mark open of the line scheme with all coordinate
forms nonzero misses the special fibre of the closure. Indeed on
that open $\prod_i R_i$ is regular, whereas $\lambda$ has negative
valuation. The regular equation
$\lambda^{-5}\prod_iR_i=1$ on the closure would give $0=1$
on reduction. A zero coordinate gives at most finitely many
lines by the four-power calculation above, valid also at $s=0$.
For three distinct marks the independent powers of those three
forms would all have to cancel separately, requiring six entries.

For four distinct marks normalize the repeated form to $u$
and the others to $v,u+v,u+av$. Then $a=\eta$ or $\eta^2$
by the same determinant $a^4-a$ as above. The relation on
the four powers is unique and has all four coefficients nonzero
by independence of triples. Normalize one singleton coefficient
of the line to one. The other two singleton coefficients have
fixed nonzero fifth powers, so have $25$ choices. The repeated
coefficients $c_i,c_j$ satisfy $c_i^5+c_j^5=b_0\ne0$.
They parametrize a dense open of a plane Fermat quintic in
Pl\"ucker space. Indeed for homogenizing parameter $w$ the
singleton forms acquire a common scalar $w$. After cancelling
$w$ the minors are linear in $(c_i,c_j,w)$ and span these
three coordinates. Distinct choices give distinct curves since
the pair and the ordered marks are recovered at their general
points. The $H$-action is transitive on the $25$ choices, by
compensating the product in the repeated pair. Even permutations
act transitively on the ten pairs and interchange the two values
of $a$ within a pair by swapping two singleton labels and the
repeated labels simultaneously. For instance interchanging
$v$ and $u+v$ replaces $a$ by $a/(1+a)$.
Thus the orbit of a single such component would have degree
$10\cdot2\cdot25\cdot5>250$, which is impossible by stability.
Two distinct marks leave only the fifty coordinate families by
cancellation within each class. They occur once each by degree
and transitivity. The tangent calculation at their pairwise
intersections uses that $5$ is invertible and works here as
well. The Hilbert polynomial therefore gives exactly the reduced
nodal union.

\smallskip
\emph{Case $v(t)=1$.}
Now $\lambda$ is a unit and $h$ belongs to $R$ by its monic
equation. On the blown-up marked surface take the divisor
$\Psi=h$, clearing the poles by $D$. The function has no
vertical pole by integrality on the open. On the diagonal the
numerator $G+J/2$ restricts to
$(a-1)^2(a^2-a+1)/a^2$. Thus the ten boundary components
remain simple poles, with two distinct base points on each.
Here one can use the rational function on the regular total
surface over the trait. Its horizontal poles have order one
along the boundary and it has no other poles in codimension
one, so it gives a section of $\mathcal O(D)$. Its restriction
to each geometric fibre is nonzero. The zero scheme is flat
since its equation remains a nonzero divisor on reduction.
The diagonal calculation, intersection number two and relabelling
exclude any other boundary contacts.

At an interior point of the special curve all $R_i$ are units
by their product. Modulo two the numerators of the two derivative
formulas for $\Psi$ are
\[
 (a^2-b)^3(b^2-b+1),\qquad (b^2-a)^3(a^2-a+1).
\]
The final factors are units by $R_4R_5\ne0$. A simultaneous
zero requires $b=a^2$, $a=b^2$, so $a^3=1$ and $a\ne1$,
contradicting the final factor. We obtain smoothness, and the
intersection argument in odd characteristic gives connectedness
and genus six also here.

There is a direct extension of the root equations to the boundary.
Relabel to put the collision at $a=b$. The three functions
$R_1,R_2,R_3$ are units there, by the displayed formulas at
$a^2-a+1=0$. For $R_4,R_5$ the apparent pole cancels on the
relative curve. Indeed reduction of its equation modulo $a-b$
gives a unit times $a^2-a+1$, so both $a^2-a+1$ and
$b^2-b+1$ lie in the ideal $(a-b)$ of that curve.
The product identity now makes both quotients units.
Consequently taking the normalized roots gives a finite \'etale
cover locally throughout. The maps to the Grassmannian agree
under relabelling because their ordered coordinate forms recover
the same line on the interior. More explicitly, in either frame
the ratios $c_i/c_j$ are recovered from two minors using an
auxiliary index with a different mark from both, just as above.
The change of frame has unit determinants, and the normalization
of the product requires only a common fifth root, removed in the
quotient. This gives mutually inverse transitions on the overlaps.
It also recovers the base parameters from the three distinct
framing marks and the other two marks. These regular inverse
formulas make the proper map a closed immersion, including over
the boundary. The proof using the stabilizer in $H$ gives a
connected special curve of degree $250$ and genus $626$.
The resulting embedded flat family agrees with the chosen
component generically, hence is its schematic closure.

\smallskip
\emph{Case $0<v(t)<1$.}
Here $0<v(\lambda)<1$. We first construct a candidate limit.
Fix $(a,b)=(\eta,\eta^2)$ or its reverse. For the first order
of the two marks the coefficient equations at $s=0$ reduce to
\[
 (c_i^5)=(x,y,x+y,x+\eta y,x+\eta^2 y).
\]
The second order interchanges the last two entries.
Take the projective curve of all these tuples of roots modulo
common scaling, over $[x:y]\in\PP^1$. It is smooth and connected.
On a chart dividing by a nonzero coefficient one adjoins four
fifth roots of ratios of distinct linear forms. Their classes
are independent modulo fifth powers in the function field, by
valuation at each of the four simple zeros. Thus the degree is
$5^4=625$ by Kummer theory. Equivalently each successive root
is totally ramified at its own zero, where all preceding roots
are \'etale, so each field degree is five. At any of the five
zeros only one coefficient vanishes. Over the strict henselization
the other three roots split and the vanishing root is a local
parameter. This proves smoothness and excludes extra components
over a point. The cover has tame index five over each of five
points, so its genus $g$ satisfies
\[
             2g-2=-2\cdot625+5\cdot125\cdot4=1250 .
\]
The minor ratios give a closed immersion by the previous
argument, since at most one form vanishes. A minor has simple
zeros over two of those points, hence degree $250$.

To see that one of these curves occurs, we lift infinitely many
of its points, allowing either sign temporarily. Near
$(\eta,\eta^2)$ the functions $R_4,R_5$ are \'etale coordinates
over $R$. Indeed their numerators are $b^2-b+1,a^2-a+1$
with unit derivatives, and the denominators are units. Their
common zero lifts to roots of the respective quadratics by
Hensel's lemma. In the completed local ring at that lift write
\[
                     R_4=\lambda z,\qquad R_5=\lambda\xi z,
\]
where $\xi$ is any unit with residue outside $\F_4$ and $z$
is to be chosen a unit. Each remaining $R_i/\lambda$ is an
integral convergent power series in $z$ on the valuation ring.
In fact its constant numerator at the lift belongs to $2R$ because
the identity for $\sum R_il_i^5$ with $R_4=R_5=0$ determines
the three remaining coefficients using $u^5,v^5,u^4v$ with
unit determinant. All terms of positive order contain $\lambda$.
Since $2/\lambda=t$ has positive valuation, reducing
$\sum (R_i/\lambda)l_i^5=5t\prod l_i$ now gives
\[
 \overline{(R_i/\lambda)}=
 \bar z\,(\eta^2+\eta\bar\xi,\,
               1+\bar\xi,\,
               \eta+\eta^2\bar\xi,\,1,\,\bar\xi).
\]
Indeed the mixed coefficient gives the third entry, and the
two pure coefficients give the first two. Each displayed entry
is nonzero for $\bar z\ne0$. Multiplying the five factors
gives $\bar z^5(\bar\xi^4+\bar\xi)$. Thus
$\prod_i(R_i/\lambda)=1$ reduces to $c\bar z^5=1$ with
$c=\bar\xi^4+\bar\xi\ne0$. The derivative at any
root is a unit, so Hensel lifting supplies the required $z$.
For this use of Hensel's lemma the power series are restricted.
A term of total degree $j\ge1$ in $R_4,R_5$ contributes to
$R_i/\lambda$ a coefficient divisible by $\lambda^{j-1}$.
These valuations tend to infinity and allow termwise reduction
and differentiation. The resulting product has derivative
$5c\bar z^4\ne0$ at every residual solution. The fifth-root
choices then lift by the same simple-root argument, taking the
last one to be the reciprocal of the other four.

To check the limiting tuple, divide the two pure coefficients
and the mixed coefficient of $u^4v$ by $\bar z$ on reduction.
Writing $d_i=\overline{(R_i/\lambda)}/\bar z$ gives
\[
 d_4=1,\quad d_5=\bar\xi,\quad
 d_3+\eta d_4+\eta^2d_5=0,\quad
 d_1=d_3+d_4+d_5,\quad d_2=d_3+\eta^2d_4+\eta d_5 .
\]
Hence $d_1d_2d_3d_4d_5=\bar\xi(1+\bar\xi)(1+
\bar\xi+\bar\xi^2)=\bar\xi^4+\bar\xi$. The equations identify the reduced
points with the proposed Kummer curve inside the surface of lines.

The normalized roots then give lines on the generic fibre.
Their reductions are infinitely many distinct points, detected
by $c_5^5/c_4^5=\bar\xi$. At least one of the at most two
generic components therefore specializes to a scheme containing
the entire candidate curve. Degree and Euler characteristic
force equality. If there is another component, applying an odd
permutation gives the same conclusion with the reversed
configuration. This proves the assertion for either choice.

\smallskip
\noindent\emph{Integral comparison.}
In every case with smooth limit, flatness and geometric smoothness of the two fibres
give a smooth proper curve over the trait. Its universal line is
a projective bundle. Smooth proper base change with
$\Z/\ell^n$ coefficients identifies the maps $\alpha$ since
pullback and the projective bundle formula commute with base
change. The trace pairings identify $\beta$ by transposition.
Taking inverse limits, the threefold lattice, its $H$-action
and its pairing are identified integrally, even at $\ell=5$.
Apply Theorem~\ref{line:allprimes} by characteristic-zero
comparison. In the two cases with nodal limit, compare the fifty normalized
Fermat curves and their incidence separately with their constant
Fermat lifts, on which all these families are smooth proper.
Proposition~\ref{line:defect} gives the claimed quotient.
\label{idx:en10}\end{proof}

\section{The pair calculation in arbitrary degree}\label{line:higher}

It is useful to identify which part of the argument is particular
to quintics. Fix any integer $d\ge3$ and the complex Fermat threefold
$X_d=\{\sum_{k=1}^5 x_k^d=0\}\subset\PP^4$. For a coordinate pair
$i,j$, put $F^{(d)}_{ij}=X_d\cap\{x_i=x_j=0\}$ and let $G$ have
order $d$, acting by simultaneous scaling of $x_i,x_j$. Write
$b=(d-1)(d-2)$ for the first Betti number of this plane curve.
Use $\beta_r$ and $\alpha_r$ for the maps from the $d$ cones with
vertices $x_i=r x_j$, $r^d=-1$, and $P_G$ for averaging over $G$.

\begin{prop}[The integral fixed lattice of a coordinate pair]\label{line:general}
Let $d\ge3$ be an integer, $1\le i<j\le5$, and let
$G\cong\mu_d$ act on the complex Fermat threefold $X_d$ by
simultaneous scaling of $x_i,x_j$. Put
$U=H^3(X_d,\Z)^G$ and $b=(d-1)(d-2)$. For each chosen $r_0^d=-1$
the $d-1$ other cone cylinders induce an isomorphism
\[
 \bigoplus_{\substack{r^d=-1\\r\ne r_0}}H^1(F^{(d)}_{ij},\Z)(-1)
          \xrightarrow{\ \sum_r\beta_r\ }U .
\]
In particular $U=\sum_{r^d=-1}\beta_rH^1(F^{(d)}_{ij},\Z)(-1)$.
For the restricted cup pairing and the norm operator one has
\[
 \begin{aligned}
 \operatorname{rank}U&=(d-1)b,&
 |\operatorname{disc}(U)|&=d^{(d-2)b},\\
 U^\vee/U&\simeq(\Z/d\Z)^{(d-2)b},&
 \sum_{r^d=-1}\beta_r\alpha_r&=-dP_G .
 \end{aligned}
\]
On every diagonal character line of $H^3(X_d,\C)$ indexed by a
tuple $a$ with nonzero entries and sum zero modulo $d$, the sum of
the ten pair operators acts by the scalar
\[
            -d\,\#\{i<j:a_i+a_j\equiv0\pmod d\}.
\]
\end{prop}

\begin{proof}\label{proof:loc11}\phantomsection\label{idx:st11}
At a vertex take $x_j=1$, $x_i=r+y$ and write the other
coordinates as $z_1,z_2,z_3$. Then
\[
 y\sum_{h=1}^{d}\binom dh r^{d-h}y^{h-1}
       =-(z_1^d+z_2^d+z_3^d),\qquad dr^{d-1}\ne0 .
\]
As in Lemma~\ref{line:cones} the strict transform has class
$\rho^*h-dE$ with $h$ the hyperplane class, hence degree
$1-d$ on a ruling. The calculation holds in integral cohomology
because the blow-up of the point has unchanged third cohomology. The transverse off-diagonal
pairings remain the identity. The character calculation in the same
lemma gives $(d-1)b$ invariant directions. Indeed there are $d-1$
choices for the opposite pair, and for the remaining triple one
chooses its first nonzero entry and any nonzero second entry other
than its negative. The third is forced. The matrix $J_d-dI_d$
therefore gives the full rational rank, with diagonal kernel.
As before this yields the operator $-dP_G$. The image of any
$d-1$ cones has determinant in absolute value
$d^{(d-2)b}$ since $J_{d-1}-dI_{d-1}$ has eigenvalues $-1$ once
and $-d$ with multiplicity $d-2$.

There is also a direct check of the elementary divisors of the
cone sublattice before comparison with $U$. Put $n=d-1$ and
$A=dI_n-J_n$. The quotient by its columns has generators
$z_1,\ldots,z_n$ with relations $dz_i=\sum_j z_j$.
Summing these relations gives $(d-n)\sum_j z_j=0$, hence
$\sum_jz_j=0$. The original relations are now equivalent to this
one relation and $dz_i=0$ for every $i$. Eliminating $z_n$ yields
\[
 \operatorname{coker}(A)\simeq(\Z/d\Z)^{d-2}.
\]
Tensoring the matrix with the unimodular curve pairing repeats each
Smith entry $b$ times. This calculation uses no primality assumption.
It determines the abstract cone lattice but alone does not determine
its index in the fixed lattice.

\smallskip
\noindent\emph{The fixed locus and the index.}
To check the index for composite $d$ as well, each nonidentity
element has the same fixed locus, the plane curve and $d$ points.
Thus $G$ acts freely off this locus. In the Borel calculation of
Proposition~\ref{line:defect}, the even classes still lift by the
linearized hyperplane, a ruling and a vertex.
For an explicit check let a nonidentity element act by
$\lambda$ on the chosen two coordinates, where $\lambda^d=1$
and $\lambda\ne1$. A fixed projective point is an eigenline
of that diagonal matrix. Its two eigenspaces are precisely
the coordinate plane and its complementary vector space. Their
projectivizations intersect $X_d$ in the $d$ vertices and the
plane curve. Thus there are no intermediate isotropy groups,
even for a proper nontrivial subgroup of $G$. The same multiplication
by complementary even generators rules out each differential from
row three, since multiplication by the top class identifies the
two even coefficient rows also modulo $d$. Localization on the
fixed locus in high odd degrees now gives
\[
       U/\nu_G H^3(X_d,\Z)\simeq(\Z/d)^b,\qquad
       \nu_G=\sum_{g\in G}g .
\]
The primitive fixed lattice in the unimodular ambient group has
$\nu_G H^3(X_d,\Z)=d U^\vee$. In the chain
$dU\subset dU^\vee\subset U$ the quotient $dU^\vee/dU$ is
isomorphic to $U^\vee/U$ and $U/dU$ has order $d^{(d-1)b}$.
In detail the sequence is
\[
 0\longrightarrow U^\vee/U\xrightarrow{\ \times d\ }U/dU
       \longrightarrow U/\nu_GH^3(X_d,\Z)\longrightarrow0.
\]
Its first arrow is injective because the ambient rational space
has no $d$-torsion. The middle group has order $d^{(d-1)b}$ and
the last has order $d^b$. Taking orders gives
$|U^\vee/U|=d^{(d-2)b}$, precisely the determinant of the cone
image. The squared index is one. This calculation also gives
$U^\vee/U\simeq(\Z/d)^{(d-2)b}$. Indeed the last free
$\Z/d$-module makes the sequence split. At each prime power
dividing $d$ the kernel is free of rank $(d-2)b$ by completing
a basis modulo that prime and lifting the invertible determinant.
The Chinese remainder theorem gives the stated group. The formula for the sum
follows by evaluating each $P_G$ on the character.
\label{idx:en11}\end{proof}

For example the cubic gives a rank-four lattice of absolute
discriminant nine per pair. Starting in degree six, the character
$(d-4,1,1,1,1)$ has zero total residue and no opposite pair,
although it is nonconstant. Thus the identification of the joint
kernel with the invariants of the product-one subgroup in the quintic
calculation cannot simply be repeated in these degrees.

\section{Fermat powers over finite fields}\label{line:hermitian}

The characteristic-two Fermat point raises a different question.
How much of middle cohomology can we reach if we can choose
families anywhere on the surface of lines? The relevant families
are the Hermitian curves in Cheng's study of the Fano correspondence
\cite[\S\S6.7--6.14]{ChengFano}. We use the curves described there and
calculate the compositions on cohomology directly, independently
of the isogeny formula for the Fano surface. We retain the
conventions of Lemma~\ref{line:cones}.
The rational theory of Fermat varieties has a much older history
\cite{SK}. Sugiyama \cite[Theorem~1.1]{Sugiyama} treats products
of diagonal hypersurfaces under arithmetic restrictions with
rational $\ell$-adic coefficients. Our purpose here is to keep
the integral lattice under
both a change of degree and descent of cycles.

Write $X_b$ for the threefold $\sum_{j=0}^4x_j^b=0$ in $\PP^4$.
Set $\operatorname{ord}_1(u)=1$ and, for $b>1$ prime to $u$,
write $\operatorname{ord}_b(u)$ for the multiplicative order.
All products below may have repeated factors.

\begin{thm}[Integral cycles on Fermat products]\label{line:tate}
Let $p$ be prime, $Q=p^f$ with $f\ge1$, and $n\ge1$.
For arbitrary integers $d_i\ge3$ suppose that
\[
 Z=\prod_{i=1}^n X_{d_i},\qquad
 d=\operatorname{lcm}(d_1,\ldots,d_n)\mid Q+1 .
\]
For every prime $\ell\ne p$ and every integer $0\le r\le3n$ put
$T^r_\ell=H^{2r}(Z_{\overline{\F}_p},\Z_\ell(r))$. Then the cycle map
onto geometric cohomology is surjective over the indicated field,
\[
 \operatorname{cl}_{Q^2}:\CH^r(Z_{\F_{Q^2}})\otimes\Z_\ell
                   \twoheadrightarrow T^r_\ell .
\]
More generally, for every $a\ge1$ put $k=\F_q$, $q=p^a$,
$d_\ell=\ell^{v_\ell(d)}$ and $e_b=\operatorname{ord}_b(q)$
for $b\mid d$, with $e_1=1$. Write
\[
 \operatorname{cl}_{k}:\CH^r(Z_k)\otimes\Z_\ell\longrightarrow
       (T^r_\ell)^{\operatorname{Gal}(\bar k/k)} .
\]
Then
\[
 \ell^{v_\ell(e_{d_\ell})}\operatorname{coker}(\operatorname{cl}_k)=0 .
\]
In particular the second map is surjective whenever
$\ell\nmid e_{d_\ell}$. If $d$ is square-free it is surjective
for all $a,r$ and all $\ell\ne p$. This includes every power of
the Fermat quintic $D_0$ when $p\equiv2,3,4\pmod5$.
\end{thm}

The first assertion realizes the full geometric lattice.
For the second, a trace from the common field of definition
would give the bound $e_d$. Instead we group the characters
of the diagonal action by their prime-to-$\ell$ parts.
The trace on each orbit then has two stages. The length of
the orbit contributes no denominator. Only a field extension
inside the stabilizer can contribute an $\ell$-power.

\begin{proof}\label{proof:loc12}\phantomsection\label{idx:st12}
\emph{Hermitian cones.}
Start with $Y=X_{Q+1}$ over $K=\F_{Q^2}$. All cohomology is
geometric with coefficients $\Z_\ell$ unless otherwise specified.
Write $h(x,y)=\sum x_i^Q y_i$ on $K^5$. There is a totally
isotropic plane $P$ over $K$. Take two vectors of the form $(1,c)$
on disjoint pairs of coordinates, with $c^{Q+1}=-1$ by surjectivity
of the finite-field norm. Set $L=\PP(P)$. For each of its $Q^2+1$
rational points $R$, let $C_R$ be the reduced curve of directions
of lines on $Y$ through $R$. For a representative $u$ of $R$,
\[
 h(au+bv,au+bv)=a^Qb\,h(u,v)+b^Qa\,h(v,u)+b^{Q+1}h(v,v).
\]
Since $u$ is rational, $h(v,u)=h(u,v)^Q$ even over the algebraic
closure. The directions therefore form the smooth Hermitian plane
curve of $R^\perp/R$, of genus $Q(Q-1)/2$. Indeed $R^\perp$
has radical $R$, and every nondegenerate Hermitian space over $K$
has an orthonormal basis. A vector with nonzero norm exists by
nondegeneracy of the trace pairing applied to the norms of $x+ay$
as $a$ varies. Scale it to norm one and pass to its orthogonal
complement. Thus each curve is $K$-isomorphic to the plane
Fermat curve of degree $Q+1$.

Let $a_R,b_R$ be the incidence pullback and cylinder for $C_R$.
They satisfy
\[
        a_R b_{R'} =
        \begin{cases}
           -Q\,\mathrm{id},&R=R',\\
           0,&R\ne R'.
        \end{cases}                                            \tag{*}
\]
For the diagonal calculation an isometry over $K$ carries $R$
to a coordinate vertex. Indeed extend $u$ by a vector $w$ with
$h(u,w)=1$, and replace $w$ by $w+cu$ with
$c+c^Q=-h(w,w)$ to obtain an isotropic partner. The trace onto
$\F_Q$ is surjective, including in characteristic two.
The resulting hyperbolic pair has a nondegenerate complement,
so the asserted isometry follows by a choice of bases.
For a coordinate cone the vertex and smooth base curve lift
along with the Fermat hypersurface since $p\nmid Q+1$.
Smooth proper base change for the threefold, curve and universal
ruling transports the integral self-intersection calculation of
Proposition~\ref{line:general}, giving $1-(Q+1)=-Q$.

For $R\ne R'$ a point on a common pair of rulings belongs to
$Y\cap\PP(P^\perp)$. This has support $L$, because the induced
form on $P^\perp/P$ is nondegenerate in one variable.
Two rulings through distinct points of $L$, each different from
$L$, therefore cannot meet. The composite correspondence on
$C_{R'}\times C_R$ is a divisor supported on
\[
       \{[L]\}\times C_R\ \cup\ C_{R'}\times\{[L]\}.
\]
Indeed the refined intersection over the diagonal of $Y$ is
supported on pairs with a common point, and proper pushforward
preserves this support condition \cite[\S6.2]{Fulton}. Every
divisor with this support acts trivially on $H^1$ by the
projection formula, regardless of multiplicities. This proves $(*)$.

For $b=\sum b_R$ on the direct sum and $a=(a_R)_R$, we obtain
\[
 b:\bigoplus_{R\in L(K)}H^1(C_R)(-1)
           \xrightarrow{\ \sim\ } H^3(Y),\qquad b^{-1}=-a/Q.
\]
In fact $-a/Q$ is an integral left inverse. Both ranks are
$(Q^2+1)Q(Q-1)=(Q^5-Q)/(Q+1)$, by the character calculation
of Lemma~\ref{line:cones} and lifting. A split injection of equal
ranks into a free lattice has zero complement.
At $Q=4$ the seventeen curves thus give $17\cdot12=204$ directions,
whereas a limit in Proposition~\ref{line:good} gives only
the noninvariant rank-$200$ summand over $\Q_\ell$.

\smallskip
\emph{Cycle classes on the square.}
On any of the curves $C=C_R$ the $Q^2$-power Frobenius
endomorphism of $J(C)$ is multiplication by $-Q$. For a
geometric point $x$, its tangent line has equation $h(x,y)=0$
and cuts out
\[
                 Q[x]+[x^{(Q^2)}].
\]
Expanding $h(x+tv,x+tv)$ along a tangent vector gives contact
at least $Q$, and the line contains $x^{(Q^2)}$ since
$h(x,x)^Q=0$. When $x$ is rational the coefficient $h(v,x)$
also vanishes and contact is $Q+1$. The line cannot be a
component of the smooth plane curve. Subtracting the tangent
section at a rational base point gives the assertion on all
divisor differences, which generate the Jacobian.

Indeed, choose $x_0\in C(K)$ and let $\operatorname{Fr}$ denote
the $Q^2$-power endomorphism. The difference of the two hyperplane
divisors just computed gives the identity in $\operatorname{Pic}^0(C)$
\[
 Q([x]-[x_0])+([\operatorname{Fr}(x)]-[x_0])=0 .
\]
The Abel map commutes with $\operatorname{Fr}$ because $x_0$ is
rational. The divisor differences generate $J(C)(\overline K)$.
Equality on geometric points gives equality of morphisms since
the Jacobian is reduced. The same scalar $-Q$ acts on the Tate
module of every curve in the construction.

For two of these curves $C,C'$ Tate's homomorphism theorem
\cite[Main Theorem]{Tate} therefore gives
\[
 \operatorname{Hom}_K(J(C),J(C'))\otimes\Z_\ell
    \simeq
 \operatorname{Hom}_{\Z_\ell}(T_\ell J(C),T_\ell J(C')).
\]
The Galois condition on the right is automatic because the two
Frobenius endomorphisms are the same scalar. By Kummer theory
$T_\ell J(C)=H^1(C,\Z_\ell(1))$. Duality identifies the right
side with $(H^1(C)\otimes H^1(C'))(1)$. Explicitly, a map
$f$ on Jacobians gives the divisor class of the normalized
Poincar\'e bundle on $J(C')\times C'$ pulled back along
$(f\circ j_C)\times\mathrm{id}$, where $j_C$ uses the rational
base point. Its restrictions to the two base-point slices are
trivial, so only the mixed component remains. Its action on
degree-zero divisors is $f$, since the slice over $x$ represents
$f([x]-[x_0])$. On Tate modules this is the action of its mixed
Chern class by cup product and trace. Indeed, write the divisor
as a sum of integral curves and pass to their normalizations.
A term dominating both factors acts by pullback along the first
projection followed by norm along the second. Kummer identifies
these maps with pullback and trace on $H^1(1)$. The trace identity
for a separable morphism holds on the finite \'etale locus by
summing the sheets and extends by injectivity of restriction in
degree one. A purely inseparable factor satisfies the same
identity since pullback is invertible and both composites with
pullback multiply by the degree. Terms over a point act by zero.

Applying the two incidence correspondences increases codimension
by two. Thus $(H^3(Y)\otimes H^3(Y))(3)$ is spanned by
codimension-three cycles over $K$. All even groups of $Y$
have integral algebraic generators over $K$, given in degrees
$0,2,4,6$ by $Y$, a hyperplane, $L$ and a rational point.
Primitivity follows from the intersection of a hyperplane with
a line and from degree one. There is no other odd degree.
The integral K\"unneth decomposition has no torsion terms by
lifting and weak Lefschetz. Each even-degree summand on a power
has an even number of factors $H^3$. Pair these factors and
take exterior products with the even generators. Permuting
factors changes at most a sign. This proves the assertion for
every power of $Y$.

\smallskip
\emph{Changing the degree.}
Set $m=(Q+1)/d$. The finite map $f:Y\to X_d$ given by
$x_i\mapsto x_i^m$ has degree $m^4$. On the chart $x_4=1$
of the target, write $u_0,\ldots,u_3$ for the affine coordinates
and $A=K[u_0,\ldots,u_3]/(1+\sum u_j^d)$. The source algebra is
\[
 A[z_0,\ldots,z_3]/(z_j^m-u_j\mid 0\le j\le3)
 \simeq K[z_0,\ldots,z_3]/(1+\textstyle\sum z_j^{Q+1}).
\]
The monomials $\prod z_j^{a_j}$ with $0\le a_j<m$ form an
$A$-basis by successive division by monic polynomials. The
other charts give the same finite flat degree. On the open
where all coordinates are nonzero this is the base change
of an étale torus map, since $p\nmid m$. Its geometric fibres
there are torsors under $\mu_m^5/\mu_m$. The projection formula
gives $f_*f^*=m^4\,\mathrm{id}$, which only gives a splitting
by division at primes away from $m$.
Instead we prove the integral surjectivity of
\[
                       f_*:H^3(Y)\longrightarrow H^3(X_d)
\]
by lifting this map of smooth projective varieties to characteristic
zero and applying duality. Proper pushforward is the transpose of
pullback, so smooth proper comparison transports it as well.

Over $\C$ take affine charts $\sum_{i=1}^4 z_i^e=1$ for
$e=Q+1,d$ by fixing the fifth coordinate at $\epsilon_e$ with
$\epsilon_e^e=-1$ and $\epsilon_d=\epsilon_{Q+1}^m$. Write
$\Delta_e$ for the simplex with all $z_i$ real nonnegative,
oriented by the barycentric coordinates $z_i^e$, and $u_{i,e}$
for the $i$th coordinate shift by $\exp(2\pi i/e)$. The integral
affine middle homology is generated by the translates of
\[
                  \delta_e=\prod_{i=1}^4(1-u_{i,e})\Delta_e
\]
by Pham's theorem \cite{Pham}, in the form of
\cite[Proposition~2.1]{Looijenga} and \cite[Definition~4.1 and Theorem~4.4]{Sertoz}.
The inverse-shift convention of \cite[Definition~4.1 and Theorem~4.4]{Sertoz} gives a
translate of this cycle, since $1-u^{-1}=-u^{-1}(1-u)$.
This formula holds for every $e\ge3$, including composite $Q+1$.
The boundary cancels because each face is fixed by its own shift.
Under $f$ the simplex maps homeomorphically to $\Delta_d$
preserving barycentric coordinates, and
$f u_{i,Q+1}=u_{i,d}f$. Consequently $f_*\delta_{Q+1}=\delta_d$
and every translate lifts with coefficient one.
The affine chart surjects onto projective middle homology
by the exact sequence of the pair. The relative group in
degree three is $H_1$ of the smooth boundary surface by the
Thom isomorphism, and this vanishes by weak Lefschetz.
Thus the same surjectivity holds projectively, proving the claim.

To pass from homology to cohomology explicitly, the square
\[
 \begin{array}{ccc}
 H^3(Y(\C),\Z)&\xrightarrow{\,f_*\,}&H^3(X_d(\C),\Z)\\
 \downarrow{\scriptstyle\cap[Y]}&&\downarrow{\scriptstyle\cap[X_d]}\\
 H_3(Y(\C),\Z)&\xrightarrow{\,f_*\,}&H_3(X_d(\C),\Z)
 \end{array}
\]
commutes by the defining adjunction for the Gysin map and the
projection formula. The vertical maps are isomorphisms. Tensoring
with $\Z_\ell$ and using the good models over a mixed-characteristic
trait transports this integral surjectivity to the special fibre.
The models are smooth because $p$ divides neither degree, and
the power morphism is defined over the same trait. In particular
the argument is valid even for $\ell\mid m$.

For each $i$ set $m_i=(Q+1)/d_i$ and write $f_i$ for the
corresponding map. For two middle factors the pushforward
$(f_i\times f_j)_*$ on their tensor product is $f_{i*}\otimes
f_{j*}$ by compatibility of exterior products with proper
pushforward. It is surjective over $\Z_\ell$ by the calculation
above. Push forward the cycles on $Y^2$ for these pure tensors.
Each even factor has generators over $K$ as before, since
$c^{m_i}$ is a $d_i$th root of $-1$ for $c^{Q+1}=-1$.
Pairing the middle factors in each K\"unneth summand establishes
the first assertion for mixed degrees without dividing by
any $m_i$.

\smallskip
\noindent\emph{Fields of definition.}
For $b\mid d$ let $h_b=\operatorname{ord}_b(p)$ and let
$k_b$ be the extension of $k$ in $\bar k$ of degree $e_b$.
For $b>2$, $-1$ lies in the cyclic group generated by $p$
modulo $b$ and has order two, so
\[
 h_b\ \text{is even},\qquad p^{h_b/2}\equiv-1\bmod b,\qquad
 k_b=k\F_{p^{h_b}},\qquad e_b=h_b/\gcd(h_b,a).
\]
The field identity follows by taking the least common multiple
of the two absolute degrees. Apply the first assertion with
$Q=p^{h_b/2}$. Every class in twisted even cohomology of
a product of degrees at least three dividing $b$ is realized
over $k_b$. In particular, for $b=d$, arithmetic Frobenius
$F$ over $k$ satisfies $F^{e_d}=1$ on the twisted group in
the theorem. Corestriction from a degree-$s$ extension acts
on classes by $1+F+\cdots+F^{s-1}$, since after geometric
base change the pushforward is the sum over the $s$ embeddings.

\smallskip
\noindent\emph{The integral decomposition.}
Fix one K\"unneth summand of total degree $2r$, with
cohomological degrees $j_i\in\{0,2,3,4,6\}$. The set
$I=\{i:j_i=3\}$ has even cardinality. Write
\[
 d_i=L_i b_i,\qquad L_i=\ell^{v_\ell(d_i)},\qquad
 B=\operatorname{lcm}_i b_i=d/d_\ell,\qquad
 \mathcal O=\Z_\ell[\zeta_B].
\]
Take $\zeta_1=1$. This is a finite free faithfully flat
coefficient extension, with trivial Galois action on the
coefficients. For $i\in I$ use the subgroup
$A_i=\mu_{b_i}^5/\mu_{b_i}$ of the diagonal group
$\mu_{d_i}^5/\mu_{d_i}$ on that factor. The product
$A=\prod_{i\in I}A_i$ acts with orthogonal idempotents
\[
 \pi_\lambda=\frac{1}{|A|}\sum_{g\in A}\lambda(g)^{-1}g,
 \qquad \lambda\in\operatorname{Hom}(A,\mathcal O^\times).
\]
Here $g$ denotes the induced action. The denominator is a unit.
The finite character sum gives $\sum_\lambda\pi_\lambda=1$
and $\pi_\lambda\pi_\nu=0$ for distinct characters. Denote the
images on the summand by $M_\lambda$. They are free over
$\mathcal O$ since they are direct summands of a free module
over a discrete valuation ring.

To identify these modules we only count ranks after passing
to an algebraically closed characteristic-zero coefficient
field. The full diagonal characters on $H^3(X_{d_i})$ are
the tuples
\[
 (a_0,\ldots,a_4)\in(\Z/d_i)^5,\qquad
 \sum_j a_j=0,\qquad a_j\ne0\ \text{for all }j,
\]
each with multiplicity one. In the presentation of
\cite[Corollary~2.2]{Looijenga} the diagonal relation gives
the sum condition and the norm of a coordinate acts by $d_i$
when its entry is zero and by zero otherwise. Duality negates
the tuples and preserves this list. Comparison and smooth
proper base change transport the calculation after adjoining
the roots of unity. Restriction to $A_i$ reduces the entries
modulo $b_i$. These reduced entries \emph{can} be zero.
In particular $M_\lambda$ need not have rank one, and we
will never divide by the order of an $\ell$-primary group.

For clarity, the decomposition into these summands precedes
taking Frobenius invariants. The tuple calculation is used
only to identify the support of an integral idempotent after
extending the coefficient field. In particular, if an integral
endomorphism of the tensor lattice vanishes on all full character
lines above a given $\lambda$, then it vanishes on $M_\lambda$
because this module injects into its scalar extension to the fraction
field. No integral splitting into the full character lines is
required.

Fix a nonzero $M_\lambda$. For $i\in I$ let $s_i$ be the
order of $\lambda_i=\lambda|_{A_i}$, equivalently the least
common multiple of the additive orders of its five entries.
For $i\notin I$ put $s_i=1$. Define
\[
 s=\operatorname{lcm}_i s_i,\qquad
 D_i=L_i s_i,\qquad D=\operatorname{lcm}_i D_i=d_\ell s,
 \qquad c_i=d_i/D_i=b_i/s_i.
\]
The factors $A_i$ act independently. Frobenius conjugates
coordinate scalings by the $q$th power, so on labels it acts
by multiplication by $q$ or its inverse. A Tate twist contributes
only a scalar. Thus the orbit length and the relevant field
degree are
\[
 \begin{aligned}
 F^j\lambda=\lambda
 &\iff q^j\equiv 1\bmod s
 \iff e_s\mid j,\\
 [k_D:k_s]=e_D/e_s
 &=\frac{\operatorname{lcm}(e_{d_\ell},e_s)}{e_s}
   =\frac{e_{d_\ell}}{\gcd(e_{d_\ell},e_s)} .
 \end{aligned}                                                    \tag{**}
\]
The formula includes $I=\varnothing$ and $s=1$.

\smallskip
\noindent\emph{Realizing a whole summand over $k_D$.}
For $i\in I$ every full tuple contributing to $M_\lambda$
has all its entries divisible by $c_i$ in $\Z/d_i$. Indeed the
condition $s_i a_j=0$ modulo $b_i$ is exactly $c_i\mid a_j$.
Division by $c_i$ gives a zero-sum tuple modulo $D_i$ with
every entry nonzero. In particular $D_i>2$, since five nonzero
entries modulo two cannot sum to zero. Consider the map
\[
 g_i:X_{d_i}\longrightarrow X_{D_i},\qquad
        (x_j)\longmapsto (x_j^{c_i}).
\]
Pullback intertwines the two diagonal actions by the group
homomorphism given by $c_i$th powers. In characteristic-zero
coefficients its image contains every full tuple divisible
by $c_i$. Indeed the divided tuple occurs downstairs with
multiplicity one, and its pullback is nonzero because
$g_{i*}g_i^*=c_i^4\,\mathrm{id}$. Integrally, $c_i$ is prime
to $\ell$, so the operator
\[
                 P_i=c_i^{-4}g_i^*g_{i*}
\]
is an integral projector onto the pullback image. It is the
identity on the full tuples just described. On the tensor
summand this gives $(1-P_i)M_\lambda=0$ by torsion-freeness,
with $P_i$ acting on the $i$th factor alone. Consequently
applying the maps $c_i^{-4}g_{i*}$ on all middle factors gives
integral preimages of the middle tensors. This argument only
uses the full tuples after extension of scalars.

For an even factor with $L_i=1$, the powers of the hyperplane
class are generators over $k$, since the complementary powers
pair to $d_i\in\Z_\ell^\times$. If $L_i>1$, pull back the even
generators from $X_{L_i}$ by the same map $g_i$, of degree
$c_i^4=b_i^4$. A split injection between the corresponding
free rank-one groups is an isomorphism. For $L_i\ge3$ the
generators on $X_{L_i}$ are defined over $k_D$ by the first
assertion, since $L_i\mid D$.

The case $L_i=2$ requires a line on the quadric over $k$.
Here $p$ is odd. A nondegenerate quadratic form of dimension
at least three over $k$ has an isotropic vector. Indeed
diagonalize a ternary subform with coefficients $u,v,w\ne0$.
The sets of values $u x^2$ and $-w-v y^2$ both have cardinality
$(q+1)/2$ in $k$, so they meet. An isotropic vector splits
off a hyperbolic plane by pairing it with a dual vector and
subtracting a multiple of the first vector to make the second
isotropic. The orthogonal complement in dimension five has
dimension three and again contains an isotropic vector. The
two orthogonal isotropic vectors span a projective line on
$X_2$. This line and a point on it give the remaining even
generators by intersection with a hyperplane and by degree.

It follows that every vector in $M_\lambda$ is represented
over $k_D$ with coefficients in $\mathcal O$. In detail,
factor off the chosen rank-one even generators and take an
integral preimage on $\prod_{i\in I}X_{D_i}$ as above. If
$I\ne\varnothing$ its total degree $3|I|$ is even and $D>2$,
so the first assertion over $k_D$ gives a cycle of codimension
$3|I|/2$ for this preimage. Pull it back and take its exterior
product with the even generators. For $I=\varnothing$ the
latter product suffices. This construction requires no cycle
realizing a character projector over $k$.

\smallskip
\noindent\emph{Two traces and the cokernel.}
An invariant on the sum over one orbit has the unique form
\[
 z=\sum_{j=0}^{e_s-1}F^j v,\qquad v\in M_\lambda,\qquad
 F^{e_s}v=v.
\]
Indeed its $\lambda$-component determines all the others and
the last equality is the condition for returning to that
component. Choose a cycle $V$ over $k_D$ with class $v$. Then
\[
 \begin{aligned}
 \operatorname{cl}\big(\operatorname{cor}_{k_D/k_s}V\big)
   &=\sum_{i=0}^{e_D/e_s-1}F^{i e_s}v=(e_D/e_s)v,\\
 \operatorname{cl}\big(\operatorname{cor}_{k_D/k}V\big)
   &=(e_D/e_s)\sum_{j=0}^{e_s-1}F^jv=(e_D/e_s)z .
 \end{aligned}
\]
By $(**)$ the integer $e_D/e_s$ divides $e_{d_\ell}$.
Removing its prime-to-$\ell$ part is allowed in $\mathcal O$.
Thus $\ell^{v_\ell(e_{d_\ell})}z$ is a cycle class on every
orbit. Summing over the orbits and the K\"unneth summands
proves the bound over $\mathcal O$. The invariant module is
the kernel of $F-1$ and commutes with flat extension. By faithful
flatness the same bound holds over $\Z_\ell$.

Explicitly, let $J_r$ be the image of $\operatorname{cl}_k$
and let $W_r=\ker(F-1\mid T^r_\ell)$. Tensoring
$J_r\subset W_r$ with $\mathcal O$ identifies its image with
the classes of cycles over $k$ with coefficients in $\mathcal O$.
Writing $c=\ell^{v_\ell(e_{d_\ell})}$, the preceding construction
gives
\[
 \bigl((cW_r+J_r)/J_r\bigr)\otimes_{\Z_\ell}\mathcal O=0 .
\]
Since $\mathcal O$ is finite free of positive rank, this equality
implies $cW_r\subseteq J_r$. It avoids any use of the trace
on the coefficient extension, whose degree need not be a unit.

Finally, if $v_\ell(d)=0$ then $e_{d_\ell}=1$, and if
$v_\ell(d)=1$ then $e_{d_\ell}\mid\ell-1$. For $d=5$ the
orders of $p$ for residues $2,3,4$ are $4,4,2$ respectively.
This proves all assertions.
\label{idx:en12}\end{proof}

\smallskip
\noindent\emph{Scope of the bound.}
Writing $\operatorname{rad}(d)=\prod_{l\mid d,\ l\ {\rm prime}} l$,
one common annihilator for all these cokernels is
\[
                 \gcd\big(d/\operatorname{rad}(d),\,e_d\big).
\]
Indeed $e_{d_\ell}\mid e_d$ and for $u=v_\ell(d)\ge1$
one has $e_{d_\ell}\mid\ell^{u-1}(\ell-1)$.
More precisely, even when $\ell\mid e_{d_\ell}$, the full
invariant group on any orbit with
$v_\ell(e_s)\ge v_\ell(e_{d_\ell})$ is obtained over the
extended coefficient ring by $(**)$. For instance, take
$d=21$, $p=q=5$ and $\ell=3$. Then
\[
 5^3\equiv -1\bmod21,\qquad e_{21}=6,\qquad
 e_3=2,\qquad e_7=6.
\]
The trace from the full degree-six field alone would leave
a factor of three. For $s=1$ the residual degree is two
and for $s=7$ it is one. Both are units at three. At $d=9$,
$p=q=2$, $\ell=3$, one instead has $e_9=6$ and $s=1$.
The bound is three and does not decide surjectivity there.

For the quintic in characteristic two the Hermitian construction
works on the threefold itself. In characteristic seven take
$Q=7^2$. Then $m=10$ and the degree of the finite map is
$10^4$. The simplex argument is needed at both two and five.
For descent to $\F_7$ at two one has $d_\ell=1$ and the
orbit trace requires no division by the degree four of the
common extension.
Neither the Hermitian cones nor the power map have been
constructed here for $D_s$ with $s\ne0$.

\section{Fermat products at split primes}\label{sec:splitIII}

Write $F_n$ for the Fermat hypersurface of dimension $n\ge1$
and fixed odd prime degree $d$. All equations have coefficients
one. Write $P_n$ for the primitive middle lattice, the kernel
of pairing with $h^{n/2}$ for $n$ even and all middle cohomology
for $n$ odd. Here $h$ denotes the hyperplane class and we work
over $\Z$ or $\Z_\ell$.

For integral saturation at $d$ on a single hypersurface we use
Amichis Luengo \cite[Corollary H, \S\S1.3 and 12]{Chair}
as a preprint input. The join, its factor $-d$ and the Hodge
conclusion on products away from $d$ are already in
\cite[Theorem 3, \S9]{Bank}. Our purpose is to track the cost
at $d$, compare with Frobenius at split primes and give descent
to the ground field.

\begin{thm}[The cost of joining primitive factors]\label{thm:splitIII}
Let $X=\prod_{i=1}^r F_{n_i}$ with $r\ge1$. Consider the
cokernel of any of the following maps in codimension $j$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Over $\C$, the cycle map into the lattice of integral
Hodge classes $H^{2j}(X,\Z)\cap H^{j,j}(X)$.
\item Over $k=\F_{p^a}$ with $p\equiv1\bmod d$ and $\ell\ne p$,
or over any number field $k$ with any prime $\ell$, the map
\[
 \CH^j(X_k)\otimes\Z_\ell \longrightarrow
 H^{2j}(X_{\bar k},\Z_\ell(j))^{G_k}.
\]
\end{enumerate}
The cokernel is annihilated by $d^{r-1}$. More precisely, in the
integral splitting below, a term with $s$ primitive middle factors
costs at most $d^{\max(s-1,0)}$. The assertion away from $d$
does not require the new saturation input of \cite{Chair}.
\end{thm}

\begin{proof}\label{proof:loc13}\phantomsection\label{idx:st101}
\emph{Step 1. Splitting over the integers.}
Integral cohomology is free by weak Lefschetz, universal
coefficients and duality. This carries over by comparison
and smooth proper base change. A linear space of dimension
$\lfloor n/2\rfloor$ is obtained by cancelling coordinate pairs
$x_{2i}=-x_{2i+1}$ and setting the unused coordinate to zero
when $n$ is odd. Take linear subspaces therein defined over the
ground field. For $2i<n$, $h^i$ is dual to a space of dimension
$i$. This gives integral dual generators below and above the
middle. For $n=2m$ choose a standard $m$-plane $L$ and write
\[
 x=(x,h^m)[L]+\big(x-(x,h^m)[L]\big),\qquad ([L],h^m)=1.
\]
The second summand lies in $P_n$. Each projection onto a
chosen rank-one factor is a product correspondence with its
dual on the source. Subtracting these from the diagonal gives
the primitive projection. This avoids the denominator in the
orthogonal projection along $h^m$. Rank-one factors can be
deleted by pairing with their duals, then restored by multiplication.
Only $s\ge1$ and $\sum n_i$ even among the remaining slots need
consideration.

\smallskip\noindent\emph{Step 2. A single even-dimensional hypersurface.}
Put $n=2m$ and let $L_n$ be the lattice spanned by the standard
$m$-planes in $F_n$, allowing all ratios $-\zeta$ with
$\zeta^d=1$ and all pairings. Over $\C$ we need
\[
 L_n=H^{2m}(F_n,\Z)\cap H^{m,m}(F_n).
\]
Away from $d$ only the classical rational equality and the absence
of prime-to-$d$ torsion in the quotient by $L_n$ are needed
\cite[Theorem 0(d), citing Degtyarev--Shimada, Corollary 1.5]{Chair}.
At $d$ use Corollary H of the same preprint.

Over a field containing $\mu_d$ these planes are defined.
We show that every Tate class belongs to $L_n\otimes\Z_\ell$
under comparison with this model. Start with $\F_p$ at a
split prime. The diagonal group $\mu_d^{n+2}/\mu_d$ acts on
the primitive space with one-dimensional characters indexed by
\[
 A=(a_0,\ldots,a_{n+1}),\quad 1\le a_i<d,\qquad
                          \sum_i a_i\equiv0\bmod d.
\]
In the residue description the monomial
$\prod_i x_i^{a_i-1}$ has pole order $\sum_i a_i/d$ and
second Hodge index $\sum_i a_i/d-1$ for one choice of action.
These monomials are exactly the basis of the Jacobian
ring, since the partial derivatives are multiples of $x_i^{d-1}$.
See \cite[\S12, classical character formulas]{Chair}. Inverting
the convention interchanges the two indices. The rational
Hodge space is the ambient line plus the complete orbits satisfying
\begin{equation}\label{eq:balancedIII}
 \sum_{i=0}^{n+1}\left\{\frac{u a_i}{d}\right\}=m+1
                   \quad(u\in(\Z/d)^\times).
\end{equation}
Indeed a rational class has Galois-conjugate character components,
and an orbit sum of projectors is rational.

Let $\chi$ be the character $x\mapsto x^{(p-1)/d}$ with values
identified with complex $d$th roots. Fix $\xi=\exp(2\pi i/p)$ and
$G(\eta)=\sum_{x\ne0}\eta(x)\xi^x$ over $\F_p$. Up to simultaneous
inversion of the character indices, geometric Frobenius on $A$ has
eigenvalue
\[
             \lambda_A=p^{-1}\prod_i G(\chi^{a_i}).
\]
To see this count points of $\sum_i b_i x_i^d=0$ for independently
varying $b_i\in\F_p^\times$. For $c\ne0$,
\[
 \sum_{x\in\F_p}\xi^{cx^d}
       =\sum_{a=1}^{d-1}\chi^{-a}(c)G(\chi^a),
\]
by counting preimages of each nonzero value and cancelling
the trivial character against $x=0$. Average over the additive
multiplier of the equation, remove the origin and divide by $p-1$.
The zero multiplier gives the projective-space count after
removing the origin. The other multipliers retain precisely
$\sum a_i=0\bmod d$, and contribute the Fourier coefficients
$p^{-1}\prod_i G(\chi^{a_i})$ at $\prod_i\chi^{-a_i}(b_i)$.
Scaling by $d$th roots of the $b_i$ identifies each twist with
$F_n$, and its Frobenius with Frobenius composed with diagonal
scalars $\chi(b_i)^{\pm1}$, the sign depending on direction.
The trace formula now gives the assertion since the middle
degree is even. In particular $\lambda_A$ belongs to $\Q(\mu_d)$,
also clear by changing the additive character.

At a place over $p$ write $\omega$ for the Teichm\"uller lift of
$\F_p^\times$. For $0<b<p-1$ the valuation of
$G(\omega^{-b})$ is $b/(p-1)$, normalized by $v_p(p)=1$.
Indeed expand $\xi^x=(1+(\xi-1))^x$ for $1\le x<p$.
For $j<b$ the coefficient $\sum_x\omega^{-b}(x)\binom{x}{j}$
is divisible by $p$, by summing monomials in $\F_p^\times$.
At $j=b$ its reduction is $-1/b!$. As $v_p(\xi-1)=1/(p-1)$,
the term at $b$ has uniquely smallest valuation.

A nonzero component of an invariant over $\F_{p^a}$ forces
$\lambda_A^a=p^{am}$, an algebraic identity. At the various places
of $\Q(\mu_d)$ over $p$ the exponents $b$ in the individual
factors are $(p-1)\{u a_i/d\}$ with the same unit $u$ for all
$i$, running through all possibilities. Taking valuations proves
\eqref{eq:balancedIII}. Thus the component lies in the scalar
extension of the rational Hodge space. Intersecting with the
integral lattice gives exactly $L_n\otimes\Z_\ell$ since the
quotient has no $\ell$-torsion. The intersection follows also
by choosing a Smith basis at $\ell$. For a number field containing
$\mu_d$ choose one place over a split prime $p\ne\ell$, which
exists by Dirichlet. A Galois invariant specializes to a class
fixed by the residue-field Frobenius. Smooth proper base change
identifies the plane classes themselves on both sides, giving
the same assertion in characteristic zero.

\smallskip\noindent\emph{Step 3. Iterated joins.}
For $F_a,F_b$ write $X'=F_{a+b+2}$. Split the coordinates of
$X'$ into the two blocks. The space of points on the lines joining
the two disjoint coordinate subvarieties is
\[
 B=\PP_{F_a\times F_b}
    \big(\mathcal O(-1,0)\oplus\mathcal O(0,-1)\big).
\]
Here the projectivization parametrizes lines in the vector
bundle. Let $\pi$ be its bundle map and $q:B\to X'$ the evaluation
map. The operators $J=q_*\pi^*$ and $J^t=\pi_*q^*$ are integral
cycle correspondences. They raise and lower cohomological degree
by two, with the matching twists. We recall why
\begin{equation}\label{eq:joinIII}
 J(P_a\otimes P_b)\subset P_{a+b+2},\qquad
                J^tJ=-d\ \text{ on }P_a\otimes P_b .
\end{equation}

Blow up $X'$ in $F_a\sqcup F_b$, with map $f$.
The strict transform of the join is $B$, embedded by $i$, with
$q=fi$. Indeed the blow-up records the two projective coordinate
directions at the endpoints. On the join they range independently
in $F_a,F_b$ and the two vector coefficients up to scaling give
the displayed projective bundle. In a chart at the first endpoint
put the second block equal to a scalar $z$ times a direction $y$,
with one coordinate of $y$ equal to one. The equation of the
join there is $z^d\sum y_i^d=0$ before taking the strict transform.
The other chart gives the same multiplicity. Consequently
\[
 [B]=d(f^*h-E_a-E_b)
\]
for the exceptional divisors $E_a,E_b$. Each meets a bundle fibre
in one reduced point and $f^*h$ has degree one there.

Over a splitting field of characteristic zero all characters
of $P_a\otimes P_b$ have nonzero entries in both blocks.
Neither exceptional summand in the blow-up formula
contains such a character. The opposite block acts trivially
on the centre and fixes the tautological class of its projectivized
normal bundle. Thus $f^*f_*i_*\pi^*=i_*\pi^*$ on this summand.
The same characters exclude ambient cohomology in $X'$. Hence
the self-intersection formula gives
\[
 J^tJ u=\pi_* i^*i_*\pi^*u
       =\pi_*(c_1(\mathcal O(B)|_B)\pi^*u)=-du.
\]
The targets are torsion free, so the equalities hold integrally
without any integral character decomposition.

Apply $s-1$ joins in sequence. A tensor sum of total middle degree
$2M$ goes to the middle of $F_{2M+2s-2}$. If the input was Hodge or
invariant, so is the output with twist $M+s-1$. By Step~2 it is
represented by a combination of planes. Applying the transposes
in reverse order gives a cycle representing $(-d)^{s-1}$ times
the input.

\smallskip\noindent\emph{Step 4. Descent over a number field.}
Let $k'=k(\mu_d)$ and $G=\operatorname{Gal}(k'/k)$. At $\ell=d$
trace divided by $|G|$ is integral, so the assertion descends.
At $\ell\ne d$ work over the finite free faithfully flat extension
$\Z_\ell[\mu_d]$, with trivial Galois action on coefficients. All
diagonal character projectors are integral there. The group $G$
permutes the character components of a primitive tensor by the
cyclotomic action or its inverse. Every orbit is free since a
nonzero entry modulo the prime $d$ is a unit. For a fixed class
choose one component in each orbit. These components are fixed
by $G_{k'}$ and are algebraic over $k'$ by the preceding steps,
since $d$ is a unit. Trace the sum of the chosen cycles to $k$.
Each component occurs exactly once, even if $\ell$ divides $|G|$.
Faithful flatness descends membership in the image (apply it to
the cokernel of the cycle map). The terms without primitive
entries were already represented over $k$. This proves the theorem.
\label{idx:en101}\end{proof}

\begin{cor}\label{cor:splitIII}
For every finite field of characteristic $p\ne5$ the integral
Tate map for $D_0^r$ is onto at every $\ell\ne p,5$.
At $\ell=5$ it is onto if $p\not\equiv1\bmod5$.
In the remaining case the cokernel is killed by
$5^{\max(0,2\lfloor r/2\rfloor-1)}$ using \cite{Chair}.
The same bound holds for integral Hodge classes and for integral
Tate classes over any number field on this power.
\end{cor}
\begin{proof}\label{proof:loc14}\phantomsection\label{idx:st102}
If $p\not\equiv1\bmod5$ then $5\mid p+1$ or $5\mid p^2+1$,
so Theorem~\ref{line:tate} applies. In the other cases use
Theorem~\ref{thm:splitIII}. Each primitive entry has degree three,
so their number is even.
\label{idx:en102}\end{proof}

\subsection{The exact index of one construction on the square}

An upper bound of five on the exponent allows two very different
outcomes. The construction itself could be saturated, or additional
cycles might be required. We determine which occurs for the
transposed join. We do not infer a nonzero cokernel for the map
from all cycles.

\begin{prop}[The transposed join in degree five]\label{prop:151}
Let $X=D_0$, $Y=F_8$ of degree five, and put
\[
 L=H^3(X,\Z)^{\otimes2},\qquad
 M=H^8(Y,\Z)/\Z h^4.
\]
Denote their middle Hodge lattices by $L_H,M_H$, with the
respective twists understood. Let $B$ be the transpose of the join
followed by projection to $L$. With the single-variety input of
\cite{Chair} and the finite calculation below,
\[
        L_H/B(M_H)\simeq(\Z/5)^{151}.
\]
The full integral Hodge cokernel on $X^2$ is a quotient of this
group. The same statements hold for the integral Tate lattices
at five over a finite field of characteristic $p\equiv1\bmod5$
and over a number field containing $\mu_5$.
\end{prop}

\begin{proof}\label{proof:loc15}\phantomsection\label{idx:st103}
\emph{Step 1. Two compositions.}
The class $h^4$ pairs to one with a linear four-plane, so $M$ is
free. The lattice $M_H$ is saturated and is the image of the
integral Hodge lattice of $Y$. Indeed a lift of a Hodge class
has all noncentral Hodge components zero, since quotienting
by $h^4$ kills no such component. The join maps $L$ to primitive
cohomology, so $B$ kills $h^4$ by adjunction and duality on $L$.
Let $A:L\to M$ be the join modulo $h^4$.
Number the coordinates from $0$ to $9$, use $1,\ldots,5$ as
the first block and let $g$ multiply these five by the same
primitive fifth root. With $N=\sum_{a=0}^4 g^a$ one has
\[
                         BA=-5,\qquad AB=-N.
\]
The first equality is \eqref{eq:joinIII}. On $M_\C$ the invariant
characters are exactly those for which both blocks sum to zero
modulo five. These are precisely the concatenated characters
of $L_\C$. By injectivity over $\C$ their sum is the image of $A$.
The other characters are killed by $B$ since $g$ acts trivially
on the two projective endpoints and the projection from the
bundle is equivariant. This proves the second equality by
torsion freeness.

For a block of five nonzero entries let $n_j$ count its entries
equal to $j$. Record the pair $(n_1-n_4,n_2-n_3)$. Applying
\eqref{eq:balancedIII} to the concatenation with $u=1,2$
gives two independent linear equations on the sum of the
pairs, with coefficient vectors $(3,1)$ and $(1,-3)$.
Thus opposite pairs are necessary and sufficient. For one
block the multiplicities are
\[
 \begin{array}{c|cc}
 \text{pair}&\pm(5,0),\ \pm(0,5)&\pm(2,-1),\ \pm(1,2)\\\hline
 \text{multiplicity per pair}&1&50
 \end{array}
\]
by summing $5!/\prod n_j!$ over $\sum n_j=5$ and
$\sum jn_j\equiv0\bmod5$ with that pair. Hence
$\operatorname{rank}L_H=4+4\cdot 50^2=10004$.

\smallskip\noindent\emph{Step 2. Injectivity modulo five.}
By duality $M$ is the dual of primitive middle homology. The
surjection from the group ring $R=\Z[(C_5)^9]$ onto that
homology by the Pham cycle gives a saturated equivariant embedding
$M\hookrightarrow R$ \cite[Appendix B, Steps 1--4]{Chair}.
Here the group generators $t_i$ scale coordinates $i=1,\dots,9$.
The group ring is self-dual by the permutation basis. Its
submodule $M$ contains
\[
                   (1-t_1\cdots t_9)\prod_i(1-t_i) R ,
\]
since over $\C$ that ideal has exactly the characters with all
ten entries nonzero. Saturation gives the integral inclusion.

Over $\F_5$ let $P=\F_5[C_5]$, $V=(g-1)P$ and $\mathbf1$ be
the trivial module. With diagonal action,
\[
      V^{\otimes5}=P^{204}\oplus V,\qquad
      V^{\otimes4}=P^{51}\oplus\mathbf1.
\]
Indeed $P\otimes W$ is free of rank $\dim W$, by untwisting
$g^i\otimes w\mapsto g^i\otimes g^{-i}w$. Tensor the augmentation
sequence by $V$. A surjection $P^4\to V=P/(g-1)^4$ has a unit
entry modulo the maximal ideal and can be reduced to the first
coordinate projection followed by reduction. Its kernel is
$P^3\oplus\mathbf1$. Iterating gives the displayed formulas.
In $R/5$, the ideal generated by $\prod_i(1-t_i)$ is the tensor
product of the nine augmentation ideals. The norm on the first
five has rank $204$ since $N=(g-1)^4$. On its fixed image the
remaining factor $1-t_1\cdots t_9$ acts by the difference
operator on the last four variables, of rank $51\cdot4=204$.
Thus $N$ on $M/5$ has rank at least $204^2$. The formula $AB=-N$
bounds this rank by $\operatorname{rank}L=204^2$, so $A$ remains
injective modulo five. Since the two Hodge lattices are saturated,
the rank of $B$ on them modulo five equals the rank of $N$ on
$M_H/5$.

\smallskip\noindent\emph{Step 3. The norm on plane classes.}
By \cite[Corollary H and Appendix B, Step 4]{Chair} the image of
$M_H$ is generated as an ideal by the plane polynomials $\psi_J$.
We recall the reduction needed for the computation. In $R/5$
put $t_i=\sum_{a=0}^4 y_i^a/a!$ with $y_i^5=0$. This triangular
change of variables has unit linear coefficient. The elements
$t_i-1$ and $t_it_j-1$ are associates of $y_i$ and $y_i+y_j$
respectively. For the latter substitute $y_j=-y_i$ and compare
linear terms. For a matching $J$ of the ten indices, the formula
for $\psi_J$ has, up to units, a factor $y_j$ for the partner $j$
of zero and a factor $y_j(y_i+y_j)^4$ for every other pair
$i<j$. By \cite[Lemma 2.4]{Chair} this last factor equals
$-y_i y_j\sum_{a=0}^3(-1)^a y_i^a y_j^{3-a}$. Multiplication by
$\prod y_i$ identifies the vector space
\[
 C=\F_5[y_1,\ldots,y_9]/(y_1^4,\ldots,y_9^4)
\]
with its image in $R/5$ as a module. Hence the required rank
is the dimension of the ideal of $C$ generated by the following
$945=9\cdot 7\cdot5\cdot3$ polynomials
\[
 ND_J=N\prod_{\substack{(i,j)\in J\\0<i<j}}
                \sum_{a=0}^3(-1)^a y_i^a y_j^{3-a},
 \qquad
 N=-\!\!\sum_{\substack{0\le a_i\le3,\ i\le5\\
                a_1+\cdots+a_5\in\{4,8,12\}}}
                \prod_{i=1}^5\frac{y_i^{a_i}}{a_i!}.
\]
For the norm formula expand $t_i^b$ as the truncated exponential
at $b y_i$, then sum powers of $b$ over $\F_5$. Keeping only
degree four would require an additional argument.

\smallskip\noindent\emph{Step 4. Finite certificate.}
Order monomials first by increasing total degree and then by
$\sum_i a_i 4^{i-1}$. Insert the $945$ rows into an echelon basis,
normalizing each pivot to one. For each degree $e=16,\ldots,26$,
multiply every pivot row beginning in degree $e$ by each variable
and insert all resulting rows, discarding zero rows. Retain
every pivot exposed by cancellation in a higher degree. Products
raise the minimum possible degree, so no completed pivot is
changed. At the end the span contains the generators and is
closed under all nine variables, hence equals the ideal. The
pivot counts by degree from the accompanying C++17 program are
\[
\begin{array}{c|rrrrrr}
 e&16&17&18&19&20&21\\\hline
 \text{pivots}&398&1153&1800&2188&1920&1241\\[2pt]
 e&22&23&24&25&26&27\\\hline
 \text{pivots}&677&312&119&36&8&1
\end{array}
\]
Their sum is $9853$. Since $BA=-5$ kills the quotient, its
dimension over $\F_5$ is $10004-9853=151$. The other
K\"unneth terms use only the integral ambient bases. All classes
from $B(M_H)$ are algebraic by the plane generators, so allowing
further cycles gives the asserted quotient.

For the Tate statement take comparison and smooth proper base
change as in Theorem~\ref{thm:splitIII}. The middle Tate lattice
of $Y$ modulo the ambient direction is exactly $M_H\otimes\Z_5$
by Step~2 there and the algebraic splitting. A Tate tensor of $L$
maps by $A$ into this lattice and $BA=-5$ implies it is rationally
Hodge, hence integrally so by saturation. Conversely for a Hodge
tensor its multiple by five is the image of a combination of
planes defined over the field in question. Torsion freeness
implies invariance of the tensor itself. This identifies both
lattices and both operators.
\label{idx:en103}\end{proof}

\section{Consequences for the intermediate Jacobian}

A direct consequence of Theorem~\ref{main:A} is the inclusion
$M\subset N^1H^3(D_t,\Q)$ for every smooth member. Indeed
$q(U)$ is closed of dimension at most two, and restriction to its
complement kills $q_*p^*$ by proper support. This is the defining
condition on a class of coniveau at least one. The inclusion may be
strict if there is coniveau in $V^H$. Likewise the image of the map
from the line Jacobian to the intermediate Jacobian has dimension
$100$ and lies in the algebraic part, since divisors on the curve
give algebraically trivial one-cycles by incidence. More precisely,
the map on real period lattices is the cylinder in homology. For
a divisor difference $[a]-[b]$ on a connected component, sweep a
path from $b$ to $a$ by the family of lines. The boundary is the
difference of the two ruling lines and integration over the sweep
is integration of $p_*q^*$ along the path. This is the defining
period formula for Abel--Jacobi, up to periods of closed paths.
The image torus has real dimension the rank of $\beta$, namely
$200$, and complex dimension $100$. Determination
of the entire algebraic part requires information about the
invariants. In particular the polarization of Corollary~\ref{main:C}
belongs to the subvariety of the \emph{line Jacobian}. Passing to
its dual quotient changes which polarization is under discussion.

At the Fermat point one can determine the remaining four
directions directly. Let $\tau$ scale the first coordinate by
$\zeta_5$. The eigenvalues of $\tau^*$ on $V^H$ are the four
primitive fifth roots, each once. Its characteristic polynomial
there is the irreducible polynomial $\Phi_5$. The space $V^H$
is therefore simple as a $\Q[\tau]$-module. It contains the
holomorphic three-form, since the residue volume form transforms
under a diagonal matrix by the product of its entries. In
particular $V^H$ cannot be a Hodge structure of types
$(2,1)+(1,2)$. If a nonzero rational Hodge substructure of
these two types lay in $V^H$, the sum of its five translates
under $\tau$ would be a nonzero $\tau$-stable substructure of
the same types, a contradiction. Projecting by the rational
Hodge endomorphism $e_0$ shows that every rational Hodge
substructure of these types in $V$ is contained in $M$.
For the coniveau calculation apply Deligne's equality of ordinary
and strong coniveau with rational coefficients on a smooth proper
complex variety \cite[Theorem~2.1]{BO}. Here the proper pushforwards
relevant to $N^1H^3$ come from maps $f:T\to D_0$ with $T$ a smooth
proper surface, since a source of dimension below two would contribute
in negative degree. Thus
\[
 N^1H^3(D_0,\Q)=
     \sum_f f_* H^1(T,\Q)(-1)
       \subseteq M \subseteq N^1H^3(D_0,\Q).
\]
The first inclusion holds because each pushforward is a rational
Hodge substructure of the two indicated types, and the second
comes from the cones. This gives equality at the Fermat point
and explains the dimension of the abelian image discussed in
\cite[p.~403]{CKS}. The integral index of the line cylinder is
additional information not encoded in this rational equality.

There is also a distinction between the abelian image and
the fibres of the Abel--Jacobi map. Write $A_t$ for the image
torus and $\gamma_t:J(C)\to A_t$ for the induced surjection,
using a product of Jacobians at zero. Its kernel satisfies
\[
 \pi_0(\ker\gamma_t)=M_{\Z,t}/N_t=
 \begin{cases}
  0,&t\ne0,\\
  (\Z/5)^{26},&t=0.
 \end{cases}
\]
Indeed, on real universal covers the target is the image
$M_{\Z,t}\otimes\mathbb R$, with period lattice $M_{\Z,t}$ by
primitivity. A point of the kernel lifts to a vector whose image
is a target period. Changing the lift changes that period by
an element of $N_t$. Every period is reached by real surjectivity,
and a class mapping to zero modulo $N_t$ has a lift in the
linear kernel. The latter projects onto a connected subtorus,
which is therefore the identity component. This calculation
gives the formula by Theorem~\ref{main:B}. Thus for a moving
component the kernel is a connected abelian variety of dimension
$626-100=526$. For the disjoint Fermat normalization its identity
component has dimension $50\cdot6-100=200$.

Theorem~\ref{main:B} computes a lattice image for a single
correspondence. Integral realizability of every invariant tensor
on every power would require separate arguments about products,
invariant lattices and algebraic cycles. Proposition~\ref{main:D}
has the integral refinement of Proposition~\ref{line:good}.
For $p=2$ and $s=0$ the choices $t=2$ and $t=4$ give different
integral images at $\ell=5$ on the same special threefold. Thus no
single index can be assigned to that point without specifying
the limiting family. For the full characteristic-two surface,
the seventeen families used in Theorem~\ref{line:tate} already
give all of third cohomology integrally at every odd prime.
This larger image relies on changing the allowed incidence
correspondences.

\subsection{Ordinary integral coniveau and the full algebraic part}

We can now answer the integral support question in degree three.
Write $N^1H^3(X,\Z)$ for the union of the kernels of restriction
to $X\setminus Z$ over closed $Z$ of positive codimension. Strong
coniveau in this degree uses the subgroup generated by pushforwards
from smooth proper surfaces when $X$ is a threefold.

\begin{cor}\label{cor:conivIII}
For the following smooth parameters one has
\[
 N^1 H^3(D_t,\Z)=M_{\Z,t},\qquad
 J^2_{\rm alg}(D_t)=A_t,\qquad \dim A_t=100.
\]
The parameters are $0$, all transcendental $t$, and, for each
fixed $b$, all but finitely many algebraic $t$ of degree at most
$b$ over $\Q$. If one uses the single-label assertion of
\cite[Theorem A]{PMmon} at one coefficient prime, every smooth
rational $t$ is included without exceptions. At $t\ne0$ the
integral equality holds for strong coniveau as well. For products
of any of the indicated fibres, ordinary integral coniveau in
degree three is the direct sum of the displayed lattices.
\end{cor}
\begin{proof}\label{proof:loc16}\phantomsection\label{idx:st104}
\emph{Lower inclusion.}
At $t\ne0$ the incidence is a projective line bundle over a
smooth curve. Its total space is a smooth proper surface, so
Theorem~\ref{line:allprimes} gives the inclusion even for strong
coniveau. At $t=0$ let $Z$ be the union of the fifty cones.
Each lifted circuit in the proof of Theorem~\ref{line:allprimes}
is swept out inside $Z$. Its boundary cancels on the common
rulings. The resulting singular integral homology class lies
in the image of $H_3(Z,\Z)$, as do the normalized cylinder
classes. By duality for cohomology with supports
$H^3_Z(D_0,\Z)\simeq H_3(Z,\Z)$ their Poincar\'e duals have
ordinary coniveau at least one. They generate $M_{\Z,0}$ by
the rank computation and the exponent-five bound in that proof.
This argument does not replace a circuit by a loop on a single
normalized component.

\smallskip\noindent\emph{Upper inclusion.}
As $M_{\Z,t}$ is saturated, it suffices to prove the rational
inclusion. The case zero was treated above. In the remaining
cases it suffices that $V^H$ be irreducible over $\Q_\ell$
after every finite extension of a field of definition of $D_t$.
Indeed by \cite[Theorem~2.1]{BO} it suffices to consider a
pushforward from a smooth proper surface. Project its image by
$e_0$. Its rational Hodge types are among $(2,1),(1,2)$, so
it cannot fill $V^H$ which contains $H^{3,0}$.
Spread the surface and map over a smooth connected variety
over an algebraic closure of the field of definition in $\C$,
shrinking to a smooth proper family. This is possible by taking
a finitely generated algebra of definition and localizing.
The pushforwards form a map of local systems to the constant
cohomology of $D_t$, by proper smooth base change and duality.
Their images in the constant system are constant. Specialize at
a closed point, thereby defining the map over a finite extension
of the original field. By Betti--\'etale comparison the projected
image after scalar extension is Galois stable there, enlarging
the field to contain $\mu_5$. Irreducibility forces zero.

For transcendental $t$ take the field $\Q(\mu_5,t)$. Its geometric
generic action contains Zariski-dense monodromy in $\Sp_4$
by Katz \cite[Theorem~8.6]{Katz}, applied to the invariant rank-four
summand of odd middle degree. Comparison transports the complex
monodromy calculation to the geometric \'etale representation.
Finite index preserves this connected closure. For bounded degree
apply Cadoret--Tamagawa \cite[Theorem~1.1]{CT} to the invariant
lattice of the smooth pencil over $\Q(\mu_5)$ with $0$ removed,
at one fixed $\ell\ne5$. The geometric Lie algebra is
$\mathfrak{sp}_4$. Indeed it is nonzero since the compact image
is infinite and is an ideal by Zariski density and stability under
conjugation. Simplicity gives the assertion, in particular
perfectness. Thus outside a finite set of closed points of bounded
degree the specialized image is open in the generic image.
Passing from closed points to their finitely many conjugates
preserves the finiteness assertion.

For a prescribed rational $t\ne0$ the rational quotient map to
the mirror is on the dense torus
\[
       y_i=x_i^5/\prod_j x_j,\qquad
             \prod_i y_i=1,\quad \sum_i y_i=5t .
\]
It is generically finite since the ratios $x_i/x_j$ have prescribed
fifth powers, and its graph pullback is $H$-invariant. It is
nonzero on the top form, as is seen on a smooth resolution
of the graph by generic separability and birational invariance
of holomorphic top forms. Comparison gives a nonzero equivariant
map on third cohomology from the four-dimensional mirror space.
By \cite[Theorem A]{PMmon} this space is irreducible even after
finite extension. The map is therefore an isomorphism onto $V^H$
by dimension. This is the only use here of that arithmetic input.

\smallskip\noindent\emph{Jacobians and products.}
Algebraic equivalence is generated by differences of fibres of
cycles over smooth connected projective curves. On a threefold
the support of such a family of one-cycles projects into a closed
set of dimension at most two. The induced map of the Jacobian
therefore has period image in $N^1H^3$ by the same sweep argument
as above, or by restricting the correspondence to the complement
of this closed set. Its connected image lies in the torus with
real subspace $M_{\Z,t}\otimes\mathbb R$, namely $A_t$. The line
families give the reverse inclusion. Finally $H^1(D_t,\Z)=0$
and cohomology is torsion free, so $H^3$ of a product splits
into single slots. Pullbacks of support classes have coniveau
at least one. For the converse choose the other coordinates
generally so that a given proper support cuts out a proper subset
of the chosen slice. Restriction to that slice extracts the
corresponding coordinate, proving the assertion.
\label{idx:en104}\end{proof}

\subsection{Isogeny type of the image}\label{line:isogeny}
For $t\ne0$ and $v=3,4$, put $s=t^5$ and let $P_{v,t}$ be
the Jacobian of the quotient of the smooth projective model of
\[
 y^5=x^2(1-x)^v(1-x/s)^{5-v}
\]
by $(x,y)\mapsto(s/x,-t^{v+2}(1-x)(1-x/s)/(xy))$. These are the
two surfaces of \cite[Theorem~A]{Series03}, in the order $A,B$.

\begin{cor}[The two image tori]\label{line:types}
Let $t\in\C$ with $t^5\ne1$. Up to isogeny over $\C$ the
Abel--Jacobi image above is
\[
 A_t\ \sim\
 \begin{cases}
 P_{3,t}^{20}\times P_{4,t}^{30},&t\ne0,\\
 P_0^{50},&t=0,
 \end{cases}
\]
where $P_0$ is a simple abelian surface with endomorphism
algebra $\Q(\zeta_5)$. For every moving component $C$ at
$t\ne0$, $A_C\sim A_t$. At zero the connected kernel of
$\gamma_0$ is isogenous to $P_0^{100}$.
\end{cor}
\begin{proof}\label{pr:line:types}
The real torus of the image is formed from $M(2)$, of types
$(-1,0),(0,-1)$, with period lattice as above. Thus
$H^1(A_t,\Q)\simeq M(1)$ by duality using the nondegenerate cup
pairing into $\Q(-3)$. For $t\ne0$, the composition $\beta\alpha$
is invertible on $M$ by Theorem~\ref{main:A}. Consequently the
restriction of $\gamma_t$ to $A_C$ induces an isomorphism on
rational homology and is an isogeny. Apply
\cite[Theorem~A]{Series03} over $\C$, which contains $\mu_5$,
to identify $M(1)$ with the first cohomology of the stated product.
We use Riemann's equivalence \cite[Theorem~6.8]{RiemannAV} up to
isogeny. Indeed one clears denominators on integral homology, and
an isomorphism over $\Q$ gives a homomorphism with finite kernel
and full-dimensional image.

At zero all fifty components are copies of the plane Fermat
quintic $F$. Its twelve character lines in $H^1$ have labels
$(a,b,c)$ with nonzero entries modulo five and $a+b+c=0$,
by the Fermat character calculation \cite[\S12]{Chair}.
There are three orbits of length four under scalar multiplication.
The sum of the four character projectors in an orbit is rational,
so each orbit gives a rational Hodge summand. Each is a line over
$K=\Q(\zeta_5)$, using the action of scaling the first coordinate.
The four embeddings are indexed cyclically by multiplication by
two. Complex conjugation is the shift by two. The $(1,0)$ subset
therefore consists of two adjacent embeddings, one from each
conjugate pair. Rotation carries any such subset to any other,
and the corresponding field automorphism gives a rational Hodge
isomorphism of the two $K$-lines.

On one such summand a rational Hodge endomorphism has matrix
entries, in embedding coordinates, invariant under simultaneous
Galois permutation and conjugation of coefficients. A nonzero
off-diagonal entry would give nonzero entries at every simultaneous
translate. Since a proper adjacent pair has trivial translation
stabilizer, some translate would connect different Hodge types.
Thus the matrix is diagonal, and rationality identifies the diagonal
algebra with $K$. A proper nonzero substructure would split by a
polarization and give a nontrivial idempotent in this field.
Hence the summand is simple. Riemann's equivalence gives a simple
surface $P_0$ and $J(F)\sim P_0^3$. The source $J(F)^{50}$ is
therefore isogenous to $P_0^{150}$. Its image and connected kernel
split up to isogeny by a polarization. Their dimensions $100$ and
$200$ give the claimed powers.
\end{proof}
The product descriptions do not identify integral polarizations.
In particular they do not change the component group at zero or
the elementary divisors in Corollary~\ref{main:C}.

\section{Code and reproducibility}

The computational supplement is identified in \cite{ZenodoCode}. The separate archive contains the source programs, input data and runnable instructions.
The rational operator, the geometric degeneration arguments and
Theorem~\ref{line:tate} can be checked without running code.
The lattice calculations below concern the index and polarization
of the selected cylinder. The symbolic tests check intermediate
polynomial identities.

The certificates separate three different rank calculations.
The first tests the sum of the lattices obtained by saturating the
individual norm images. The second tests the lattice of the sum of
the norm operators, before any individual saturation. The third
tests the extra columns obtained from paths on the nodal curve.
The distinction between the first two matrices is essential for
the polarization computation.
\[
\begin{array}{l|l|l}
 \text{object}&\text{matrix or columns}&\text{ranks modulo five}\\ \hline
 N & [B_{12}^{+}\ \cdots\ B_{45}^{+}] &174,\ 200\\
 -\beta\alpha &\sum_{i<j}B_{ij}&70,\ 138,\ 200\\
 \text{loop classes} & [B\ Q]&174\ \text{before }Q,\ 200\ \text{after }Q
\end{array}
\]
In the first two rows the entries give the initial rank followed by
the ranks after each division in Proposition~\ref{line:defect}.
In the third, the columns of $Q$ are already divided over the
integers. The initial $B$ is the array matrix in the proof of
Theorem~\ref{line:allprimes}.

The lattice scripts \texttt{line\_lattice.py} and \texttt{line\_graph.py} use the Python standard library. The supplement records the replay instructions.

The first script stores exponents in base four, using
$u_i^4=-1-u_i-u_i^2-u_i^3$ to multiply by a shift. A pair with
index five can be computed with the complementary triple because
the norm is unchanged by inversion. Its checks are the rank
$204$, ten pairs of ranks $(36,48)$, the ranks $(174,200)$ for
the sum of images and $(70,138,200)$ for the image of the sum.
The second script uses indices $0,\ldots,4$ for the five coordinate
positions. It retains twelve independent plane-curve translates
modulo five and four of the five vertices per pair. It checks the
five possible triangle residues, integral divisibility of the
$326$ circuit sums before reduction, and the ranks $174$ and
$200$ in the tensor model.
The optional symbolic check \texttt{III\_symbolic.py} uses SymPy (tested with version 1.14.0). It checks the identities
for the five binary forms, the parameter changes and derivative
factorizations, the local intersection signs for all $25$ translates,
the path inversion and triangle test, and the restricted partials
and four monomial evaluations in Section~6. It also checks the
diagonal symmetry and the derivatives at
the double boundary point in characteristic three, and the
binary identity, product and derivatives in characteristic two
from Proposition~\ref{line:good}.

A second independent calculation uses \texttt{III\_extension.py}. It solves for the five $R_i$ by determinants, checks the unused
equation, verifies the two obstruction coordinates and four
nonzero minors at the branch, and checks the determinant ratio
$5^8$. In characteristic two it tests integrality of $\Psi$,
its derivatives, the three boundary units, the local Jacobian
and the residual tuple with product $\bar\xi^4+\bar\xi$.
These checks verify identities used in the proof. In particular
they do not establish flatness or comparison of cycle classes.

These are exact calculations. The image analysis in
Proposition~\ref{line:defect}, Theorem~\ref{line:allprimes} and
Corollary~\ref{line:polarization} uses the displayed computations.
The geometric identifications, signs and specialization arguments
require the accompanying proofs. Theorem~\ref{line:main} and
Proposition~\ref{line:finite} require no finite rank calculation.

The four scripts were checked with Python~3.12.16.
The two symbolic scripts report their checks in JSON format.
All rank, divisibility and polynomial calculations use exact arithmetic.

The program \texttt{geometry\_checks.py} in the \texttt{Replication}
directory tests the descent arithmetic of Theorem~\ref{line:tate}.
Its finite comparisons test the field degrees and the division of
character tuples. The argument for arbitrary degrees is independent
of these comparisons.

The additional file \texttt{fermat5\_join.cpp} computes the ideal
in Proposition~\ref{prop:151} using C++17. The supplementary
replay includes both the ordinary and alternating orders of the five variables. The rows are separated according
to total degree modulo four. All coefficients are reduced modulo five.
The scalar and vectorized builds gave the same twelve pivot counts.
The rank computation does not test saturation on a single
Fermat variety, which is an external input.

\section*{Provenance statement}
A colleague identified the degree correction for the power morphism in Theorem~\ref{line:tate} and suggested improvements to the exposition.
OpenAI ChatGPT and Codex assisted with literature searches,
drafting and computational checks.
The author is responsible for the mathematical statements.

\end{document}